\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable}
\usepackage[letterpaper,left=.95in,right=.95in,top=.96in,bottom=.94in,
            headheight=14pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr,enumitem,needspace}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,57,77}
\definecolor{link}{RGB}{18,76,98}
\usepackage[unicode,colorlinks=true,allcolors=link,
  bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=false,linktoc=all,
  pdftitle={Tuza's conjecture for split graphs},pdfauthor={Tyler Hicks},
  pdfsubject={Combinatorics: triangle packing and covering in split graphs},
  pdfkeywords={Tuza's conjecture, split graphs, triangle packing,
               triangle covering, maximum cut, 05C70, 05C75}]{hyperref}
\usepackage{bookmark}
\renewcommand{\sectionmark}[1]{}
\setlist{leftmargin=1.7em,topsep=.45em,itemsep=.36em,parsep=1.5pt}
\setlist[itemize]{label=\textbullet}
\newcommand{\papersection}[3]{%
  \Needspace{7\baselineskip}%
  \section{#2}\label{sec:#1}\markboth{\thesection.\ #3}{}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{mainresult}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{claim}[proposition]{Claim}
\newcommand{\tableheading}[2]{%
 \refstepcounter{table}\label{tab:#1}\noindent\textbf{Table \thetable.} #2}
\title{Tuza's conjecture for split graphs}
\author{Tyler Hicks}
\date{}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Tuza's conjecture for split graphs}{top}
\begin{center}
{\LARGE\bfseries\color{ink}Tuza's conjecture for split graphs\par}
\vspace{8pt}
{\large Tyler Hicks\par}
\end{center}
\vspace{5pt}
\begin{abstract}
Let $\nu(G)$ be the maximum number of pairwise edge-disjoint triangles in a
graph $G$, and let $\tau(G)$ be the minimum number of edges meeting every
triangle. We prove that $\tau(G)\le 2\nu(G)$ for every finite simple split
graph $G$. Fix a partition into a clique of size $n$ and an independent
set. We represent the choices in a maximum packing of triangles meeting the
independent set by a forest. By rooting its components, we can leave any
prescribed matching of eligible clique edges unused. This lets us compare
triangle packings and cuts in the same residual graph. For $n\le15$, an
integer calculation leaves four profiles, which we exclude by hand.
For $n\ge16$, two random cuts give necessary inequalities for a
counterexample. An exact rational certificate rules them out on twelve
intervals, the last of which has no upper bound.
\end{abstract}


\bigskip
\noindent A graph is \emph{split} if its vertex set can be partitioned into a clique
and an independent set. Tuza~\cite{tuza} conjectured that every finite simple graph has a set of at most
$2\nu(G)$ edges meeting all its triangles. We prove this for split graphs.
\begin{mainresult}\label{thm:main}
Every finite simple split graph $G$ satisfies $\tau(G)\le 2\nu(G)$.
\end{mainresult}
\noindent The constant is sharp: $K_4$ has $\nu=1$ and $\tau=2$.

\vfill
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\vfill
\clearpage
\papersection{the-reduction}{The reduction and the proof}{The reduction}
Fix a split partition \(V(G)=K\sqcup I\) and write \(n=|K|\). Throughout,
\(n\) is the size of this specified clique, not the order of \(G\).
We place no restriction on the number of vertices in \(I\), their degrees,
or the multiplicities of their neighborhoods in \(K\).

\paragraph{Related work.}
Bonamy et al.~\cite{threshold} proved the conjecture for threshold graphs.
Chahua and Gutiérrez~\cite{chahua} treated split graphs of minimum degree
at least \(3|V(G)|/5\). Uyar~\cite{uyar} gives Lean proofs for \(n\le8\)
(hence for \(K_9\)-free split graphs) and, for arbitrary \(n\), when every
vertex of \(I\) has degree at most three. Traverso Gianini~\cite{eventual}
proves the result for sufficiently large \(n\) and gives a separate
computer-assisted argument for \(n\le14\). A subsequent draft~\cite{traverso}
gives the explicit sufficient bound \(n\ge 1{,}656\).
We give one argument for \(n\le15\) and another for all \(n\ge16\);
neither uses those special cases as an input.

\paragraph{Why the residual graph matters.}
A triangle is \emph{pure} if it lies in \(K\), and \emph{mixed} otherwise.
A mixed triangle has a unique vertex in \(I\). At any such vertex the
opposite clique edges of edge-disjoint mixed triangles form a matching.

Choose a maximum packing of mixed triangles, say of size \(P\), and delete
its \(P\) clique edges from \(K\) to obtain \(H\). Let \(\beta(H)\) be the
minimum number of edges left uncut by a cut of \(H\). The basic reduction
of Traverso Gianini~\cite[\S2]{traverso} gives
\[
  \nu(G)\ge P+\nu(H),\qquad \tau(G)\le 2P+\beta(H).
\]
Indeed, any packing in \(H\) can be added to the mixed packing. For the
cover, take the deleted clique edges and the uncut edges of \(H\) in a
maximum cut. This meets all pure triangles. At each vertex of \(I\), the
remaining pairs form a bipartite graph with matching number at most the
number of mixed triangles packed there, or we could enlarge the mixed
packing. König's theorem now gives the remaining cover at a total cost of
at most \(P\) edges. Thus \(\beta(H)\le2\nu(H)\) would suffice. The
difficulty is that both estimates must concern the \emph{same} \(H\).
We also exploit savings in the cover before imposing the final comparison.

\paragraph{Guide to the argument.}
Section~\ref{sec:the-mixed-packing} organizes the alternative clique edges of the mixed packing into
a forest. Section~\ref{sec:the-finite-case} handles \(n\le15\), using only the unshifted form
of \eqref{eq:fixed-grouped-rounding} from the later cut argument. For \(n\ge16\), Section~\ref{sec:the-packing-inequality} proves
a packing inequality by independent exchanges. Its only output needed
elsewhere is \eqref{eq:pressure-output}. Section~\ref{sec:vacancy-pairs} obtains two covers by examining the unused
sites in the outside neighborhoods.

Sections~\ref{sec:reserving-replacements}--\ref{sec:the-terminal-choices} reserve replacements for packed pure triangles. Section~\ref{sec:the-union-graph}
compares two continuations of this procedure on their union; Section~\ref{sec:cuts-after-the-last-opening}
bounds a cut for each continuation separately. Section~\ref{sec:the-surviving-labels} counts the
common neighbors that remain. Sections~\ref{sec:two-signed-cut-bounds} and~\ref{sec:gaussian-cuts} use two random cuts of
an earlier state: one starts at the neighborhoods of an edge, the other
uses a Gaussian direction. An error term in the first estimate has no
fixed sign. We control it only after adding the second estimate.

Section~\ref{sec:the-final-separation} excludes the resulting inequalities. The calculations operate
on integer profiles and rational bounds over real intervals, not on a
census of graphs. Section~\ref{sec:results-and-reproduction} describes the checks and Appendix~\ref{sec:numerical-certificates} records
the numerical data and witness construction. The computations verify
the arithmetic; the reductions to the checked domains are proved here.

\clearpage
\subsection{Notation and dependencies}\label{sec:notation-and-dependencies}

There are two different graphs whose vertices or edges are pairs of
clique vertices. In the clique itself a pair is an \emph{edge}. In the
auxiliary forest of Section~\ref{sec:the-mixed-packing} the same pair is a \emph{vertex}. We call
the pair a \emph{label} when we want to refer to it in both settings.

\begin{center}
\begin{tabular}{@{}lp{.77\linewidth}@{}}
\toprule
Term & Meaning in the packing argument\\
\midrule
Site, row & A vertex of \(K\), a vertex of \(I\), respectively.\\[3pt]
Booking & A mixed triangle represented by a row and a label.\\[3pt]
Slot & A place for one booking. A fixed slot specifies one label; an
active slot allows a choice between two labels.\\[3pt]
Class & A component of the forest. Exactly one label in each class is
left unused by the mixed packing; this is its root.\\[3pt]
Leave & The graph \(H\) of these roots on \(K\), in which a pure packing
can be added.\\[3pt]
Book & A triangle in the chosen pure packing of \(H\).\\[3pt]
Lock, arms & When a book is opened, its lock is the edge set aside and
its arms are the other two edges.\\[3pt]
Reporter & A common neighbor of the endpoints of a label in the graph
currently being tested. The two incident edges form a wedge.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Quantities carried into the last step.}
Section~\ref{sec:normalization-and-the-contradiction-hypothesis} defines \(p,m,t,x\) as densities: respectively the maximum
mixed packing size, leave size, active slot count and chosen pure
packing size, each divided by \(n^2\). The main packing need not maximize
the total number of triangles. The possible gain beyond it is measured
by \(v-x\), where \(v=\nu(G)/n^2-p\). The quantity \(D=m-4v\) controls how
much a cut can improve on a random cut. Counts in Sections~\ref{sec:the-finite-case} and~\ref{sec:vacancy-pairs} are
not divided by \(n^2\). Section~\ref{sec:the-packing-inequality} makes its own choices and uses local
notation, in particular a different \(D\).

\paragraph{Which choices must agree?}
The mixed packing and its leave are chosen together. For a fixed set
of labels, assignments to the outside vertices may change in the
matching tests; one need not make those changes simultaneously. In
contrast, when several edges are requested to replace pure triangles,
their replacements must coexist. The reservation steps in
Sections~\ref{sec:reserving-replacements}--\ref{sec:the-terminal-choices} therefore address sets of requests rather than individual edges.

The two terminal opening procedures have a common initial segment.
Their union bounds the number of reports; no packing is assumed to
realize both continuations at once. Finally, the two cuts in Section~\ref{sec:two-signed-cut-bounds}
need not agree. Each imposes a necessary inequality on the same packing
statistics, so one can add the inequalities without adding the cuts.
\clearpage

\papersection{the-mixed-packing}{The mixed packing and its alternatives}{The mixed packing}

Let \(K\) be the specified clique, \(n=|K|\). We may take \(n\ge2\) since otherwise there is no
triangle. Its vertices are called sites. A \emph{row} \(y\) is a vertex outside \(K\), with
neighborhood \(N_y\subseteq K\). An edge from a row to a site is a spoke of that row. A
\emph{label} is a pair of distinct sites. Booking label \(ab\) at row \(y\) means inserting the
mixed triangle \(yab\) in a packing. A family of bookings is feasible precisely when the labels
are all different and the booked pairs at any one row are disjoint in their endpoints.

We use König's bipartite matching theorem \cite{konig}. Among a prescribed set of pairs across a
cut, one can meet all the pairs by at most as many vertices as there are edges in a largest
matching. To recall the proof, take a maximum matching and follow alternating paths from
unmatched vertices on the left, first by nonmatching edges and then back by matching edges. No
unmatched right vertex is reached, since that would enlarge the matching. The unreached left
vertices and reached right vertices meet every edge and contain exactly one endpoint of each
matched edge, with no unmatched vertex. For a row, taking the spokes to these vertices covers
the corresponding triangles. To \emph{buy} an edge means to include it in the cover. The cost
counts distinct edges.

Hall's criterion \cite{hall} follows as well. If no matching saturates the left part then a
vertex cover smaller than that part exists. The left vertices outside the cover have all their
neighbors in its right portion, so they outnumber their neighbors. Conversely such a set
precludes saturation.

For a graph on the sites, a \emph{reporter} of a pair is a common neighbor of its endpoints in
the indicated graph on the sites. We also use the triangle-free edge bound of Mantel
\cite{mantel}: summing endpoint degrees over edges gives at most \(n e\) in a triangle-free
graph with \(e\) edges, and at least \(4e^2/n\) by Cauchy--Schwarz. Hence \(e\le n^2/4\).

\subsection{A flexible presentation}\label{sec:a-flexible-presentation}

In this subsection we use ordinary counts. Let \(P\) be the maximum size of a mixed packing. A
presentation has \(P\) slots on rows. A fixed slot specifies a label, and an active slot at a
row with center \(a\) and leaves \(b,c\) permits either \(ab\) or \(ac\). Require:

\begin{itemize}
\item
  All sites of a slot are distinct neighbors of its row. Within a row all supports are disjoint, counting \textbf{both} leaves even though only one will be used.
\item
  The fixed labels are all distinct; denote their set by \(F\). The vertices of an auxiliary
  graph are the labels of \(J^*=K_n-F\). Each active slot is an edge of this graph between its
  two options.
\item
  The auxiliary graph is a forest with no repeated edge. In each nontrivial component every slot has the same center, called its anchor.
\end{itemize}

Call the components \textbf{classes}, including isolated labels. If a class has \(s\) slots then
it contains \(s+1\) labels. Choose one label as its root, and at each slot book the option
farther from that root in the tree. Each nonroot label is then used exactly once. The disjoint
supports make these genuine bookings. A matching of \(J^*\) uses at most one label per class,
since any two labels of the same nontrivial class share the anchor. Thus one can leave every
edge of any prescribed matching unused by choosing the roots suitably.

For example, a tree with labels \(ab,ac,ad\) and slots joining consecutive labels can leave
\(ac\) unused by booking \(ab\) and \(ad\). It can instead leave \(ab\) unused by booking \(ac\)
and \(ad\). It cannot leave both \(ab\) and \(ac\) unused. The graph on the labels is a path
here, even though the labels themselves form a star on the sites.

All-fixed maximum mixed packings are presentations. Choose a presentation maximizing the number
of active slots; ties may be broken by maximizing the number of nontrivial classes, then
minimizing the sum of their squared slot counts. These choices precede any choice of roots. The
arguments which contradict maximality by introducing another active slot need not preserve the
secondary choices.

The \emph{leave} \(H\) consists of the roots, one per class. Choose these roots and a pure
packing \(\mathcal Q\) in \(H\) so that its size is as large as possible over all root choices.
Equivalently, it is a largest edge-disjoint family of triangles in \(J^*\) using at most one
label per class, since any such family can be realized by choosing its labels as roots. The
mixed bookings made with these roots together with \(\mathcal Q\) give an actual packing in
\(G\). We do not assume it is a maximum packing of \(G\).

Section~\ref{sec:the-finite-case} uses only a largest mixed packing, with no further choice of presentation. For \(n\ge16\) we use the full presentation just chosen.

\subsection{Normalization and the contradiction hypothesis}\label{sec:normalization-and-the-contradiction-hypothesis}

Assume \(\tau(G)\ge2\nu(G)+1\). Write \(\nu=\nu(G)\), \(r=1/n\) and use densities, dividing
counts of edges, slots and triangles by \(n^2\) unless counts are specifically requested. The
persistent notation is \[
\begin{aligned}
 M&=\binom n2/n^2=(1-r)/2,& p&=P/n^2,& m&=M-p=|E(H)|/n^2,\\
 t&=\text{active slot density},& \phi&=p-t,& x&=|\mathcal Q|/n^2,\\
 v&=\nu/n^2-p,& D&=m-4v,& \Omega&=D-t-2r^2.
\end{aligned}
\] Thus \(J^*\) consists of \(H\) and \(tn^2\) nonroots. In particular \(x\le v\). Buying all clique edges covers every triangle. Hence \begin{equation}\label{eq:normalized-counterexample}
2(p+v)+r^2\le M,\qquad 3m+D\ge2M+2r^2.
\end{equation} For a cut write \(W(R)\) for the density of crossing edges minus that of noncrossing edges of
a graph \(R\) on the sites. For a row with \(k\) slots, the matching number in \(J^*[N_y]\) is
at most \(k\): leave a proposed matching unused by rooting, erase the bookings of the row, and
install the matching. Buying all fixed labels, the uncut labels of \(J^*\), and at most \(k\)
additional spokes at each row therefore covers the graph. Indeed the remaining mixed problem in
each row is bipartite, and every pure triangle has an uncut label. The normalized price is at
most \[
 (p-t)+(m+t-W(J^*))/2+p.
\] Compare with \(\tau(G)/n^2\ge 2(p+v)+r^2\). For every cut we have \(W(J^*)\le \Omega\). Independent fair signs have mean gain zero. In particular \begin{equation}\label{eq:packing-and-cut-domains}
0\le x\le v\le m/4,\qquad \Omega\ge0.
\end{equation} Section~\ref{sec:vacancy-pairs} will strengthen the bound for \textbf{every} cut of the same graph.

One other input to the initial data will be the pressure inequality of
Section~\ref{sec:the-packing-inequality}. Its output applies to any starting packing, hence to ours. If
\(A_N,B_N\) are the coefficients specified in the final separation, that inequality is used only
in the form \begin{equation}\label{eq:pressure-output}
2v-x>A_N+.220(1/N-r)+B_N(M/2-p-v).
\end{equation} Here \(N\) is a lower bound on the clique order in a specified interval. Since
\(M/2-p-v\ge0\) by \eqref{eq:normalized-counterexample}, the coefficients of this term may be decreased. The pressure
proof may make its own auxiliary maximizations. They do not change the meaning of \(p,t,H,x\)
elsewhere in the proof.

\papersection{the-finite-case}{The finite case: clique size at most fifteen}{The finite case}

All counts in this section are whole numbers. The only result needed from another section is the
\textbf{unshifted} graph inequality \eqref{eq:fixed-grouped-rounding} with \(w=1\); its proof in Sections~\ref{sec:a-cut-from-one-vertex}--\ref{sec:a-fixed-rounding-loss-for-grouped-wedges} is
independent of this section. No opening procedure, choice of active slots, or enumeration of
graphs is required here.

\subsection{Two bounds from the same mixed packing}\label{sec:two-bounds-from-the-same-mixed-packing}

Let \(K\) be the clique of a split partition, of order \(2\le n\le15\); orders zero and one have
no triangle. Write \(M=\binom n2\). A row is a vertex outside the clique, with its neighborhood
in \(K\). A mixed triangle uses one row and a pair of clique sites. Choose a largest packing of
mixed triangles. Write \(p\) for its size, \(P\) for its set of \(p\) clique pairs, \(H=K-P\)
for the graph of unused clique pairs, and \(m=e(H)\). Take a largest triangle packing of \(H\),
of size \(q\); it coexists with the mixed packing. In a counterexample, \begin{equation}\label{eq:base-cover-budget}
2(p+q)+1\le\tau\le M.
\end{equation}

Keep \(P\) fixed but distribute its pairs among their possible rows, as disjoint pairs within
each row, maximizing the sum of squares of the numbers of vacant sites. In row \(i\) there are
\(k_i\) assigned pairs and \(v_i\) sites not used by them, called vacancies. Let \(Q\) be the
graph of pairs lying among the vacancies of some row. Each such pair belongs to \(P\), or we
could enlarge the mixed packing. Put \[
 a=e(Q),\qquad V=\max_i v_i,\qquad
 q_i=\#\{\text{pairs in }Q\text{ assigned to row }i\}.
\] Use \(V=0\) if there are no rows. Thus \(\sum_i q_i=a\).

For one row \(i\), move all its \(q_i\) such pairs to rows witnessing them as vacancies. This is
feasible, even with repeated recipients, since the moved pairs are disjoint. If \(b_j\) are the
recipient multiplicities, maximality of the sum of squares gives \[
 q_i(v_i+q_i)\le\sum_j b_jv_j-\sum_j b_j^2\le q_i(V-1).
\] In particular \begin{equation}\label{eq:owner-vacancy-constraint}
q_i>0\quad\Longrightarrow\quad v_i+q_i+1\le V.
\end{equation} Moving just one pair likewise shows that if its owner has one vacancy then every witness has at least three vacancies.

For any cut of \(K\), the crossing pairs of \(H\) read in row \(i\) have matching number at most
\(k_i-q_i\). Otherwise, after the transfer for that row, replace its remaining triangles by a
larger matching of crossing pairs. By König's theorem at most \(k_i-q_i\) edges from this row
cover all these crossing pairs. We do not need the transfers to work at different rows
simultaneously: they prove separate matching bounds for one fixed \(H\). Buy \(P\) and all the
uncut pairs of \(H\), and use these row covers. By \eqref{eq:base-cover-budget}, \begin{equation}\label{eq:first-base-cut}
\operatorname{mc}(H)\le L:=m-2q-1-a,\qquad
 n(W-2a)\ge m,\qquad W:=m-4q-2.
\end{equation} Indeed \(2L-m=W-2a\), and a uniform cut into parts of sizes differing by at most one has mean crossing size at least \((m+m/n)/2\).

\subsection{Prices of the vacancy components}\label{sec:prices-of-the-vacancy-components}

Give all sites of each connected component of \(Q\) the same fair sign, independently across
components. Let \(T\) be the sum of \(\binom b2\) over the component sizes \(b\). Buy all
within-side clique pairs. Every row with no assigned pair is already covered, since its sites
are all tied. In each row with \(k_i>0\) buy the edges from the row to its smaller sign class.
If \(S_i\) is the sum of signs in that row, the expected total cost is \((M+T)/2+p-I/2\), where
\[
 I=\sum_{i:k_i>0} (\mathbb E|S_i|-v_i).
\] Each summand is nonnegative: all vacancies in a given row have one sign, so condition on that sign and use convexity. Hence \eqref{eq:base-cover-budget} requires \begin{equation}\label{eq:base-vacancy-price}
W\ge p-T+I.
\end{equation}

If \(a=0\), all \(v_i\le1\) and \(I\ge p/4\). In fact for \(k=1,\ldots,7\) the mean absolute sum
of \(2k+1\) independent fair signs, minus one, is \((2k+1)\binom{2k}k/4^k-1\ge k/4\), by the
binomial sum. Removing the last sign decreases the mean by at most one, so the same lower bound
holds with \(2k\) sites and no vacancy.

Suppose \(a>0\), so \(V\ge2\). By \eqref{eq:owner-vacancy-constraint}, \begin{equation}\label{eq:base-owner-lower-bounds}
I\ge
 \begin{cases}
 2a& V=2,\\
 a& V=3,\\
 0& V\ge4 .
 \end{cases}
\end{equation} For \(V=2\) each owner of a pair of \(Q\) has \(q_i=1,v_i=0\), and its tied pair contributes
at least two. For \(V=3\) an owner with \(q_i=1\) has at most one vacancy. An owner with
\(q_i=2\) has no vacancy, and two tied pairs give mean absolute sum at least two, whether or not
tied to one another. Extra independent signs cannot lower the mean; adding sites to one sign
block cannot lower it either, by convexity and symmetry.

For \(V=2\) we also have \begin{equation}\label{eq:base-singleton-row-bound}
2W\ge p+a.
\end{equation} Use independent signs on \emph{all} sites instead, buying the pairs of \(Q\) when they cross
to take care of rows with no assigned pair. In \eqref{eq:base-vacancy-price} this replaces \(T\) by \(a\). Each
of the \(a\) owners just described contributes at least one on independent signs. Every other
occupied row contributes at least \(-k_i/2\): for two vacancies even the absolute sum on four
sites has mean \(3/2\), and adding independent signs does not decrease it. Thus the new sum is
at least \(a-(p-a)/2\), proving \eqref{eq:base-singleton-row-bound}.

A clique of size \(V\) in \(Q\) uses \(\binom V2\) pairs to join \(V\) sites. Consequently the sum of \(b-1\) over the nonsingleton component sizes is at most \[
 h=a-\binom{V-1}2.
\] If the support of \(Q\) is disconnected, \(h\ge2\) and \(T\le\binom h2+1\) by convexity, concentrating the available sum of \(b-1\) on one component except for one unit.

If instead its support is connected on \(b\) sites, let \(d\) count incidences of \(P\) on those
sites. The cut separating them in \(H\) gives \(d\ge2a+(b(n-b)-L)_+\), where
\(z_+=\max\{z,0\}\). We have the stronger form of \eqref{eq:base-owner-lower-bounds} \begin{equation}\label{eq:base-class-size-cost}
I\ge d/2+a\mathbf{1}_{V=2}.
\end{equation} To see this, count the \(s\) occupied sites of a row inside the tie. Its contribution is at
least \(s\) if it has no vacancy or all its vacancies are in the tie. Otherwise there is just
one vacancy outside, and we get at least \(s-1\ge s/2\) for \(s\ge2\). At \(s=1\) the occupied
site has a mate outside the tie, in addition to the vacancy outside it. The three signs are
independent and have mean absolute sum \(3/2\), giving at least \(1/2\) after subtraction. For
\(V=2\) the \(a\) distinct owners in \eqref{eq:base-owner-lower-bounds} each contribute at least one beyond their
half share, since \(s\ge2\) and \(v_i=0\).

\subsection{Two complementary cuts from the pure packing}\label{sec:two-complementary-cuts-from-the-pure-packing}

Let \(R\) be the graph obtained by removing the \(3q\) packed edges from \(H\). It is
triangle-free. A report on an edge means a common neighbor of its ends in \(R\). If two edges in
the same packed triangle have different reporters, use the two resulting triangles in place of
one. Their \(R\)-edges are distinct, since neither reporter belongs to that packed triangle.
Thus if two edges have reports, all three have exactly the same single reporter.

Let \(A\) count packed triangles with this last property. Let \(B\) count those with at least
two reports on one edge, called the lock; their other two edges, called arms, have no reports.
The remaining \(q-A-B\) packed triangles have in total at most one report apiece.

First delete from \(H\) only the \(B\) locks. In the resulting graph take \(S=R\) in
\eqref{eq:fixed-grouped-rounding}. There are \(A\) three-leaf groups and at most \(q-A-B\) two-leaf groups, with no
repeated closing pair. Therefore \begin{equation}\label{eq:base-grouped-cut}
4L\ \ge\ 8m-16q+2(q-A-B)-n^2-1.
\end{equation}

For a second cut, form \(J\) by adding to \(R\) all three edges of each triangle counted by
\(A\) and both arms of each triangle counted by \(B\). We claim that \(J\) has at most
\(4(A+\lfloor B/2\rfloor)\) triangles. Here are the details of this small exchange argument.

Each triangle of type \(A\) and its reporter form a complete graph on four sites. These account
for all triangles of \(J\) using just one added edge, and all those using two edges of the same
packed triangle. Consider a further triangle, the target, using \(s=2\) or \(3\) added edges
from different packed triangles. Call the third site of each of the latter triangles, off the
target, its satellite. The satellites are distinct by edge-disjointness. We try to keep the
target and replace each of the \(s\) old triangles by a triangle on a different old edge and two
\(R\)-edges. Success increases the packing by one.

For an old triangle of type \(B\), use its lock \(a_i b_i\), with \(a_i\) on the target and
\(b_i\) the satellite. This offers at least two choices of reporter. Intersecting locks can
conflict only on equal choices since their tips are not reporters for one another. With disjoint
locks a conflict requires each reporter to be an endpoint of the opposite lock. If \(a_i a_j\)
is not in \(R\), the only such choices are the mutual satellites \(b_j,b_i\).

\begin{itemize}
\item
  If a type \(A\) occurs, its reporter lies outside every involved old triangle: it is adjacent
  in \(R\) to a site shared with that triangle. Use this reporter with the satellite and either
  endpoint of the added edge. Conflicts can only come from equal reporters using the same target
  endpoint. With at most one lock choose its reporter first, avoiding the possible single
  \(R\)-edge of the target, which excludes at most one option. Assign distinct endpoints to the
  added edges by orienting the target cyclically, respecting the chosen lock endpoint. With two
  locks there is no \(R\)-edge of the target. Choose different compatible reporters for the
  locks: among any two choices each, at least two pairs of choices are unequal, and at most one
  unequal pair can conflict. The type \(A\) reporter can then conflict at only one endpoint.
\item
  With three locks and all \(a_i\) distinct, restrict each list to two choices. The three
  pairwise conflicts forbid at most \(3\cdot2<8\) selections. Otherwise exactly two \(a_i\)
  agree. The third lock is disjoint from both. A choice there affects at most one of those two
  lists since it must be that lock's satellite to conflict. We can choose different reporters on
  the first two locks.
\item
  With two locks and one \(R\)-edge of the target, intersecting locks meet at the shared end of
  the arms. Neither touches the \(R\)-edge, so choose different reporters. For disjoint locks,
  if this edge is not \(a_1a_2\), it removes at most one option from one list, leaving at least
  two pairs of choices against at most one conflict. Finally, if it is \(a_1a_2\), both arms
  have the same third site opposite their locks. Exclude \(a_2\) from the first list and \(a_1\)
  from the second. Only the mutual satellite choices can conflict. This is forced only if the
  original lists were exactly \(\{a_2,b_2\}\) and \(\{a_1,b_1\}\).
\end{itemize}

Thus the only possible extra triangles come from pairs of type \(B\) triangles whose two
reporter sets are exactly the opposite locks, with a common site opposite the locks. Each such
pair gives at most four target triangles, one for each choice of an arm from each. Each lock has
at most one partner, since its reporters determine the opposite edge. This proves the claim.

Writing \(j=e(J)=m-3q+3A+2B\), take the cut separating the neighborhood of each vertex of \(J\)
from its complement. Summing these cut sizes gives the sum of squared degrees minus six times
the number of triangles. Cauchy's inequality and \eqref{eq:first-base-cut} now imply \begin{equation}\label{eq:base-second-cut}
n^2L\ \ge\ 4j^2-24n(A+\lfloor B/2\rfloor).
\end{equation}

\subsection{Exact integer check and the last four profiles}\label{sec:exact-integer-check-and-the-last-four-profiles}

The following check uses only \eqref{eq:base-cover-budget}, \eqref{eq:first-base-cut}--\eqref{eq:base-second-cut}. For \(2\le
n\le15\), use \(0\le m\le M\), \(0\le q\le\lfloor m/3\rfloor\), \(0\le a\le p=M-m\). Keep a
tuple only if \eqref{eq:base-grouped-cut}--\eqref{eq:base-second-cut} hold for some \(A,B\ge0\) with \(A+B\le q\). At
\(a>0\) try \(2\le V\le n\) with \(\binom V2\le a\) and either the disconnected bound or \(V\le
b\le\min(n,h+1)\) with \(\binom b2\ge a\). Write \(b=0\) for the disconnected test. At \(a=0\)
use \(4W\ge5p\) and record \(V=b=0\) by convention. The loop is supplied as
\texttt{base\_check.py} in the companion. Its output is \[
\begin{array}{c|rrrrr}
 n&m&q&a&V&b\\\hline
 15&54&0&1&2&2\\
 15&56&1&1&2&2\\
 15&58&2&1&2&2\\
 15&62&9&9&3&0 .
\end{array}
\]

In the first three rows \(W=p+1\) and the only tied pair is an edge \(uv\) of \(Q\). Equations
\eqref{eq:base-vacancy-price} and \eqref{eq:base-class-size-cost} force \(I=2\) and \(d=2\). Thus no other pair in \(P\) touches
\(u\) or \(v\). As \(p>\lfloor n/2\rfloor\), some other row has an assigned pair \(xy\). If that
row has two vacancies they are \(u,v\), so \(xu,yv\) are both in \(H\) and would replace \(xy\)
by two mixed triangles. With at most one vacancy the row contributes strictly positively to
\(I\) by the independent sign bound, in addition to the two already paid by the owner of \(uv\).
Either way we have a contradiction.

In the last row \(p=43,\ W=24,\ h=8\). By \eqref{eq:base-vacancy-price}--\eqref{eq:base-owner-lower-bounds} we need \(T\ge28\). The
only disconnected component sizes permitting this are \(8,2\): except for the partition \(7+1\)
of the available eight units of \(b-1\), the largest possible sum of binomial coefficients is
\(\binom72+\binom32=24\). Thus \(T=29\), so \(I\le10\). The nine edges of \(Q\) on these
components include exactly one cycle, necessarily a triangle because \(V=3\). An owner with
\(q_i=1,v_i=1\) must own an edge of that triangle by the single-pair transfer following
\eqref{eq:owner-vacancy-constraint}. Every other owner with \(q_i=1\) contributes at least two. An owner with
\(q_i=2\) has no vacancies and contributes at least four if both pairs lie in the same
component, at least two otherwise. Only one such owner can use both components, since the
smaller component consists of just one edge. Summing gives \(I\ge2a-3-2=13\), a contradiction.
This proves the base case.

\papersection{the-packing-inequality}{A packing inequality from auxiliary exchanges}{The packing inequality}

We use the sites and rows defined in Section~\ref{sec:the-mixed-packing}, with counts divided by \(n^2\) unless otherwise stated. The
auxiliary packing in this section is chosen independently of the presentation in Section~\ref{sec:the-mixed-packing}. In
particular, \(t,D,F\) have local meanings in this section. Put \[
 r=1/n,\qquad M=\binom n2/n^2,\qquad D_{\mathrm{stop}}=M/2-\nu/n^2.
\] Here \(\nu\) is the \textbf{unnormalized} maximum number of edge-disjoint triangles. In statements about a single matching, degrees, or finite sets of requests we use ordinary counts.

\begin{proposition}\label{prop:packing-inequality}
Suppose \(\tau>2\nu\), where \(\tau\) is the minimum number of edges meeting all triangles. Take
\textbf{any} packing of mixed density \(p\) and pure density \(x\), and put \(v=\nu/n^2-p\). If
\(N\le n<N'\) in the following table, then \begin{equation}\label{eq:pressure-statement}
2v-x>a+\sigma D_{\mathrm{stop}}+\gamma(1/N-r).
\end{equation}
\end{proposition}
\tableheading{pressure-parameters}{Parameters for Proposition~\ref{prop:packing-inequality}.}
 All finite decimals in this paper are exact. Use \(\gamma=.220\) except in the row \(N=48\), where \(\gamma=.223\).

\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
\(N\) & \(N'\) & \(a\) & \(\sigma\) \\
\midrule
16 & 20 & .04040 & .485 \\
20 & 24 & .04650 & .470 \\
24 & 28 & .05045 & .455 \\
28 & 32 & .05400 & .445 \\
32 & 36 & .05630 & .432 \\
36 & 40 & .05811 & .426 \\
40 & 48 & .05927 & .427 \\
48 & 64 & .06165 & .413 \\
64 & 90 & .06250 & .410 \\
90 & \(\infty\) & .06500 & .410 \\
\bottomrule
\end{tabular}
\end{center}

At a packing that cannot be improved in the sense below, the unoccupied clique edges support
only small matchings in the rows. A cut can therefore leave many clique edges out of the cover:
few edges incident with the rows suffice to finish it. Sections~\ref{sec:leaving-the-reciprocal-pairs-in-the-graph}--\ref{sec:a-graph-used-only-to-find-a-cut}
bound those matching sizes, Sections~\ref{sec:marking-nonedges-and-choosing-a-cut}--\ref{sec:three-consequences-of-the-cut-lemma} build the cuts, and Sections~\ref{sec:opening-at-two-reporters}--\ref{sec:correcting-the-neighborhood-cut} refine them when few
alternatives are available for replacing a packed triangle. Section~\ref{sec:combining-the-bounds}
combines the estimates. Different tests can use different cuts and different hypothetical
replacements; their counts all refer to the same fixed packing.

\subsection{The packing and the cover test}\label{sec:the-packing-and-the-cover-test}

Choose a packing of maximum total density \(t\ge p+x\) subject to having pure density \(X\le
x+2(t-p-x)\). Among ties minimize \(C+T\), defined below. Thus a move adding one triangle to the
total at a net increase of at most two in the pure count is impossible. We call this the
improvement rule. Write \[
 D=M/2-t,\qquad F=\text{graph of unoccupied clique edges},\qquad
 R=e(F)/n^2=(1-r)/4-2X+D.
\] Buying all clique edges gives \(D\ge D_{\mathrm{stop}}>0\). If \eqref{eq:pressure-statement} fails then \begin{equation}\label{eq:pressure-failure}
X\le a+\sigma D+\gamma(1/N-r).
\end{equation} Indeed \(X\le 2v-x-2(D-D_{\mathrm{stop}})\). The mixed triangles at a row \(u\) use a
matching of clique edges on \(N_u\). We call them the pairs of \(u\); \(u\) is their owner.
Pairs at different rows are always distinct as edges, not necessarily disjoint as sets of sites.

For a graph \(S\) on the sites and a cut of the sites with \(k n^2\) crossing edges in \(S\),
buy all clique edges except those crossing edges. The remaining clique edges form a bipartite
graph. At each row \(u\), buy the edges to a minimum vertex cover of its remaining graph on
\(N_u\). By König's bipartite matching theorem (Section~\ref{sec:the-mixed-packing}) the cost there is
at most the matching number of \(S[N_u]\). This covers every original triangle, including the
pure ones. Hence if \(b\) is an upper bound on the sum of these matching numbers divided by
\(n^2\), then \begin{equation}\label{eq:row-matching-cut-test}
k\le 2D+b-d,\qquad d=2r/N-1/N^2\le r^2.
\end{equation} We retained the extra unit in \(\tau\ge 2\nu+1\). If we use a larger graph to choose the cut, we must deduct any of its crossings outside \(S\) before applying \eqref{eq:row-matching-cut-test}.

A \emph{reporter} of \(ab\) in a graph is a common neighbor of \(a,b\). Unless indicated, take
reporters in \(F\), which is triangle-free by the improvement rule. A packed pure triangle with
reports on two edges has just one common reporter on all three: otherwise two distinct reporters
on different edges give two edge-disjoint triangles in place of one. Let \(C\) count these
triangles. In the other pure triangles any edge with a positive report count is called the
\emph{lock} and the other two edges its \emph{arms}. Let \(U,I,Y\) count respectively those with
one, two, or at least three reports. Triangles with no reports do not contribute. Thus
\(U+I+Y+C\le X\).

If two mixed pairs \(ab,cd\) at the same row have all four edges between them in \(F\), then
their reporter sets are exactly \(\{c,d\}\) and \(\{a,b\}\). An extra reporter \(z\) on \(ab\)
would give the mixed pair \(bc\) and pure triangles \(abz,acd\) instead. Call this a reciprocal
block. Let \(T\) count \textbf{both} mixed pairs of every such block; their mates are unique.
These are the counts in the tie-break above.

For \(j\ge3\) put \(y_j\) equal to the density of pure triangles whose lock has at least \(j\)
reporters. Thus \(y_3=Y\). \emph{Open at \(j\)} by adding the two arms of each of these
triangles to \(F\), obtaining \(S_j\) of density \(R+2y_j\). Each opening in this section starts
at the original \(F\). Lemma~\ref{lem:reservation}, proved in
Section~\ref{sec:proof-of-the-reservation-lemma}, explains the role of the threshold.

\begin{lemma}\label{lem:reservation}
Start from any triangle-free graph and a family of edge-disjoint triangles outside it, each with
a designated lock having at least \(s\ge3\) reporters in the graph. Add the arms. A set of at
most \(s\) requested edges in this enlargement can be made available simultaneously: replace
every touched triangle by its lock and two edges of the old graph, avoiding all requests and all
other replacements. For \(s\ge4\), \(s+1\) requests also work unless the request graph is a star
plus isolated edges or the disjoint union of at most two stars. For \(s=3\) the four edges of a
simple path work if the enlargement is triangle-free.
\end{lemma}
In particular \(S_j\) is triangle-free, for any triangle in it would be three requests giving an
improvement. One may add a formal triangle on an old mixed pair \(ab\) with enough reporters by
giving it a fresh isolated third site \(\delta\). Requesting \(a\delta\) forces a real pure
replacement of \(ab\). The symbols \(\delta\) are then discarded: the old mixed pair is removed
and only the actual triangle is counted. Such pendant arms do not create triangles.

\subsection{Leaving the reciprocal pairs in the graph}\label{sec:leaving-the-reciprocal-pairs-in-the-graph}

In what follows, letters for sets also denote their densities. Fix the integer \(K\) from Table~\ref{tab:mark-cut-constants} below, between five and nine. Let \(B\) consist of the mixed pairs with fewer than \(K\)
reporters in \(F\). Partition it as \begin{equation}\label{eq:mixed-pair-partition}
B=Z+O+T+J+L.
\end{equation} The first two types have zero and one report respectively. The next two have two reports:
reciprocal pairs and all remaining pairs, respectively. The last type has between three and
\(K-1\). A pair in \(J\) is \emph{internal} if both reporters belong to its owner's
neighborhood; otherwise it is external. Define \[
 Q=J-\frac1{n^2}\sum_u\min\{j_u,z_u/2\},\qquad Q\ge J-Z/2,
\] where \(j_u,z_u\) count internal \(J\) and all \(Z\) at row \(u\).

\begin{claim}\label{clm:reciprocal-pair-bound}
In \eqref{eq:row-matching-cut-test}, \(S=F\cup T\) permits \(b=B-Q-L\).
\end{claim}
First, the reporters of any internal \(J\) pair \(ab\) lie on distinct \(Z\) pairs at its owner.
Write them as \(c,d\). If \(c\) is not matched, install \(ac\) at that row and replace \(ab\) by
the pure triangle \(abd\). If \(c\) is on \(cu\), \(u\ne d\), with a reporter \(z\), do the same
and replace \(cu\) by \(cuz\), choosing the name \(a\) so \(a\ne z\). There is no collision
since \(d\) is not on \(cu\). If \(cd\) itself is matched, \(ab,cd\) would be reciprocal. This
proves the assertion.

At a row compare a maximum matching on \((F\cup T)[N_u]\) with the old matching consisting of
\(Z,O,T\) at this row. The symmetric difference consists of alternating paths and even cycles.
Call a path with one more new edge than old a \emph{surplus path}. The new size minus the old
size is at most the number of these paths. We prove that each such path needs both ends on
internal \(J\) pairs (possibly the same pair), and two distinct interior \(Z\) edges.

Write a path as \(v_0,\ldots,v_{2k-1}\), from \(a\) to \(c\). Its new edges are the consecutive
even-odd pairs. Within its own sites, keeping the two ends and using the same old matching, take
a shortest surplus path and then minimize the number of new edges from \(T\). In particular
there is no \(F\) edge from an even index to a later odd index other than its partner. Delete
the old interior pairs and those old pairs met at the ends; install the new edges at the row.
Only the distinct end pairs have to be restored, as pure triangles. There are at most two.
Success gives an improvement.

Each new edge in \(T\) belongs to another owner. For every reciprocal block touched designate
one new edge \(A_i\) of that block and write \(B_i\) for its mate. No end of the path is on a
\(B_i\): an end would see both sites of \(A_i\) by \(F\), giving a shortcut. In fact two new
edges from the same block cannot occur, by the same shortening between them. Free \(A_i\) by
choosing one of the two cross matchings between \(A_i\) and \(B_i\) at the block's owner. These
use only \(F\), preserve the occupied sites there, and do not meet the new matching in an edge.
In fact different blocks cannot interfere. Write the designated edges in path order, from the
even to the odd site, as \(u_i w_i\). For \(i<j\), a common possible wire requires a site of
\(A_i\) in \(B_j\) and one of \(A_j\) in \(B_i\). By the shortcut rule these can only be
\(w_i\in B_j\), \(u_j\in B_i\). Replace the two designated edges by \(u_i u_j,w_i w_j\) in \(F\)
and reverse the intervening alternating segment. This gives the same length with two fewer edges
from \(T\). Thus the block orientations are independent.

For a pair \(aa'\) touched at \(a\), at most one reporter can be blocked \emph{through \(a\)}:
the new partner of \(a\) if that edge is in \(F\), or a site in \(B_i\) if the first edge is
\(A_i\). In the latter case two such sites would give \(B_i\) a third reporter \(a'\), as
\(aa'\ne A_i\). Call this a direct threat. Use the symmetric convention at \(c\).

If a single pair \(ac\) is touched at both ends, avoid the two direct threats when possible.
Otherwise there are exactly two reporters. If one is off the path the corresponding threat comes
from a block, and we can prescribe its orientation to avoid this spoke. If both are on the path,
\(ac\) is an internal \(J\) pair and its two reporters lie on distinct interior \(Z\) edges, as
desired.

For separate end pairs the other sites \(a',c'\) of the pairs are off the path. At a pair with
at least three reporters, or an internal \(J\) pair, discard the direct threat. At an external
\(J\) pair choose an outside reporter. We detail why these choices suffice.

\begin{itemize}
\item
  A retained nondirect candidate \(z\) for \(aa'\) can interfere only through \(a'z\), so only
  if \(a'\in B_i\) and \(z\in A_i\). This prescribes one orientation at that block. The index of
  \(z\) must be even, since an odd index gives a shortcut or a direct threat. At the other end
  the indices are odd. Two pure restorations conflict only if each uses a reporter on the
  opposite pair. For nondirect candidates the only such choices are \(c'\) and \(a'\), both
  unconstrained. No internal \(J\) candidate can cause such a conflict.
\item
  An outside reporter \(z\) is never on the path or on the opposite pair. A direct threat to it
  comes only from \(A_i=\{a,v_1\}\) with \(z\in B_i\). The orientation avoiding \(az\) also
  avoids the edge between \(v_1\) and the other site of \(B_i\), the only possible nondirect
  prescription from the opposite end there. Thus the prescribed choice can be fixed and the
  block removed. If both outside choices prescribe at the same block, the sole new edge is
  \(ac\). Distinct choices in its mate are avoided by the same orientation; for identical
  choices use the other reporter at one end instead. That reporter is not in the mate by the
  direct-threat bound, and the other restoration uses an outside site.
\item
  For two nondirect restorations choose the reporters to avoid a reciprocal collision, possible
  since such a collision can arise only with two pairs having at least two candidates each. If
  both constrain the same block, the two spokes to be avoided join distinct sites of \(A_i\) (by
  parity) to distinct sites of \(B_i\) (the off-path mates). They are avoided by the same
  orientation.
\end{itemize}

Since the paths are vertex-disjoint, counting the two ends of each path bounds the excess by
\(j_u\), and counting its two interior \(Z\) edges bounds it by \(z_u/2\). Summing proves Claim~\ref{clm:reciprocal-pair-bound}.

\subsection{Matching bounds after a single opening}\label{sec:matching-bounds-after-a-single-opening}

Let \(P\subseteq A\subseteq O\) be the following two sets. In both, the sole reporter \(c\) of a
mixed pair \(ab\) belongs to its owner's neighborhood. It is either unmatched there or matched
on some \(cd\). In \(P\) we require \(c\) to be unmatched or \(cd\) to have at least three
reporters in \(F\). In \(A\) we require \(c\) to be unmatched or \(cd\) to have some reporter in
\(F\) outside \(\{a,b\}\). At least three reporters imply the latter condition, so these are
nested as stated.

Use \(S=S_j\) for \(3\le j\le K\). Call mixed pairs with at least three reporters in \(S\) good;
call the others bad. Write \(b_j\) for the density of bad pairs and \(w_j\) for their total
number of reports divided by \(n^2\). At each row choose a maximum matching on \(S[N_u]\) and
compare it with the old matching of bad pairs. Write \(x_j\) for the total number of surplus
paths divided by \(n^2\). As before, \(b_j+x_j\) pays the matching term in \eqref{eq:row-matching-cut-test}. We
show \begin{equation}\label{eq:single-opening-at-three}
b_3+x_3\le B-L+(Z+P)/2.
\end{equation} For \(4\le j\le K\) abbreviate \((b_j,w_j,x_j)\) by \((b,w,\xi)\). We will use \begin{equation}\label{eq:single-opening-bounds}
\begin{aligned}
 A+T\le b&\le B-L,\\
 \max(A+2T,b-Z,2b-2Z-O)&\le w\le 2b-A,\\
 2(j-3)\xi&\le 2b-w,\\
 2(j-2)\xi&\le 2B-w,\\
 2(j-3)\xi&\le 2Z+A-P+2\min(B-b,J+L+O-A).
\end{aligned}
\end{equation}

\textbf{Persistence.} At \(j\ge4\), each \(T\) pair keeps exactly its two reporters. If
\(ab,cd\) are reciprocal and \(z\) is a new reporter of \(ab\), replace them by the mixed pair
\(ac\) and pure triangles \(abz,cdb\). The requests \(ac,az,bz,bc,bd\) include a path of length
three, so the reservation lemma applies even for \(j=4\). Similarly every \(A\) pair remains
single. With \(c\) unmatched, use \(ac\) and \(abz\). With \(c\) matched on \(cd\), let \(w\) be
the reporter of \(cd\) outside \(\{a,b\}\) in the definition. Neither \(aw\) nor \(bw\) is in
\(S\), since \(c\) sees all three sites. If \(ad\in S\) use \(ad,abc,cdw\), again with a
three-edge path among the five requests; similarly \(bd\notin S\). Now a new reporter \(z\)
differs from \(d,w\), so \(ac,abz,cdw\) works. These improvements are impossible. This proves
the first two lines of \eqref{eq:single-opening-bounds} by counting surviving pairs and initial reports.

\textbf{Lengths.} Shorten each surplus path on its own sites, keeping its ends, with respect to
\(S\) and the old bad matching. Let \(k\) be its number of new edges, so there are \(k-1\)
intervening old bad pairs. Its ends are unmatched or on good pairs. Let \(h\) count the distinct
touched good pairs with fewer than \(j\) initial reporters, called \emph{low} here; the others
are \emph{high}. We claim \begin{equation}\label{eq:matching-path-deficiency}
k\ge j-h.
\end{equation} Indeed a shorter path will allow us to remove all intervening bad pairs and touched good
pairs, install the \(k\) new edges, and restore each touched good pair as a pure triangle. Thus
we gain one and add at most two pure triangles.

For \(j\ge4\) there cannot even be a single \(S\) edge between two distinct good pairs.
Otherwise mix this edge and choose a reporter on each good pair outside the opposite pair,
possible from three choices. The two reporters are distinct by triangle-freeness. The five
requests include a path of length three. In particular, for separate end pairs the available
reporters of one avoid the other pair.

For \(k\le j-3\) restore each touched good pair through a reporter in \(S\) avoiding the path
matching. A pair touched twice loses at most two choices, and each separately touched pair loses
at most one. There are at most \(j\) requests unless two separate pairs are touched and
\(k=j-3\). In that event choose distinct reporters; the requests include a three-edge path
through a path end and its reporter. For \(k=j-2\) and \(h\le1\), use a formal pendant arm for
each high pair as in Section~\ref{sec:the-packing-and-the-cover-test}. This takes at most \(j\) requests except with one low and one high
pair. Again the two spokes of the low pair and its incoming edge form a three-edge path. Finally
if \(k=j-1\) and \(h=0\), the only case with \(j+1\) requests uses two formal arms. The
requested graph has two disjoint paths of length two and at least one isolated edge, not an
exceptional shape.

At \(j=3,k=1,h=0\) at most three requests suffice using formal arms. In particular no \(S\) edge
joins distinct high pairs. If \(k=1,h=1\), use a genuine reporter of the low pair avoiding the
other end and its mate if present. With the other end matched high, the four requests form a
simple path starting at the formal site; otherwise three requests suffice. For \(k=2,h=0\), only
two distinct touched high pairs require attention. They are disjoint locks with no edges between
them in \(F\). If both new edges belong to \(F\), restore the two high pairs avoiding those
edges. If just one belongs to \(F\), it touches exactly one high pair. Restore the ordinary lock
touched by the other edge first, avoiding the forbidden \(F\) edge. If this ordinary lock is
disjoint from the first high pair and has all four cross edges to it in \(F\), choose a reporter
outside the first pair; the forbidden edge touches that pair so does not exclude this choice.
Thus at most one further option is lost on the first high pair, and at most two on the second.
Both can be restored. Finally, if both edges hit opened triangles, these are distinct since the
new edges are disjoint. Apply the four-lock list claim from Section~\ref{sec:proof-of-the-reservation-lemma} to
the two ordinary and two formal locks, with at least three options each. This is neither a star
nor the exception since the high pairs are disjoint and have no edges between them. This proves
\eqref{eq:matching-path-deficiency}.

\textbf{Counting the first and last pairs at three.} At \(j=3\) an end on a newly good pair can
be counted against \(2(B-L-b_3)\) over all paths. Any other end \(v\) is unmatched or on an
initially high pair, and has a first bad pair \(ab\) reached via \(va\), by \eqref{eq:matching-path-deficiency}. If
\(ab\) has an \(S\) reporter \(z\ne v\), remove it and the high pair if present; mix \(va\) and
restore \(ab\) through \(z\). With a high pair include its formal request: the four requests are
the path \(\delta,v,a,z,b\), even if \(z\) is the high pair's other site. So \(ab\) has no
initial reporter or has just \(v\) and is in \(P\). It cannot be counted from both directions:
with one intervening bad pair, \eqref{eq:matching-path-deficiency} requires at least one newly good end. This gives
\(2x_3\le 2(B-L-b_3)+Z+P\) as claimed.

\textbf{Counting longer paths.} For \(j\ge4\), read the first \(j-3\) old bad pairs from each
end. Read one more from ends that are unmatched or on a high pair. These prefixes exist by
\eqref{eq:matching-path-deficiency}. At each visited pair the only possible current reporter is the preceding site. To
see this, let the end be \(v\), its partner \(v'\) if any, and the visited pairs \(a_i b_i\) in
order, entered at \(a_i\). Suppose \(a_i b_i\) has a reporter \(z\) different from its preceding
site. Then \(z\ne v\), since for \(i>1\) the edge \(va_i\) would shorten the path. Remove the
first \(i\) pairs and the end pair if present. Mix the \(i\) incoming edges and restore \(a_i
b_i\) through \(z\). The two spokes avoid all incoming edges. For an unmatched end or a high end
with a formal arm this costs at most \(i+3\le j+1\) requests, including a path of length three
through \(a_i,z\).

For a low good end \(i\le j-3\). Restore \(vv'\) through a reporter avoiding \(a_1\) and, if
\(z=v'\), avoiding \(a_i,b_i\). These latter prohibitions together cost at most two choices when
\(i=1\) or \(i>1\), since respectively \(a_i=a_1\) or \(va_i\) is absent. They prevent the only
possible collision between the two restorations. The mate \(v'\) is off the prefix, and the
total is at most \(i+4\le j+1\) with the same three-edge path. Again we have an improvement,
proving the assertion about visits.

A bad pair with \(t'\) current reports can receive at most \(2-t'\) visits, since opposite
visits have distinct preceding sites. There are at least \(2(j-3)\xi\) visits, or
\(2(j-2)\xi-2(B-b)\) with the extra visits. This gives the third and fourth lines of
\eqref{eq:single-opening-bounds}.

Finally omit the first visit from each end. Each remaining visit to a pair with a positive
initial count is to an initial single whose reporter belongs to the preceding visited bad pair.
If that preceding pair was positive too, it had its own reporter outside the single, so the
single is in \(A\setminus P\) and can be counted only once. Otherwise charge this visit to its
initial zero predecessor. A zero in both prefixes cannot have an initially positive successor in
either prefix: such a successor would itself be in both prefixes and would have zero current
reports. Thus a zero pays at most twice, for two visits or one visit and its successor. Writing
\(z_+\) for the density of initial zeros now good gives \[
 2(j-3)\xi-2(B-b)\le 2(Z-z_+)+A-P.
\] Since no \(A\) or \(T\) has been lost, \(B-b-z_+\le J+L+O-A\). This finishes \eqref{eq:single-opening-bounds}.

\subsection{A graph used only to find a cut}\label{sec:a-graph-used-only-to-find-a-cut}

Write \(z_j\) for \(y_j\) plus the density of still packed pure triangles having a pair with at
least four reporters in \(S_j\). At such a triangle only that pair has any reports: distinct
reporters on different edges would allow the two replacement triangles, since the four required
spokes form a simple four-edge path and are simultaneously available by the reservation lemma.
In particular no triangle in \(C\) qualifies, and \[
 y_j\le z_j\le X-C.
\] Every remaining uncounted intact triangle has at most three reports in total, by the same argument.

For \(j\ge5\), add the arms of this extra batch to \(S_j\) and call the result \(S_j^+\). It is
triangle-free. Indeed, if a triangle in it uses arms from \(h\) new triangles, we can replace
these by their locks and ordinary reporter wedges using the reservation lemma on \(S_j\),
avoiding any old edges of the proposed triangle. There are at most \(3+h\) requests in \(S_j\),
enough if \(j\ge6\) or \(h\le2\). At \(j=5,h=3\) we need the six spokes to avoid the two
exceptional shapes of the lemma. The three locks cannot form a star: the tips and third sites at
a common center are all distinct, so three single arms from those triangles cannot form a
triangle.

If two locks meet, any three disjoint-in-edges reporter wedges suffice: the wedges for the
meeting locks have distinct centers and together contain a three-edge path (each reporter is
outside the two locks). If the locks are disjoint choose three distinct reporters. Choose at the
first lock outside the third, then at the second avoiding the first choice and its conflicts.
Each previous choice costs at most two options including the distinctness requirement: if it
lies on the new lock it is not a candidate anyway, and otherwise only equality matters. At the
third the first costs at most one, so four options suffice. Three distinct wedge centers cannot
occur in the exceptional shapes. Thus a triangle in \(S_j^+\) would always yield a pure
improvement.

In any graph with density \(h\) and triangle count \(m_3\), the expected density crossing the cut whose one shore is the neighborhood of a uniform site is \[
 \frac{\sum_i d_i^2-6m_3}{n^3}\ \ge\ 4h^2-6m_3/n^3,
\] by counting degrees in that neighborhood and subtracting twice its internal edges. Apply this
to \(S_j^+\), deduct all added arms, and use \eqref{eq:row-matching-cut-test} on \(S_j\). Since \(4h^2\ge8a
h-4a^2\), for every real \(a\) we obtain \begin{equation}\label{eq:augmented-graph-neighborhood-bound}
2D+b_j+x_j+2(z_j-y_j)-d\ge8a(R+2z_j)-4a^2,\qquad j\ge5.
\end{equation} Also \(R+2z_j\le1/4\), since the expected crossing density cannot exceed the density.

\subsection{Marking nonedges and choosing a cut}\label{sec:marking-nonedges-and-choosing-a-cut}

A short quantitative cut lemma will be used several times. We give its proof here, including the
details of the small rational calculation. Let \(S\) be a triangle-free graph on the sites, of
density \(H\). Mark some of its nonedges, symmetrically, \textbf{including every loop}. Write
\(\mathcal L\) for half the sum of mark-list lengths divided by \(n^2\), so loops contribute
\(r/2\). Let \(\mathcal W\) count, divided by \(n^2\), the two-edge paths in \(S\) with unmarked
endpoint pair, each counted once. Optionally specify a set \(\mathcal T\) of unmarked pairs,
each with exactly two reporters in \(S\), no two having the same unordered pair of reporters.
Let \(|\mathcal T|\) denote its ordinary size.

\Needspace{18\baselineskip}\tableheading{mark-cut-constants}{Constants for the mark and cut inequalities.} The
last three columns are the density slope, the upper eligible degree and the upper low degree
respectively. A dash means no recoloring.

\begin{center}\small
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
\(N\) & \(K\) & \(\rho\) & \(s\) & \(E_0\) & \(V_0\) & \(\lambda\) & \(g\) & \(e\) & \(l\) \\
\midrule
16 & 5 & .302 & 3.25 & .0109 & .0111 & .23 & .20 & 5 & 5 \\
20 & 5 & .2855 & 4 & .0141 & .0145 & .23 & .22 & 5 & 6 \\
24 & 5 & .274 & 4.5 & .01305 & .01355 & .23 & .22 & 7 & 7 \\
28 & 6 & .2644 & 5 & .01301 & .01385 & .23 & .22 & 7 & 7 \\
32 & 7 & .2578 & 5.625 & .01388 & .01416 & .21 & .22 & 9 & 9 \\
36 & 7 & .250 & 6.125 & .01375 & .01465 & .20 & .20 & 9 & 9 \\
40 & 7 & .2488 & 6.25 & .0124 & .01295 & .20 & .18 & 9 & 9 \\
48 & 9 & .2409 & 7.875 & .01455 & .01516 & .17 & .22 & 11 & 11 \\
64 & 8 & .238 & 9 & .0135 & .014 & 0 & 0 & -- & 13 \\
90 & 8 & .230 & 9 & .0093 & .0093 & 0 & 0 & -- & 13 \\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:marked-cut}
For the row of the table corresponding to \(n\), suppose \(u=H/2-\rho/4\ge0\). There is a cut with crossing densities \(c_S,c_{\mathcal T}\) on \(S,\mathcal T\) satisfying \begin{equation}\label{eq:marked-cut-lemma}
\begin{aligned}
 2H-c_S-c_{\mathcal T}&\le\mathcal L+\mathcal W/s+E_0-gu-\lambda|\mathcal T|/n^2,\\
 H&\le\mathcal L+\tfrac23(\mathcal W/s+V_0-gu).
\end{aligned}
\end{equation}
\end{lemma}
 The second line concerns only the marks. Thus it need not be used with the same marks as the first.

\subsubsection{A random priority order}\label{sec:a-random-priority-order}

Give each site an independent fair sign and take an independent uniform order of the sites. At
each site read the sign of the earliest entry on the union of its neighbor list and its mark
list, reversing that sign on a mark. Use the resulting signs as a preliminary cut. For an edge
with degrees \(i,j\) the two neighbor lists are disjoint. At its first end let \(k\) be the
number of marks in the other neighbor list and \(b\) the number of other marks there, meaning
marks at the first end outside that neighbor list. Thus \(k\ge1\) by the loop and the mark-list
length is \(\ell_i=k+b\). Use primes at the second end. Put \(z=i+j\) and let \(H'\) be the size
of the union of the two combined lists. Then \[
 2\Pr(\text{uncut})=(j-k+i-k'+b+b')/H',\qquad
 H'\ge\max(z,i+\ell_i,j+\ell_j).
\] Here the mark shared by two lists contributes twice to the numerator, a site present in just
one combined list contributes once, and an entry read with opposite signs contributes zero.
These weights follow by conditioning on the earliest site in the union. Equivalently the doubled
crossing bias is at most \((k+k')/z\).

For \(N<64\), a site is eligible if \(4\le i\le e\) and \(2\ell_i\le i\). Choose a uniform
independent pivot among \(m=48\) positions (\(m=64\) at \(N=48\)), using dummy positions when
necessary. At each eligible neighbor of the pivot, set its sign opposite the majority of its
neighbors' signs, retaining its sign on a tie. These sites are independent in \(S\), so the
gains add. The probability of activating the first end is \(p_i=i/m\) if eligible, and zero
otherwise; likewise at the other end. For \(N\ge64\) all these probabilities are zero.

For \(i>0\) put \(c_i=\binom{2a}a/4^a\), \(a=\lfloor i/2\rfloor\). This is the mean absolute sum
of \(i\) independent fair signs divided by \(i\), by the binomial recurrence (the mean increases
on adding one step by the probability of a current zero). In particular it is nonincreasing in
\(i\). Condition on the order and cancel opposite readings of the same sign among the neighbors
of a site of degree \(i\). Each cancellation needs a neighbor reading a mark outside the
neighborhood, since a reading as a neighbor inside would give a triangle. The expected number of
cancellations is at most the sum over the neighbors of \(b'/(j+\ell_j)\) in the notation above.
After \(a'\) cancellations, the readings grouped by sign have expected absolute sum at least
\((i-2a')c_i\): splitting a repeated coefficient into independent unit coefficients can only
decrease the expectation by convexity, and \(c_{i-2a'}\ge c_i\) when the difference is positive.
Thus the expected increase in the cut at this site, doubled, is at least \[
 p_i\left[c_i\left(i-2\sum_{j\sim i}\frac{b'}{j+\ell_j}\right)
               -\sum_{j\sim i}\frac{k+k'}z\right].
\] In these sums the indices stand for sites with the displayed degrees, so repeated neighbors' degrees are counted with multiplicity.

\subsubsection{Crossing the additional pairs}\label{sec:crossing-the-additional-pairs}

Here assume \(N<64\). Put \(\delta=2.32\) for \(N\le28\), \(2.7\) for \(N=32\), and \(3\) otherwise. At a site of degree \(i\ge2\) reserve one quarter of the excess \[
 \epsilon_i=(\ell_i-\delta_i i)_+,\qquad
 \delta_i=\delta-(1+\delta)/i.
\] For degree one use \(\delta_i=5\); at isolated sites no reserve is needed. Subscript \(+\) denotes the positive part.

For a pair of \(\mathcal T\) put \(z=i+j\) and let \(h\) count the common marks. Initially its
crossing probability is at least \((z-2)/(2z+2h)\). In fact the exact numerator with denominator
twice the list union size is \(z+\ell_i+\ell_j-4-2h\), since there are two shared neighbors.
Bound the union size above by \(z+\ell_i+\ell_j-2-h\) and use \(\ell_i+\ell_j\ge2h+2\) (the
loops). If one end is eligible, \(z\ge6\) and \(2h\le\min(z-4,e-2)\). The event that neither end
activates is independent of the initial signs and order. Hence the final crossing probability is
at least \[
 \frac{z-2}{2z+\min(z-4,e-2)}\left(1-\frac{\min(z,2e)}m\right)\ge\lambda.
\] For the last inequality clear the denominator, test \(6,e+2,2e\) using concavity between these points, then use monotonicity.

With neither end eligible, \(2h\le\delta z-2\delta-4+\epsilon_i+\epsilon_j\). By the tangent to the reciprocal at \(2+\delta\), the probability is at least \[
 (2+\delta)^{-1}-\frac{\epsilon_i+\epsilon_j}{(2+\delta)^2(z-2)}.
\] The first term is at least \(\lambda\). At degree \(i\) there are at most \(\min(\binom
i2,n-1-i)\) incident pairs in \(\mathcal T\) by distinctness of their reporter pairs. This is at
most \(4i\) for \(n<48\), \(5i\) for \(n<64\). As \(z-2\ge i\), both resulting charges are
within the reserved quarter of the excess.

\subsubsection{Reducing to degree pairs}\label{sec:reducing-to-degree-pairs}

For an edge with degrees \(i,j\) put \(\Delta=(i-j)^2/(ij)\). To bound the excess in the first line of \eqref{eq:marked-cut-lemma}, take at its first end \[
\begin{aligned}
 U_{ij}&=1/i+(1-p_i-p_j)/z-1/s,\\
 F_{ij}&=p_i(1-c_i)+(j-k)U_{ij}\\
 &\quad + b\left(\frac1{\max(z,i+k+b)}-\frac1i+
                   \frac{2p_j c_j}{i+k+b}\right)
         +\tfrac12((k+b)/i-\delta_i)_+ .
\end{aligned}
\] Let \(R_{ij}\) be the maximum of \(F_{ij}+F_{ji}-\Delta\) over eligible states and legal
\(k,b\) at both ends. We may relax to \(1\le k\le j\), \(0\le b<N'-z\), with the eligibility
condition, since the \(b\) marks avoid the union of both neighborhoods. When \(N\ge64\) there is
no excess term and it suffices to use \(F_{ij}=(j-1)(1/i+1/z-1/s)_+\).

Here are the algebra and normalization. Sum twice the uncut probability plus two per edge,
subtracting the doubled recoloring gain. At each end subtract \(\ell_i/i\) for the marks and
\((j-k)/s\) for the wedges (each unmarked wedge is counted twice), and add \(\epsilon_i/(2i)\)
for the reserve. Bound the uncut terms with \(H'\ge z\) on \(j-k,i-k'\) and with
\(H'\ge\max(z,i+k+b)\) on \(b\), symmetrically on \(b'\). Use \(2-j/i-i/j=-\Delta\) and
\(k+k'=z-(j-k+i-k')\). This gives exactly the indicated upper bound. Isolated sites need no
estimate. For the second line the corresponding upper bound, after multiplying \(H-\mathcal L\)
by three and subtracting \(2\mathcal W/s\), uses \[
 R_{ij}=\tfrac32\left[(j-1)(1/i-2/(3s))_+
                    +(i-1)(1/j-2/(3s))_+-\Delta\right],
\] by the same identity and \(\ell_i\ge k\ge1\). Thus for the two lines it remains to bound \(\sum R_{ij}/(2n^2)\) by \(E_0-gu\) and \(V_0-gu\), respectively.

When both degrees exceed \(l\), both prices are nonpositive. Indeed \(l+1\ge3s/2\), and neither
end is eligible. For the first price the outside marks \(b\) cannot increase the bound over
\(b=0\): below the excess threshold their coefficient is nonpositive, and beyond it the part
above threshold contributes at most \((1/(1+\delta_i)-1/2)/i\) per mark. Since
\(\delta_i\ge1.76\) here whenever used, only \((j/i-1.76)_+/2\) need be absorbed at \(i\le j\),
and \(\Delta\) suffices.

For \(N\ge64\) it also suffices to consider \(j<64\) on edges with \(i\le13\) in the calculation
below. If \(j\ge64\) the cut price is at most \(2-2(j-1)/27\), and the mark price at most
\(1.5\) times that bound. For the cut, use \(1/(i+j)\le1/j\), or, when the positive part
vanishes, \(-\Delta\) directly. For the mark use \(1/j<2/27\). Both bounds are below \(-1.5\).

\subsubsection{A supporting line for all high degrees}\label{sec:a-supporting-line-for-all-high-degrees}

Fix one of the prices. Choose \(0<q\le.75\), \(2q\ge g\). A site is low for this calculation if its degree is at most \(l\). Set \[
 P_0=\max_{i,j\text{ low}}\frac{R_{ij}+2q}{s/i+s/j},\qquad
 G_j=\max_{i\text{ low}}(R_{ij}-sP_0/i+q)
\] over positive degrees with \(i+j<N'\); at \(N\ge64\) we may instead use all low degrees and
\(j<64\), by the tail bound. The calculation verifies \(P_0>0\). Pay \(sP_0/i-q\) on each low
incidence; this covers low-low edges. At a high site of degree \(j\) with \(v s\) high
neighbors, the remaining payment, plus \(q\) per incidence, is at most \(qj+(j-vs)G_j\). Divide
by \(s\) and bound it by the maximum \(\Phi(v)\) of the following lines: \[
 qv,\qquad (q+G_j)j/s+(-G_j)_+v\quad(q+G_j\ge0).
\] Omitted lines are dominated by \(qv\), including the degree tail. All line intercepts and slopes are nonnegative.

Write \(h\) for the high fraction, \(zn\) for the largest induced high degree (\(z=0\) if none),
and \(\theta=s/n\). The neighbors of a site attaining this degree are independent, and thus have
high degree at most \((h-z)n\). The remaining high sites have high degree at most \(zn\).
Therefore \[
 \frac{\sum R_{ij}}{n^2}
 \le\theta\big[(1-h)P_0+z\Phi((h-z)/\theta)+(h-z)\Phi(z/\theta)\big]
             -q(\rho+4u).
\] Increase \(\theta\) to \(s/N\) and use \(2q\ge g\). For each pair of lines, the remaining
expression at fixed \(z/h\) is convex in \(h\), since the quadratic coefficient is nonnegative.
At fixed \(h\) maximize the concave quadratic in \(0\le z\le h\). The function \texttt{check} in
the companion certificate supplies \(q\) on intervals partitioning \([0,1]\), checks the two
endpoints for each pair of lines by this rule using the values in
Section~\ref{sec:data-for-the-packing-inequality}, and compares with \(2E_0\) or \(2V_0\). This proves
\eqref{eq:marked-cut-lemma}; the first line follows for some actual cut by expectation.

\subsection{Three consequences of the cut lemma}\label{sec:three-consequences-of-the-cut-lemma}

From \eqref{eq:pressure-failure}, \[
 2R\ge(1-r)/2-4a-4\gamma(1/N-r)\ge\rho,
\] since \(\sigma\le1/2\) and the last inequality holds at \(r=1/N'\) (use zero at infinity). Put \(u_0=R/2-\rho/4\), \(E=E_0-gu_0\), \(V=V_0-gu_0\) and define \[
 W(k)=U+3Y+2I+3C+\sum_{j=4}^{k-1} y_j-(k-1)y_k,\qquad 4\le k\le K.
\] This counts all reports on pure triangles except for the locks with at least \(k\) reports, by summing the tails.

\begin{itemize}
\item
  In \(F\), mark loops, all mixed pairs with at least \(K\) reports and all pure locks with at
  least \(K\) reports. There are \(\mathcal L=r/2+t-X-B+y_K\) marks in the convention of Section~\ref{sec:marking-nonedges-and-choosing-a-cut}.
  The unmarked wedge count is at most \(O+2T+2J+(K-1)L+W(K)\), since the two ends of each wedge
  in \(F\) form an occupied pair. The second line of \eqref{eq:marked-cut-lemma} gives \begin{equation}\label{eq:high-threshold-mark-bound}
B\le X-2D+y_K+r/2+
   \tfrac23\left(V+\frac{O+2T+2J+(K-1)L+W(K)}s\right).
\end{equation}
\item
  Again in \(F\), mark loops, mixed pairs with at least three reports, and pure locks with at
  least \(k\) reports. This time the mark density is \(r/2+t-X-B+L+y_k\). Take \(\mathcal T=T\):
  its reporter pairs are distinct since they are the actual mixed mates. Use the resulting cut
  in \eqref{eq:row-matching-cut-test} on \(F\cup T\) with Claim~\ref{clm:reciprocal-pair-bound}. For each \(4\le k\le K\) the first line of
  \eqref{eq:marked-cut-lemma} now gives \begin{equation}\label{eq:reciprocal-cut-bound}
0\le3X-D+(3r-1)/4+y_k+E+
   \frac{O+2T+2J+W(k)}s-\lambda T-Q-d.
\end{equation}
\item
  For \(4\le j\le K\) mark in \(S_j\) the loops, good mixed pairs, all opened locks, and the
  extra locks counted by \(z_j\). This gives \(\mathcal L=r/2+t-X-b_j+z_j\). Unmarked wedge
  density is at most \(w_j+3(X-z_j)\) by Section~\ref{sec:a-graph-used-only-to-find-a-cut}. Here \(u=u_0+y_j\). With no additional pairs,
  combining \eqref{eq:row-matching-cut-test} and \eqref{eq:marked-cut-lemma} gives \begin{equation}\label{eq:opened-graph-cut-bound}
0\le3X-D+(3r-1)/4+z_j+E-(4+g)y_j+
   x_j+\frac{w_j+3(X-z_j)}s-d.
\end{equation}
\end{itemize}

All the terms refer to the same packing, although the cuts need not be the same.

\subsection{Opening at two reporters}\label{sec:opening-at-two-reporters}

Lowering the opening threshold to two may introduce triangles. We do not have a bound on the row
matchings there. Instead, we use that graph to choose a cut and then count only the crossings in
\(S_j\). We first determine all its triangles. Let \(J_2\) consist of \(F\), the three edges of
each triangle in \(C\), and the two arms from each pure triangle with at least two reports on
its lock. In this section call the latter triangles \emph{double} (this includes those with more
reports). When using an edge from one of the added triangles we call the old triangle a donor.
The donor can be replaced using its lock and a reporter wedge in \(F\), or, for a \(C\) donor,
either remaining edge and its common reporter.

Two double triangles \(xab,xcd\) are \emph{twins} if the locks \(ab,cd\) have precisely the
reporter sets \(\{c,d\},\{a,b\}\) respectively. The common site \(x\) is the apex and
\(a,b,c,d\) are the tips. Each double triangle has at most one twin because its reporter set
determines the opposite lock. Write \(f\) for the density of twin pairs, so \(2f\le I\).

\begin{claim}\label{clm:triangles-at-two-reports}
The only triangles of \(J_2\) are the four faces of each tetrahedron formed by a \(C\) triangle
with its reporter, and the four triangles formed by two twin arms with their common apex and a
free edge between tips. The graph \(G=J_2\cup T\) has in addition the four faces of each
reciprocal block, whose two mixed pairs are the opposite edges of a tetrahedron. In particular
the numbers of triangles divided by \(n^2\) in \(J_2,G,F\cup T\) respectively are \begin{equation}\label{eq:tetrahedron-counts}
4(C+f),\qquad 4(C+f)+2T,\qquad 2T.
\end{equation}
\end{claim}
First apply the second cut argument of Section~\ref{sec:two-complementary-cuts-from-the-pure-packing} to the graph obtained from the clique by removing the
mixed pairs of Section~\ref{sec:the-packing-and-the-cover-test}. The current pure packing is maximum there: a larger packing could be reduced
to one extra pure triangle, contradicting the improvement rule. The residual graph \(R\) of Section~\ref{sec:two-complementary-cuts-from-the-pure-packing}
is \(F\) here, and the types \(A,B\) of that section are \(C\) and the double donors. The
argument therefore classifies the triangles of \(J_2\). Each listed configuration supplies all
four triangles, and no triangle is counted twice: the added edges identify their donors.

Recall two details of that argument. The third site of a donor off the target triangle is its
\emph{satellite}. When the target endpoints of disjoint locks are joined by a nonfree edge, a
conflict requires the two mutual satellite choices. A \(C\) reporter lies outside every donor
sharing a target site with that \(C\) triangle.

\subsubsection{A two-edge replacement observation}\label{sec:a-two-edge-replacement-observation}

We will use the following observation for mixed pairs as well. Suppose \(ab\) is mixed and \(z\)
sees both \(a,b\) in \(J_2\). We wish to use \(az,bz\) while replacing the donors of these
edges. If \(c\) is an \(F\) reporter of \(ab\) distinct from \(z\), we may retain at least one
of \(ac,bc\) free. Indeed, each satellite lies outside \(\{a,b,c,z\}\) since \(ab\) is mixed and
\(ac,bc\) are free. In the case of a single donor with the opposite edge free, use a lock
through \(z\) avoiding the opposite tip, or a lock at the other site. A \(C\) reporter cannot be
that opposite tip. With two double donors choose the first reporter avoiding \(c\), then a
compatible second reporter as in Section~\ref{sec:two-complementary-cuts-from-the-pure-packing}. With one double and one \(C\), choose first at the double
avoiding \(c\). With two \(C\) donors, replace the first on \(z\) and its satellite. In either
case the last \(C\) donor can use at least one endpoint: its satellite spoke is undisturbed
since its reporter is not on the other donor, and at most one optional spoke is lost.

If \(ab,cd\) form a reciprocal block and \(z\) is an extra \(J_2\) reporter of \(ab\), retain
all but at most one of \(ac,ad,bc,bd\) in this observation. The satellites are outside the
block. With two donors choose first at a double lock through \(a\) or \(b\) avoiding
\textbf{both} \(c,d\); this is possible since otherwise its satellite would be an additional
reporter of \(cd\). A first lock or \(C\) replacement through \(z\) and its satellite spends no
block edge. The other replacement costs at most one. Now re-pair the two mixed pairs by a
surviving cross matching, and add \(abz\) purely. This improvement proves that the only \(J_2\)
reporters of either reciprocal pair are still the two mate sites.

This deals with triangles of \(G\) using one \(T\) edge. If a triangle uses two or three, switch
each touched reciprocal block at its owner to one of its two cross matchings. The touched owners
are different since the target edges meet. No mate contains the third target site, since it
would have to be joined by a free edge to both ends of a target pair. Two switches can collide
only by pairing the common target site to a common mate site; the mates are distinct. With three
switches, the forbidden fraction is at most \(3/4\) by the union bound. Two switches also work
if the remaining edge is free. If it has a donor, its satellite lies outside both mates since
its two incident donor edges are occupied. For a double donor avoid the one switched spoke at
its lock endpoint. For a \(C\) donor first direct the switch at one donor endpoint to miss its
reporter, choose the other switch to avoid a collision, and restore at the first endpoint. Thus
the proposed triangle would always give a gain. This completes \eqref{eq:tetrahedron-counts}.

\subsection{Few common neighbors at single reports}\label{sec:few-common-neighbors-at-single-reports}

Define a graph \(W\) disjoint from \(J_2\), consisting of the mixed pairs in \(A\) and \(T\),
and both arms of every pure triangle in \(U\). We now prove the following upper bounds on the
numbers of common neighbors \textbf{in \(J_2\)}: \begin{equation}\label{eq:single-report-neighbor-inequalities}
\begin{array}{c|cccc}
\text{edge of }W & P & A\setminus P & T & \text{arm from }U\\ \hline
\text{bound} & 1 & 3 & 2 & 1.
\end{array}
\end{equation} The reciprocal case is already proved.

\textbf{Mixed singles.} Let \(ab\) have sole reporter \(c\), internal to its row. For an extra
\(J_2\) reporter \(z\) the observation above lets us replace \(ab\) by \(abz\) and mix one of
\(ac,bc\). Thus \(c\) cannot be unmatched. Suppose \(c\) lies on \(cd\) having an \(F\) reporter
\(w\) outside \(\{a,b\}\). Neither \(aw\) nor \(bw\) belongs to \(F\). In fact \(ad,bd\) are
both outside \(J_2\). To see this for \(ad\), try mixing \(ad\) and restoring through
\(abc,cdw\). If \(ad\) has a donor, its satellite is outside \(a,b,c,d,w\) since \(ab\) is mixed
and \(ac,dw\) are free. With a double lock through \(a\) avoid \(c\), and with one through \(d\)
avoid \(w\). A \(C\) reporter is neither \(c\) nor \(w\) since \(cd\) is mixed and \(aw\)
absent. This gives the improvement. In particular every \(F\) reporter of \(cd\) is outside
\(\{a,b\}\).

Hence \(z\ne d\). Denote the set of \(F\) reporters of \(cd\) by \(V\). We could also restore
\(cd\) through any \(w\in V\) unless one of \(cw,dw\) was spent in replacing a donor. The mixed
edge and the target edges themselves do not meet these wires. A satellite equal to \(d\) forces
a double lock through \(d\) and the endpoint \(a\) or \(b\), since \(ad,bd\) are outside
\(J_2\). Its chosen reporter cannot be \(w\), as \(aw,bw\) are absent. All other collisions
require \(z=w\) or a satellite equal to \(w\). Consequently \begin{equation}\label{eq:candidate-extra-neighbors}
V\subseteq\{z\}\cup\{\text{satellites of the donors at }az,bz\}.
\end{equation} If \(z\in V\), both \(az,bz\) must be donated by \(C\) triangles: neither edge is free and
both have reporter \(c\). Neither satellite can also be in \(V\), since its edge to \(z\) would
have two reporters \(c,d\). Thus \(|V|\le2\) in every case. This proves the bound for \(P\).

For a fixed \(w\in V\), each extra \(z\) in \eqref{eq:candidate-extra-neighbors} uses the donor at \(aw\) or \(bw\).
As a satellite, \(w\) allows at most one such \(z\) per donor. If \(z=w\) is itself an extra
reporter, the two \(C\) donors just described cannot also use \(w\) as a satellite for another
target. For instance a donor \(awt\) would require \(bt\in J_2\), giving a triangle \(bwt\)
containing edges of distinct \(C\) donors, forbidden by \eqref{eq:tetrahedron-counts}. This bounds the number
of extra reporters by two.

\textbf{Pure singles.} Let \(abc\) be in \(U\) with reporter \(r_0\) on \(ab\). If \(s\ne r_0\)
sees \(a,c\) in \(J_2\), we seek to install \(abr_0,acs\) in place of \(abc\). At least one of
\(as,cs\) is donated. Write the donors, when present, as \(asu,csv\), with satellites outside
\(a,b,c,s\), distinct if both present; \(u\ne r_0\) but \(v=r_0\) is possible. We check that
they can be replaced.

\begin{itemize}
\item
  If \(cs\) is free, for a \(C\) donor on \(as\) use \(su\), and for a double lock on \(su\)
  avoid \(c\), on \(au\) avoid \(r_0\). If \(as\) is free, for a \(C\) donor on \(cs\) use
  \(cv\), and for a double lock on \(sv\) avoid \(a\). Here \(b\) cannot report \(sv\), as
  \(sb\) together with \(sa\) would give a second report on \(ab\). Neither \(a\) nor \(b\) can
  report \(cv\).
\item
  If both are donated and \(csv\) is in \(C\), restore it on \(cv\). Its reporter cannot be
  \(a,b,s,u\) since \(ca,cb,cs,su\) are occupied. Use \(su\) at the other donor if in \(C\), or
  its lock otherwise, avoiding \(r_0\) at \(au\). If instead \(asu\) is in \(C\) and \(csv\) is
  double, use \(su\) with a lock \(cv\), or with a lock \(sv\) having \(v\ne r_0\), choosing
  different reporters in the latter case. At a lock \(sr_0\) avoid \(b\) (\(a\) is impossible)
  and use \(au\) at the \(C\) donor, whose reporter is not \(r_0\) because \(sr_0\) is occupied.
\item
  For two double donors exclude \(r_0\) at \(au\) and \(b\) at \(sr_0\). If both locks contain
  \(s\) the first retains both choices and we can choose different reporters. Otherwise the only
  possible conflict is the mutual satellite choice. When both lists lose an option, \(v=r_0\)
  was already excluded at \(au\).
\end{itemize}

This proves the last bound in \eqref{eq:single-report-neighbor-inequalities}.

\subsection{Intersections of tetrahedra}\label{sec:intersections-of-tetrahedra}

The tetrahedra from \(C\) and the reciprocal blocks have density \(b_*=C+T/2\). For each free edge \(a\) let \(m_a\) be the ordinary number of these tetrahedra containing \(a\). We claim \begin{equation}\label{eq:tetrahedron-intersection-bound}
n^{-2}\sum_{a\in F}m_a(m_a-1)\le U+O-A.
\end{equation} Here we use the tie-break minimizing \(C+T\).

In one \(C\) tetrahedron switch its free center to any of the three other sites: replace the
pure triangle by the opposite face. In a reciprocal block switch its matching to either cross
matching. Each switch spends two free edges and releases two occupied edges; the two packing
counts do not change. The switched block persists in its new form. In particular the new mixed
pairs have all four free cross edges and hence are reciprocal. The improvement rule applies
after each switch, since the primary objective is unchanged.

Consider a new block on triangles other than those switched. It must use a released edge: three
free spokes at a pure triangle would already have made it a \(C\) block, and four free cross
edges between mixed pairs would already have made a reciprocal block. A reciprocal block cannot
contain just one of the new mixed pairs since its mate is already prescribed.

\begin{itemize}
\item
  At a new \(C\) block at most one of the three spokes was released. In a reciprocal switch the
  two released edges are disjoint; in a \(C\) switch the edge between their other ends is within
  the switching block and cannot belong to another pure triangle. Let \(ax\) be the released
  spoke, \(xb,xc\) the two old free ones, with \(abc\) the old pure triangle. The sites \(b,c\)
  are outside the switching block, as all edges there were either free or assigned to it. Hence
  any further reporter on \(bc\) would have persisted, impossible after the switch. No other
  edge of \(abc\) previously had a report since then \(xa\) would already be free. Thus this is
  a \(U\) triangle with a unique missing spoke.
\item
  A new reciprocal block cannot use both released edges either. If they meet, their other
  endpoints would form an old mixed pair within the switching block. If disjoint, all four sites
  would be those of the switching block. Write the new reciprocal pairs as \(ab,cd\), with
  \(ac\) the released edge. Again \(b,d\) are outside the switching block. Before the switch,
  \(ab\) had reporter \(d\). Any extra reporter \(s\) would have been lost, so \(as\) was spent.
  But \(sc\) was free before either switch releasing \(ac\) and spending \(as\); in a \(C\)
  switch \(s\) is the old center. Then \(bs,sc,bc\) formed a free triangle. Similarly \(cd\) had
  just one reporter. These are two mutual singles in \(O\setminus A\). Such couples do not share
  mixed pairs, since a sole reporter has a unique partner at its row. Each couple has a unique
  missing cross edge.
\end{itemize}

Two old blocks share at most two sites. Any triple in one contains an occupied edge belonging to
that block, which cannot be either free or assigned to the other. Thus two blocks cannot share
both edges spent on one switch. An old reciprocal block touched on a free edge disappears, and a
touched \(C\) block cannot keep its status through a different reporter: two of the latter's
spokes would already have been present, contradicting uniqueness.

For a free edge in \(c\) pure and \(u\) reciprocal blocks, sum the losses of \(C+T\) over all
switches spending that edge, in ordinary counts. Each pure block spends it in two switches and
each reciprocal block in one. The loss attributable to this edge is \[
 2c(c-1+2u)+u(c+2(u-1))\ge2(c+u)(c+u-1).
\] There is no double counting by the intersection property. Each switch must gain at least what
it loses. Every new block identified above needs its own missing edge to be released. Each such
occupied edge belongs to at most one switching block and can be released by at most two of the
switches there. Thus total gains divided by \(n^2\) are at most \(2U+2(O-A)\), counting a
reciprocal block with weight two. This proves \eqref{eq:tetrahedron-intersection-bound}.

Form \(H\) from \(G\) by removing both arms of one triangle in each twin pair. Its density \(h\) satisfies \[
 h\ge H_0=R+T+3C+2Y+I.
\] Indeed \(2f\le I\). By \eqref{eq:tetrahedron-counts} only the tetrahedron faces remain. Each edge \(a\) of
\(H\) has \(2m_a\) common neighbors, extending the multiplicity notation to all edges. Repeated
edges are free. Write \(d_i\) for ordinary degrees in \(H\).

On the four sites of a tetrahedron, the internal degrees total twelve. An exterior site with
\(j\) neighbors among them contributes at most \(1+\binom j2\). Each internal edge \(a\) has
\(2(m_a-1)\) common neighbors outside. Thus the degree sum there is at most
\(n+8+2\sum_a(m_a-1)\), with the sum over the six internal edges. Sum over the tetrahedra and
multiply by three to obtain \[
 \sum_{a=ij\in H}m_a(d_i+d_j)
 \le 3(n+8)b_* n^2+6\sum_{a\in H}m_a(m_a-1).
\] For an edge of multiplicity zero the two degrees sum to at most \(n\), and at multiplicity at
least two to at least \(4m_a+2\). Using \(\sum m_a=6b_* n^2\), adding missing terms and
subtracting repetitions gives \[
 4h^2 n^3\le\sum_i d_i^2
 \le 3(n+8)b_* n^2+n^3(h-6b_*)
    +\sum_{m_a\ge2}(m_a-1)(n+2m_a-2).
\] The last sum is at most \((n/2+1)\sum m_a(m_a-1)\). Divide by \(n^3\) and use \eqref{eq:tetrahedron-intersection-bound}. For any \(a\ge1/8\) this yields \begin{equation}\label{eq:tetrahedron-cut-bound}
(8a-1)H_0-4a^2+(3-24/N)b_*\le(1/2+1/N)(U+O-A),
\end{equation} since \(4h^2-h\ge(8a-1)H_0-4a^2\).

We also use the simpler neighborhood cut from Section~\ref{sec:a-graph-used-only-to-find-a-cut} on \(F\cup T\) itself. Its triangle count is given by \eqref{eq:tetrahedron-counts}, and Claim~\ref{clm:reciprocal-pair-bound} applies directly: \begin{equation}\label{eq:reciprocal-neighborhood-bound}
2D+B-Q-L-d\ge8a(R+T)-4a^2-12T/N.
\end{equation}

\subsection{Correcting the neighborhood cut}\label{sec:correcting-the-neighborhood-cut}

We now use the information on individual common neighbors, not just the triangle count. For \(3\le j\le K\) write \[
 \beta_3=B-L+(Z+P)/2,\qquad \beta_j=b_j+x_j\quad(j\ge4).
\] Use \(a=.2225\) here, and put \[
\begin{aligned}
 m(k)&=2(.122-.87 k/N),\\
 \Gamma&=m(1)(P+2U)+.052U+m(3)(A-P)+m(2)T,\\
 \Delta_C&=.25+2.88/N,\qquad
 \Delta_I=\tfrac12[2.88/N+(17/N-17/36)_+].
\end{aligned}
\] Our final cut comparison is \begin{equation}\label{eq:corrected-neighborhood-cut}
\begin{aligned}
 2D+\beta_j-d\ \ge\ &
 8a R-4a^2+(16a-2)(Y+I)+2y_j\\
 &+(24a-2-22/N-\Delta_C)C-\Delta_I I+\Gamma.
\end{aligned}
\end{equation} The sign of a term in \(\Gamma\) need not be positive. The matching bound on the left is on \(S_j\) alone.

\subsubsection{Choosing the cut}\label{sec:choosing-the-cut}

Use \(J_2\) and \(W\) of Section~\ref{sec:opening-at-two-reporters} and Section~\ref{sec:few-common-neighbors-at-single-reports}. At each site \(i\) let \(h_i,w_i\) be its degrees in these two graphs divided by \(n\). Let \[
 c_i=n^{-2}\sum_{k\in N_W(i)}|N_{J_2}(i)\cap N_{J_2}(k)|,\qquad
 t_i=2n^{-2}e_{J_2}(N_{J_2}(i)).
\] Expectations with subscript \(i\) are uniform over the sites. Thus \[
 \mathbb E_i h_i=2[R+3C+2(Y+I)],\qquad \mathbb E_i t_i=24r(C+f).
\] For a uniform pivot \(i\) start one shore at \(N_{J_2}(i)\). Take a maximum cut of the graph
\textbf{\(S_j\)} induced on \(N_W(i)\). With probability \(p_0=3/8\) each append its first or
its second side to that shore; otherwise append nothing. These sets lie outside the starting
shore. The initial crossing density on \(J_2\) averages \(\mathbb E_i(h_i^2-t_i)\). The sum of
the gains if appended sites moved singly averages \[
 p_0\mathbb E_i(w_i h_i-2c_i)
\] by symmetry. We must deduct twice the probability of moving both ends of an edge, and deduct the final crossing of each edge of \(J_2\) outside \(S_j\).

For the edges in \(S_j\) the first deduction is at most \(.112p_0\mathbb E_i w_i^2\). We give a
variant of the two-neighborhood argument of Erdős, Faudree, Pach and Spencer \cite[proof of
Theorem~1]{efps}. A triangle-free graph on \(v\) vertices has a cut leaving at most \(.056v^2\)
edges uncut. With \(m=t v^2>0\) edges and adjacency matrix \(B_0\), take the two disjoint
independent neighborhoods at a uniform edge on opposite sides, placing other vertices fairly and
independently. This crosses \(m/2+\operatorname{tr}(B_0^4)/(4m)\) edges in expectation: the
edges between the two neighborhoods always cross, and summing their counts over oriented edges
gives the closed walks of length four. By Cauchy, the sum of squares of the entries of \(B_0^2\)
is at least \((4m^2/v)^2/(v^2-2m)\) since their sum is at least \(4m^2/v\) and the positions of
edges are zero. The uncut fraction divided by \(v^2\) is thus at most \(t/2-4t^3/(1-2t)<.056\).
Indeed subtracting \(4(t-.157)^2(t+.314)\) from \(4t^3+t^2-.612t+.056\) leaves a positive
quadratic. For our small cut each uncut edge has both ends appended with probability \(p_0\), as
required.

\subsubsection{Returning to the graph with a matching bound}\label{sec:returning-to-the-graph-with-a-matching-bound}

For an edge outside \(S_j\), charge its final crossing probability plus twice the probability of
appending both ends. This is at most one: if both begin outside, it is exactly the sum of their
two marginal probabilities; if at least one begins inside they cannot both be appended. Thus the
omitted double triangles cost at most \(2(Y+I-y_j)\) before savings on twins.

At a \(C\) triangle, let \(b\) sites begin inside and \(z\) be appended. The saving against a cost of two on its three edges is \[
 2-(b+z)(3-b-z)-z(z-1)=2-b(3-b)+2(b-1)z.
\] This is nonnegative except possibly at \(b=0\), where its expectation is at least
\(2-6p_0=-1/4\). At its own reporter the saving is two. We may therefore charge \(2-2r+1/4\) per
triangle.

For a twin \(xab,xcd\), all four arms are omitted. At each tip pivot there is a saving of at
least two, since the apex and the opposite two tips start inside. At an exterior pivot seeing
the apex in \(J_2\) none of the tips is seen, by \eqref{eq:tetrahedron-counts}; we only use nonnegativity of
the saving. At an exterior pivot not seeing the apex, let \(k\) tips be seen. With \(\pi\) the
probability that the apex is appended, the saving against four is at least \[
 (4-k)(1-p_0)+(2k-4)\pi.
\] Indeed seen tips save \(\pi\), and for unseen tips subtract at most the sum of the two
marginal probabilities from one. This yields at least one for \(k=0,1,2\). We show that \(k=4\)
is impossible, and for \(k=3\) the unseen tip cannot be appended, giving at least one in that
case too.

Suppose the pivot \(i\) sees \(a,b,c\). Then \(ic\) is free. Otherwise its two triangles
\(iac,ibc\) would, for a \(C\) edge, require the absent edge \(ab\); for a twin arm the opposite
lock would have to be \(ab\), whose twin is already fixed. Here \(ac,bc\) are free, so \(c\)
cannot be the apex of this proposed second twin. It follows that \(ia,ib\) are edges of distinct
\(C\) triangles reported by \(c\). Their satellites \(s,t\) are different, outside the five twin
sites and distinct from \(i\): in particular neither equals \(d\) since \(ad,bd\) are free. The
pivot cannot see \(d\), since \(iad\) would then be an additional triangle on a \(C\) edge
outside its tetrahedron.

Moreover \(id\notin W\). Its two common neighbors \(a,b\) are not free reporters. This excludes
\(P\), arms of \(U\) and reciprocal pairs by \eqref{eq:single-report-neighbor-inequalities} and the two free reporters of a
reciprocal pair. For \(A\setminus P\), apply \eqref{eq:candidate-extra-neighbors} at each of the two additional
reporters \(a,b\). The nonempty set of reporters at the host of the original free reporter would
have to lie in both \(\{a,s\}\) and \(\{b,t\}\), disjoint sets. Thus the unseen tip indeed
cannot move.

The saving per twin is therefore at least \(8r+1-h_x-r\). Against the initial triangle
subtraction \(24r\) per twin, the residual cost is at most \((h_x-1+17r)_+\). Since the apex
\(x\) occurs in at most \(nh_x/4\) twins and \(f\le I/2\), this residual in density units is at
most \begin{equation}\label{eq:apex-loss}
\mathbb E_i T_0(h_i)+\tfrac I2(17/N-17/36)_+,\qquad
 T_0(h)=h(h-19/36)_+/4.
\end{equation}

\subsubsection{Paying for the change of shore}\label{sec:paying-for-the-change-of-shore}

We use a relation between the degrees in the two graphs. Put \(b_0=3/8\). For each \(i\), sum
the normalized \(J_2\) degrees over its \(J_2\) neighbors, dividing again by \(n\). Classify the
destinations as outside both neighborhoods, in \(N_W(i)\), or in \(N_{J_2}(i)\). This sum is at
most \(h_i(1-h_i-w_i)+c_i+t_i\) and at least \(b_0 h_i-\sum_{k\in N_{J_2}(i)}(b_0-h_k)_+/n\).
Rearrange, take the positive part, and average to get \begin{equation}\label{eq:shore-change-cost}
\mathbb E_i h_i(w_i-1+b_0+h_i)_+
 \le \mathbb E_i[h_i(b_0-h_i)_++c_i+t_i].
\end{equation}

For \(0\le w\le1-h\) the following scalar inequality suffices: \begin{equation}\label{eq:shore-change-accounting}
\begin{aligned}
 &(h-.445)^2+p_0w(h-.112w)-T_0(h)\\
 &\quad+.12h[(w-1+b_0+h)_+-(b_0-h)_+]\\
 &\hspace{20mm}\ge .122w+.026\min(w,1-h-w).
\end{aligned}
\end{equation} For fixed \(h\) the difference is piecewise concave in \(w\). Substitute
\(0,1-h,(1-h)/2,(.625-h)_+\) and minimize each resulting quadratic over the intervals cut by
\(0,1/4,3/8,19/36,5/8,1\). For clarity the lower bounds in billionths, rounded down, are
respectively \[
 \begin{pmatrix}
 34275000&4900000&0&6852160&17209027\\
 70163&712500&17009375&57085956&81568402\\
 8025000&94182&1306250&25092901&45990277\\
 8025000&169597&294236&11308179&17209027
 \end{pmatrix}.
\] These follow by taking the values \(u,v,w'\) at each interval's endpoints and midpoint in
left-to-right order. Put \(A'=2(u+w'-2v)\) and \(B'=w'-u-A'\). The minimum is \(\min(u,w')\)
unless \(A'>0\) and \(-2A'<B'<0\), when it is \(u-B'^2/(4A')\).

Each tip of a \(U\) lock is incident to an arm in \(W\) and a lock outside both \(J_2,W\).
Consequently \(\mathbb E_i\min(w_i,1-h_i-w_i)\ge2U\). In \eqref{eq:shore-change-accounting} use \eqref{eq:shore-change-cost},
costing at most \(.12\mathbb E_i(c_i+t_i)\). Together with the single-move charge the
coefficient of \(\mathbb E_i c_i\) is now \(2p_0+.12=.87\). Thus each unordered pair in \(W\)
with at most \(k\) common neighbors contributes at least \(2(.122-.87 k/N)\) in ordinary units.
The total including the tips is at least \(\Gamma\). The extra triangle cost is \(.12\mathbb E_i
t_i\le(2.88/N)(C+I/2)\).

Finally expand \(h_i^2=4a h_i-4a^2+(h_i-.445)^2\). On returning to \(S_j\) the \(C\) cost,
including its initial triangle subtraction, is at most \((2+22/N+.25)C\) before the extra
triangle cost. The twins are covered by \eqref{eq:apex-loss} and the term \(T_0\) in \eqref{eq:shore-change-accounting}.
Substituting the mean of \(h_i\) gives the right side of \eqref{eq:corrected-neighborhood-cut} as a lower bound on
expected crossings in \(S_j\). Comparing with \eqref{eq:row-matching-cut-test} proves \eqref{eq:corrected-neighborhood-cut}. No row
matching has been assumed to exist on \(J_2\).

\subsection{Combining the bounds}\label{sec:combining-the-bounds}

We combine the inequalities with nonnegative rational weights. The same weights work for every
\(n\) in a given interval, so we need check only the two endpoints in \(r=1/n\). All the
estimates are affine in the packing statistics and \(r\), after using \(1/N\) for the adverse
occurrences of \(r\) in \eqref{eq:tetrahedron-cut-bound}--\eqref{eq:corrected-neighborhood-cut} and \(d=2r/N-1/N^2\) for the favorable
extra unit. In particular all unrestricted orders \(n\ge90\) use one row.

Run the companion script \texttt{pressure.py} with Python 3, without optimization flags so its
assertions are active. It uses only the standard library and exact rational arithmetic. Its
first part proves the local degree bounds in Section~\ref{sec:marking-nonedges-and-choosing-a-cut}. In its second part, the function \texttt{bill}
takes a basis column and returns the following expressions, in order, each nonnegative:

\begin{enumerate}
\item
  The identity \eqref{eq:mixed-pair-partition} with the sum subtracted from \(B\), the lower bound on \(Q\), and
  \(X-Y-I-C-U\); then \(Y-y_4\), \(y_4-y_5\), \(O-A\), \(A-P\), and the remaining consecutive
  differences through \(y_K\).
\item
  The left side minus the right side in \eqref{eq:corrected-neighborhood-cut}, for \(j=3,\ldots,K\); the right side minus \(B\) in \eqref{eq:high-threshold-mark-bound}; the right sides of \eqref{eq:reciprocal-cut-bound} for \(k=4,\ldots,K\).
\item
  For each \(j=4,\ldots,K\), writing \(b,w,\xi,z\) for \(b_j,w_j,x_j,z_j\), the following list: \[
  \begin{gathered}
   B-L-b,\ b-A-T,\ 2b-A-w,\ 2b-w-2(j-3)\xi,\\
   2Z+A-P-2(j-4)\xi,\ \text{right side of }\eqref{eq:opened-graph-cut-bound},\ X-C-z,\ z-y_j,\\
   2B-b-(j-1)\xi,\ 2B-w-2(j-2)\xi,\\
   2Z+A-P+2(B-b)-2(j-3)\xi,\quad
   2Z+A-P+2(J+L+O-A)-2(j-3)\xi,\\
   w-A-2T,\ w-b+Z,\ w-2b+2Z+O .
  \end{gathered}
  \] These are \eqref{eq:single-opening-bounds} and Section~\ref{sec:a-graph-used-only-to-find-a-cut} with two elementary consequences of its path count:
  omitting the extra visits after also omitting the first one gives \(2(j-4)\xi\le2Z+A-P\), and
  summing \eqref{eq:matching-path-deficiency} gives \((j-1)\xi\le b+2(B-b)\) since there are at most two end
  occurrences per currently good pair initially in \(B\). For \(j\ge5\) append \(1/4-R-2z\) and
  the four differences in \eqref{eq:augmented-graph-neighborhood-bound} at \(a=.20,.22,.24,.25\) before proceeding to the next
  \(j\).
\item
  For \(a=.17,.19,.21,.23,.25,.27\), the right side minus the left in \eqref{eq:tetrahedron-cut-bound}, then the left side minus the right in \eqref{eq:reciprocal-neighborhood-bound}.
\end{enumerate}

For each range Section~\ref{sec:data-for-the-packing-inequality} gives a list of zero-based indices and
nonnegative integer numerators with common denominator \(10^{10}\). Take that nonnegative
combination of the expressions and subtract \[
 X-\sigma D-a-\gamma(1/N-r),
\] using the intercept \(a\) from \eqref{eq:pressure-statement}. The result must still be nonnegative under
\eqref{eq:pressure-failure}. Bound it \textbf{above} by the constant term plus all positive coefficients,
since every statistic lies in \([0,1]\). For \(j\ge4\), \eqref{eq:single-opening-bounds} gives \(x_j\le
b_j/(j-3)\le1/2\) even with arbitrarily many rows. The bound applies also to \(w_j\): it counts
at most two reports per mixed pair and there are at most \(\binom n2\) mixed pairs. The
calculation uses a dummy column for the constant; statistics at unused stages have zero
coefficients. Only the constant depends on \(r\), affinely. The following are the two upper
bounds in billionths, truncated toward zero, at \(1/N\) and \(1/N'\) respectively.

\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
\(N\) & \(r=1/N\) & \(r=1/N'\) \\
\midrule
16 & \(-317273\) & \(-119126\) \\
20 & \(-192004\) & \(-120396\) \\
24 & \(-578218\) & \(-549385\) \\
28 & \(-101672\) & \(-94281\) \\
32 & \(-144434\) & \(-143717\) \\
36 & \(-59532\) & \(-65690\) \\
40 & \(-54629\) & \(-74740\) \\
48 & \(-11827\) & \(-25253\) \\
64 & \(-210648\) & \(-280812\) \\
90 & \(-134822\) & \(-337538\) \\
\bottomrule
\end{tabular}
\end{center}

Both bounds are negative in every row. This contradicts \eqref{eq:pressure-failure}, and completes the proof of Proposition~\ref{prop:packing-inequality}.

\subsection{Proof of the reservation lemma}\label{sec:proof-of-the-reservation-lemma}

Here a lock \(ab\) has a list of vertices adjacent to both \(a,b\) in a triangle-free graph
\(F\). A choice \(w\) uses the two edges \(aw,bw\). Join two locks in an auxiliary graph \(D\)
if they are disjoint and all four edges between them lie in \(F\); call such a pair heavy. The
graph \(D\) is triangle-free. Meeting locks interfere only at equal choices. Disjoint locks
interfere only when each chooses an endpoint of the other. Unless heavy there is at most one
conflicting pair of choices, since the \(2\) by \(2\) array between them has at most one
complete row and one complete column. In particular, choosing outside the endpoints of every
heavy neighbor (a \emph{safe} choice) removes at most one option from each other list. Locks
whose sites all see a common vertex can interfere only at equal choices on meeting locks.

\textbf{List claim.} For \(h\ge4\) distinct nonstar locks, lists of size at least \(h-1\)
suffice, with one possible exception at \(h=4\): a triangle of locks opposite a fourth lock
\(uv\), all three heavy with it, with list the three triangle sites at \(uv\) and identical
lists \(\{u,v,z\}\) at the triangle.

First suppose \(h-1\) locks form a star at \(c\). Give the remaining lock a reporter other than
\(c\). If it has no star tip, at most one star list loses options, at most two. With both
endpoints star tips, only the two meeting locks can lose one each. With just one tip the meeting
lock loses at most one and only the lock at the chosen reporter can lose another option, at most
one since the tip on the extra lock is not a reporter at \(c\). In all cases choose distinct
reporters for the star, using affected lists first.

For four locks, if \(D\) is empty, take two disjoint locks (four pairwise intersecting edges
form a star). Give one a choice harmless to the other, then assign the other two locks and
finally the second of the disjoint pair. Each assignment faces at most two effective earlier
restrictions.

A useful observation is that after a safe deletion each remaining heavy pair \(Y,Z\) has a
surviving option at one of them outside the opposite lock. Each had such an option originally. A
deleted lock meeting neither could affect both only by choosing in both. If it meets \(Y\) it
misses \(Z\), and a choice affecting \(Z\) lies on \(Z\), not an outside option at \(Y\). Thus
if \(D\) has one or two edges, safely delete an isolated vertex, an endpoint of one of two
independent edges, or a leaf of the two-edge path, as appropriate, leaving one heavy pair. Make
the outside choice on that pair, then assign the third lock and finally the other of the pair.
Each remaining list after deletion had size at least two.

For a path \(X,Y,C,Z\) in \(D\), assign \(X\) outside \(Y\). Now \(Y\) keeps three choices and
\(C,Z\) have at least two. The locks \(Y,Z\) interact only at a possible shared endpoint by
equality of reporters. If \(Z\) has no option outside \(C\), give \(C\) an option outside \(Z\)
by the observation. Otherwise give \(C\) a choice avoiding the possible common site of \(Y,Z\).
In either case at most one of \(Y,Z\) is hit, and it keeps an option. Assign it first.

If \(D\) is a three-leaf star, the leaf locks again interact only at equal choices on
intersecting locks. Unless they form a triangle, at most two sites lie on two or more of them.
Give the center a reporter avoiding these sites; at most one leaf is hit, and is assigned first.
For a triangle the same argument works if the center has any option outside the triangle.
Otherwise the center can choose any triangle site. The two incident locks then need distinct
reporters outside the center lock, after which the third lock can be assigned. Failure for every
choice requires exactly the stated exception.

For a four-cycle in \(D\), write its shores as \(X_1,X_2\) and \(Y_1,Y_2\). If \(X_1\) has an
option outside both opposite locks, take it. Give \(X_2\) a different choice avoiding the
possible common endpoint of \(Y_1,Y_2\). At most one of these is hit; assign it first. The same
applies from any lock. Otherwise orient the cycle and have each lock choose a site of its
successor exclusive to that successor on its shore. Such a choice exists: on three sites all are
present, on four at most one is missing. The choices have no reciprocal conflicts and are
distinct on each shore.

Proceed by induction from four. A safe deletion leaves a nonstar unless we are in the case
handled first. At \(h=5\) it cannot leave the exceptional lists: that would require removing an
option at all four locks. A deleted lock meeting \(uv\) cannot meet a triangle lock (all cross
edges are in \(F\)), so its choice would need to belong to all three triangle locks. One
disjoint from \(uv\) would have to choose \(u\) or \(v\) and hence meet all three triangle
locks. Neither is possible.

If there is no safe choice then every list lies in the endpoints of heavy neighbors, so \(D\)
has minimum degree at least \((h-1)/2\). It is complete bipartite with shore sizes differing by
at most one, or a five-cycle. Indeed a shortest odd cycle of length \(l\) has no chord and every
exterior vertex has at most two neighbors on it: three or more give an odd gap of length at most
\(l-4\). Thus \(l(h-1)/2\le 2h\), forcing \(l=h=5\). The bipartite case follows immediately from
the minimum degree. For the five-cycle the locks at distance two are disjoint, since their
common neighbor needs four options. Orient the cycle, each lock choosing on its successor.

For \(D\) complete bipartite write its shores as \(A,B\), \(|B|=m=\lfloor h/2\rfloor\). Within a
shore only equal choices on meeting locks can conflict. If \(h=2m\), each shore has at least
\(2m-1\) different sites, hence at most one intersecting pair. Match \(A\) bijectively to \(B\)
and have each lock of \(A\) choose an exclusive endpoint of its partner. On \(2m-1\) sites all
options are present; on \(2m\) sites at most one is missing. Each \(B\) list retains at least
\(2m-3\ge3\) options, so finish greedily.

If \(h=2m+1\), the \(B\) locks are disjoint, with all \(2m\) sites available at every \(A\)
lock. For \(m\ge3\) assign distinct such sites to the \(m+1\) locks of \(A\). Each \(B\) lock
loses at most four options and the \(B\) locks cannot conflict with each other. For \(m=2\) give
the two \(B\) locks distinct sites of \(A\) not joined by an \(A\) lock, each on at most two
\(A\) locks. If the three \(A\) locks form a star take two tips. Otherwise any first choice
excludes at most three sites for the second. Each \(A\) lock now has at least two available
options, and their union has size four because neither chosen site lies on every lock. They have
distinct representatives. This proves the list claim.

\textbf{Applying the claim to requests.} Let \(f\) requests be in \(F\) and \(h\) triangles be
touched through their arms. Each old edge forbids at most one reporter per lock, leaving lists
of size at least \(s-f\). If \(h+f\le s\), size \(h\) suffices: use the claim above or distinct
representatives for a star. For at most three locks this also follows directly. For two take an
option outside the other in the heavy case if one exists; if both have only the opposite
endpoints available, \(s\ge3\) and \(f\le s-2\) would have had to block the outside options at
both, which use disjoint sets of edges. With three locks and no heavy pair choose greedily. With
one heavy pair, one lock has an outside choice and can go first, then the third, then the other
of the pair. With two heavy pairs choose at the center avoiding the possible common site of the
leaves, then the hit leaf first.

It remains that \(h+f=s+1\) and each touched triangle has just one requested arm. Lists have
size at least \(h-1\). With one lock failure would put all \(s\) forbidden edges on two disjoint
stars about its endpoints, one per reporter; the requested arm adds a new leaf. If \(h\ge2\)
locks form a star, each list has size at least \(h-1\). By Hall's theorem
(Section~\ref{sec:the-mixed-packing}) failure requires all \(h\) lists to have the same \(h-1\)
elements. Every forbidden edge then removes a choice on every lock and must meet the center: an
edge joining tips cannot forbid a reporter through the center. The third sites are distinct and
are neither tips nor neighbors of the center in \(F\), since the corresponding edges at the
center are occupied. Thus any requested arm away from the center is isolated, as claimed.

For \(h\ge4\) apply the list claim. The four-lock exception requires every forbidden edge to
remove a choice at all three triangle locks, impossible if \(f>0\). For \(f=0\) we are testing a
four-edge path at \(s=3\). Across heavy locks the two requested arms are disjoint: neither goes
to the opposite lock, and a common exterior end would give a triangle in the enlargement. The
fourth arm in the exceptional configuration would therefore be isolated.

With two disjoint nonheavy locks each originally had at least \(s-1\) outside options. Their
outside spokes are disjoint as edge sets, so \(s-1\) forbidden edges cannot remove all those
options. An outside choice suffices. In a heavy pair each has at least \(s-2\) outside options,
again sufficient for \(s\ge4\). At \(s=3\) failure needs both forbidden edges to be outside
spokes, one at each lock. Requests at opposite locks are disjoint by the same triangle argument
as for heavy arms, contradicting connectedness.

With three locks and no heavy pair, if two are disjoint make one choice not interfering with the
other and assign that other last. A triangle has one list of size at least three since all
\(s-2\) forbidden edges cannot hit every lock. Take that list last. With one heavy pair at least
one outside choice survives there, so proceed as before. With two heavy pairs, if both leaves
have an option outside the center, choose at the center avoiding the possible common site of the
leaves, and take any hit leaf first. If one leaf lacks such an option, all \(s-2\) forbidden
edges are used on its outside spokes and do not meet the center. Choose at the center off that
leaf, take the other leaf's outside option, and finish. If both leaves lack outside options,
each forbidden edge meets both leaves at their common site and goes outside the three locks:
endpoints of disjoint leaves cannot be joined in \(F\) since they see the center. For \(s\ge4\)
the center still has at least four choices, so it can avoid the leaves altogether. For the
four-edge path the center arm would again be isolated. This completes the proof of the
reservation lemma.

\papersection{vacancy-pairs}{Vacancy pairs and two triangle covers}{Vacancy pairs}

Return to the presentation of Section~\ref{sec:the-mixed-packing} and the assumption \(\tau\ge 2\nu+1\). Estimates for this
presentation will also apply to the all-fixed list of its actual bookings, except where
maximality of the active count is required.

We use \textbf{counts} in this section. Thus \(P=n^2p\) is the maximum size of a mixed packing, \(T=n^2t\) is the number of active slots, and \[
 M_0=\binom n2,\quad f=P-T=n^2\phi,\quad
 D_0=M_0-P-4(\nu-P)=n^2D,\qquad
 \omega=D_0-T-2=n^2\Omega .
\] Write \(C(b)=\binom b2\). For a graph \(R\) on the sites, let \(W(R)\) denote its number of crossing pairs minus its number of noncrossing pairs for the cut under consideration.

\subsection{The labels that can be moved}\label{sec:the-labels-that-can-be-moved}

Recall that the fixed labels form a graph \(F\) of size \(f\), with \(J^*=K_n-F\). The forest of
Section~\ref{sec:a-flexible-presentation} lets us omit any prescribed matching of \(J^*\) by rooting its classes suitably. Supports
within a row are disjoint even when both leaves of every active slot are counted.

At a row of size \(d=|N_y|\), let \(k\) count all its slots, \(u\) those active, and
\(z=d-2k-u\) the genuine vacancies, sites in none of its supports. Define \(Q\) to be the union
of the pairs of genuine vacancies in a common row. Put \(a=|Q|\) and \(V=\max_y z_y\), taking
zero if there are no rows. Every pair of \(Q\) belongs to \(F\): otherwise omit that label by
rooting and add a booking at its witnessing row.

Keep the set \(F\) and all active slots fixed. Among feasible assignments of the fixed pairs to
owners, choose one maximizing \(\sum_y z_y^2\). Use its resulting \(a,Q,V\) throughout the
estimates for this presentation. Let \(q\) count a row's fixed bookings in \(Q\), so \(\sum_y
q_y=a\). At one owner \(y\) move all its \(q\) such pairs to arbitrary witnessing rows. These
pairs are disjoint, so even at a common receiver they use distinct vacant sites. If \(b_x\)
pairs move to \(x\), the vacancy counts change by \(+2q\) at \(y\) and \(-2b_x\) at each
receiver. Thus \begin{equation}\label{eq:vacancy-owner-constraint}
\sum_x b_x z_x\ge q(z_y+q)+\sum_x b_x^2,
 \qquad q>0\ \Longrightarrow\ z_y+q+1\le V.
\end{equation}

\subsection{Two estimates from the same presentation}\label{sec:two-estimates-from-the-same-presentation}

First, the matching number of \(J^*[N_y]\) is at most \(k-q\). To see this, omit the proposed
matching by rooting, make the moves above, erase the \(k-q\) remaining bookings at \(y\) and
install the matching. Any larger matching would increase \(P\). These tests are separate for
each donor.

For any cut buy all fixed pairs and all noncrossing pairs of \(J^*\). On each row the remaining
crossing pairs form a bipartite graph, so by König's theorem at most \(k-q\) spokes cover them.
This covers all original triangles: every triangle within the clique has a noncrossing pair.
Comparing twice this bill, at most \(2f+M_0-f-W(J^*)+2P-2a\), with \(4\nu+2\) gives \begin{equation}\label{eq:vacancy-tied-cover}
\omega\ge 2a+W(J^*)\qquad\text{for every cut}.
\end{equation} In particular the mean of \(W(R)\) on a uniformly balanced cut is \(|E(R)|/(n-1+[n\text{ odd}])\) for \(n\ge2\), by the crossing probability of each pair.

For the second estimate assign independent fair signs to the components of \(Q\), including the
isolated sites. Buy all noncrossing clique pairs and the spokes to the smaller sign class at
each row. Let \(S_y\) be the sum of the row's signs, \(I_y=\mathbb E|S_y|-z_y\), and \(B_0\) the
sum of \(C(b)\) over component sizes \(b\). The doubled mean bill is \(M_0+B_0+2P+T-\sum_y
I_y\). Hence \begin{equation}\label{eq:vacancy-row-cover}
\omega\ge f-T-B_0+\sum_y I_y.
\end{equation} Here \(I_y\ge0\) by conditioning on the common sign of the vacancies, and \(I_y=0\) for \(k=0\). If \(h\) specified sites of a row share one sign, a lower bound on \(I_y\) is \begin{equation}\label{eq:vacancy-row-sum}
R(d,z,h)=2^{h-d}\sum_{i=0}^{d-h}\binom{d-h}{i}
            \bigl(|h+2i-(d-h)|-z\bigr).
\end{equation} Indeed further merging sign groups cannot decrease the expected absolute sum. Conditional on
all other signs, this follows by convexity, comparing the symmetrized shifts by the sum and the
difference of the two group sizes.

\subsection{The cost of tying the components}\label{sec:the-cost-of-tying-the-components}

At every order, \begin{equation}\label{eq:vacancy-cycle-cover}
\omega\ge f-T-\frac{a(a-3)}2,\qquad
 \omega\ge f-T-\frac{(a-2)(a-3)}2\quad\text{in the non-tree case}.
\end{equation} The non-tree case means that \(Q\) is not a tree on its nonisolated sites. If it is a tree
there with \(a>0\), let \(B\) be its \(a+1\) nonisolated sites and \(d_B=\sum_{i\in
B}\deg_F(i)\). Then also \begin{equation}\label{eq:vacancy-degree-bound}
\omega\ge f-T-C(a+1)+d_B/2+a,\qquad
 d_B\ge f-C(n-a-1)+a.
\end{equation}

For the first bound of \eqref{eq:vacancy-cycle-cover}, when \(V\le2\), \(q>0\) implies \(q=1,z=0\) by
\eqref{eq:vacancy-owner-constraint}. The tied pair gives \(I_y\ge2\). When \(V=3\), the possibilities with \(q>0\) are
\((q,z)=(1,0),(1,1),(2,0)\). They give \(I_y\ge q\), since even two independently signed pairs
have mean absolute sum two. In these regimes \(B_0\le C(a+1)\) and \(B_0\le C(a)\) respectively:
in fact every component of size \(b\) needs \(b-1\) joins by edges, and a vacancy triple forces
a further edge on a cycle. For \(V\ge4\) we have \(B_0\le C(a-2)\) since a four-clique uses six
edges for only three joins. The bounds follow by concentrating all available joins into one
component, by convexity. This proves the first bound and the second when \(V\ge4\).

For the remaining non-tree improvement we may assume \(a\ge4\). With \(V\le2\), a cycle or at
least two nontrivial components gives \(B_0\le C(a)+1\). With \(V=3\) and at least two
nontrivial components, \(B_0\le C(a-1)+1\). The credits above suffice. With \(V=3\) and
connected nonisolated support, two distinct vacancy triples give two independent cycles, so
\(B_0\le C(a-1)\). Otherwise every owner with \(q>0,z=1\) owns a pair in the unique vacancy
triple by \eqref{eq:vacancy-owner-constraint}; there are at most three such owners. All \(2q\) endpoints now share one
sign, giving \(\sum_y I_y\ge2a-3\), as required.

For the tree bound, \(V\le2\). If \(h\) occupied sites of a row lie in \(B\), conditioning on
its sign gives \(I_y\ge h\) except possibly at \(z=1\) with the vacancy outside \(B\). In that
case \(I_y\ge h-1\), sufficient for \(h\ge2\). At \(h=1\) there is another occupied site outside
\(B\) as well as the vacancy outside \(B\). These two independent sites and the one in \(B\)
give \(\mathbb E|S_y|\ge3/2\). Thus \(h/2\) is always paid. At the \(a\) distinct owners with
\(q=1\) we have \(z=0\) and \(h\ge2\), giving at least one extra unit each. This proves the
first bound of \eqref{eq:vacancy-degree-bound}, since all occupied fixed endpoints in \(B\) sum to \(d_B\). For
the second, count all fixed pairs touching \(B\) once and the internal ones a second time.

The same argument applies \textbf{separately} with every label of any actual rooted mixed
packing fixed. For that comparison \(T=0\), \(f=P\), \(J^*=H\) is the actual unbooked graph and
we denote the new \(a\) by \(a'\). In particular \begin{equation}\label{eq:vacancy-rigid-discount}
D_0-2\ge 2a'+W(H),\qquad P+2-D_0\le a'(a'-3)/2.
\end{equation} The fixed-owner choices change neither \(J^*\) in \eqref{eq:vacancy-tied-cover} nor \(H\) in \eqref{eq:vacancy-rigid-discount}.
These statements concern the indicated physical graphs and the totals only. They require no
preservation of individual owners between tests and their right sides are not added.

\subsection{Few distinct vacancy pairs}\label{sec:few-distinct-vacancy-pairs}

For \(n\le27\) we will use the following estimates. The last line assumes in addition \(n\le23\) or \(T\le85\). \begin{equation}\label{eq:vacancy-flexible-bounds}
\begin{aligned}
 a=0:\qquad &\omega\ge f-T+.23P
       \quad\text{with } .27P\text{ in place of } .23P\text{ if }n\le19,\\
 V\le2:\qquad &\omega\ge f-.75T-a(a-3)/2,\\
 a\le3:\qquad &\omega\ge f-.77T.
\end{aligned}
\end{equation} For \(n\le19\), \(a=1\), if \(T\) was maximized over all presentations of \(P\) slots, then also \begin{equation}\label{eq:single-vacancy-bound}
\omega\ge f-.75T+.59+.085f.
\end{equation} The fixed-owner optimization does not affect this maximality.

At \(a=0\), all rows have \(z\le1\). For \(k\ge1\) the independent-sign estimate gives \[
 I_y\ge(2k+1)\binom{2k}{k}4^{-k}-1.
\] This is the value at \(u=0,z=1\); adding independent sites increases the expected absolute
sum by between zero and one each. Dividing by \(k\) gives more than \(.23\) for \(1\le k\le13\)
and more than \(.27\) for \(1\le k\le9\). For the second line of \eqref{eq:vacancy-flexible-bounds}, use \(I_y\ge
u/4+2q\) verified below and \(B_0\le C(a+1)\) in \eqref{eq:vacancy-row-cover}.

\textbf{The single vacancy pair.} For \eqref{eq:single-vacancy-bound} let \(B\) be its two sites. Let \(X\) count
the fixed bookings on \(z=2\) rows, \(Y\) fixed bookings with exactly one endpoint in \(B\),
\(Z=f-X-Y\), and \(A\) active centers in \(B\), counted at their rows. The first two classes are
disjoint because at \(z=2\) both sites of \(B\) are vacant. Write \(y_1,z_1,a_1\) for the local
counts corresponding to \(Y,Z,A\). We use \begin{equation}\label{eq:single-vacancy-row-bound}
I_y\ge u/4+.50y_1+.085z_1+.25a_1+1.59q.
\end{equation}

Suppose \(X>0\), and let \(b\) be the number of sites incident to these \(X\) pairs. Write
\(h_i\) for the number of \(F\) contacts from such a site \(i\) to \(B\). Each of its other
\(2-h_i\) contacts is in a nontrivial active component centered at the vacancy. Otherwise a
fixed slot containing \(i\) at such a row could become active centered at \(i\), offering its
old label and this contact. Its old pair would join the forest as a new vertex, and the extra
site at that row was vacant. This would increase \(T\). Distinct \(i\) give distinct contacts,
and each nontrivial tree with \(s\) active slots has \(s+1\le2s\) labels. Consequently \(2A\ge
2b-\sum h_i\ge 2b-Y\).

Moreover \(h_i+h_j\ge2\) on every \(X\) pair \(ij\). Otherwise at least three of the four pairs
to \(B\) lie in \(J^*\), so two disjoint ones can be omitted together by rooting and booked in
place of \(ij\), increasing \(P\). Summing gives \((b-1)Y\ge2X\). Hence \[
 .415Y+.25A\ \ge\ .25b+.29Y\ \ge\ .25+\sqrt{.58X}\ \ge\ .085X.
\] For the last inequality use concavity at \(0\) and \(85.5\), since \(X\le
P\le\nu<M_0/2\le85.5\) by the cover of all clique pairs. The comparison with \(.085X\) is
immediate if \(X=0\). Thus \(.50Y+.25A+.085Z\ge.085f\). Sum \eqref{eq:single-vacancy-row-bound} and apply
\eqref{eq:vacancy-row-cover} with \(B_0=1\) and \(\sum q=1\) to obtain \eqref{eq:single-vacancy-bound}.

\textbf{The vacancy triangle.} For the last line of \eqref{eq:vacancy-flexible-bounds} only \(a=V=3\) remains. Here
\(Q\) is the triangle on three sites \(B\) and all rows with \(z\ge2\) have their vacancies in
\(B\). Any \(q>0\) means \(q=1,z\le1\) by \eqref{eq:vacancy-owner-constraint} and disjointness. Give \(B\) one sign
and all other sites independent signs.

Call a clique site outside \(B\) rich if at least two of its contacts to \(B\) are fixed. Let
\(b\) count rich sites, \(s\) count distinct sites that occur as active leaves in rows with
\(z=3\), and \(Y\) count fixed pairs between \(B\) and its complement. Then \(Y\ge2b+s\). Indeed
each such leaf has \textbf{all three} contacts fixed. Otherwise omit both a contact in \(J^*\)
and the other option of its active slot by rooting. They are disjoint, and after removing the
slot's assigned booking we can install both, increasing \(P\). Also every fixed booking in a
\(z=3\) row has at least one rich endpoint: otherwise the endpoints have at least two \(J^*\)
contacts each into \(B\) and can take distinct ones together.

With probability \(1/3\) also buy every crossed pair between the rich sites and \(B\). The
doubled mean cost is \(b\). Every \(z\le2\) row continues to use the smaller side. With \(y_1\)
denoting its bookings counted by \(Y\), we use \begin{equation}\label{eq:vacancy-triangle-row-bound}
I_y\ge u/4+y_1/2+q.
\end{equation} All \(q\) and \(Y\) bookings belong to these rows since \(z=3\) leaves \(B\) vacant. Thus
\eqref{eq:vacancy-triangle-row-bound} pays \(B_0=3\), the extra cost \(b\), and leaves \(s/2\) spare in addition to the
active credit.

On a \(z=3\) row there are \(m_0=2k+u\) occupied sites outside \(B\). Select \(h=k+u\) rich
ones: both leaves per active slot and one endpoint per fixed slot. Conditional on \(B\)
positive, let \(i,j\) count negatives among the \(h\) selected and remaining \(m_0-h\) occupied
sites. Normally buy \(c=\min(i+j,m_0+3-i-j)\) spokes. On the extra draw we can instead pay the
positive occupied and unselected negative sites, \(m_0-i\) spokes. The only uncovered crossings
would join selected negatives to \(B\) and are bought. Take the cheaper choice. The resulting
contribution in place of \(I_y\) in \eqref{eq:vacancy-row-cover} is \begin{equation}\label{eq:vacancy-tree-row-sum}
\mathbb E\left[m_0-2c+\tfrac23(c-m_0+i)_+\right].
\end{equation} For \(u=0\) this is nonnegative. For \(u\ge1\), \(k\ge u\), \(2k+u\le24\), summing the
brackets with weights \(\binom hi\binom{m_0-h}j/2^{m_0}\) gives the following lower bounds per
active slot: \[
\begin{array}{c|rrr}
 u &1\text{–}2&3\text{–}4&\ge5\\ \hline
 \text{profiles}&21&15&12\\
 \text{bound}&.2395&.1992&.1952
\end{array}
\] If \(s\le5\), every such row has \(u\le2\), enough for \(.23\) per active slot. Let \(T_3\)
be their total active count. If \(s\ge6\) and \(T\le85\), the shortfall is at most
\(.035\cdot85\le s/2\). In the remaining case \(s\ge6\) we may assume \(n\le23\), and
\(T_3\le126\) since \(T_3\le P\le\nu<M_0/2\). At \(s\ge9\) the shortfall is at most
\(.035\cdot126\le s/2\). At \(6\le s\le8\) we have \(u\le4\), so the shortfall is at most
\(.0308T_3\), sufficient already at \(s=8\). For \(s=6,7\) count forest edges at each center
outside \(B\) between labels to these \(s\) leaves. There are at most \(s-1\), or \(s-2\) if the
center is among the \(s\) leaves. Thus \(T_3\le(n-3)(s-1)-s\le19s-20\) and \(.0308T_3\le s/2\).
This pays the entire shortfall and proves \eqref{eq:vacancy-flexible-bounds}.

\subsection{Reproducing the row estimates}\label{sec:reproducing-the-row-estimates}

All three row estimates follow directly from \eqref{eq:vacancy-row-sum}. The following finite sums involve only the sites of one row. Use integral \(k\ge1\), \(0\le u\le k-q\), \(d=2k+u+z\le27\) and \[
 (z,q)=(0,0),(0,1),(1,0),(2,0),
\] adding \((1,1)\) only for \eqref{eq:vacancy-triangle-row-bound}. Put \(w=2q+2[z=2]\). For the second line of
\eqref{eq:vacancy-flexible-bounds} use \(h=w\) and subtract \(u/4+2q\) from \(R(d,z,h)\). For the two other estimates
take \(0\le y_1\le k-u-q\) and subtract their displayed right sides, as follows:

\begin{itemize}
\item
  For \eqref{eq:single-vacancy-row-bound} take \(0\le a_1\le u\) with \(h=w+y_1+a_1\le2\), and \(z_1=0\) if \(z=2\), \(z_1=k-u-y_1\) otherwise.
\item
  For \eqref{eq:vacancy-triangle-row-bound} take \(h=w+y_1\le3\).
\end{itemize}

These \(h\) sites are genuinely tied: they count the two vacancies if \(z=2\), the endpoints of
the owner's \(Q\) pair if \(q=1\), and the specified additional sites in \(B\) in the last two
tests. The numbers of tests and minimum slacks, in the order of \((z,q)\) above, are \[
\begin{array}{c|r|r}
 & \text{counts}& \text{minimum slacks}\\ \hline
 \eqref{eq:vacancy-flexible-bounds}&74,65,69,64&1,0,.25,0\\
 \eqref{eq:single-vacancy-row-bound}&356,65,330,64&.50,.24,0,0\\
 \eqref{eq:vacancy-triangle-row-bound}&243,121,226,120,113&.50,1,0,0,0
\end{array}
\] All decimals in the bounds represent exact rational numbers. The sums may be checked with integers by clearing powers of two and the displayed denominators.

\papersection{reserving-replacements}{Opening triangles and reserving replacements}{Reserving replacements}

Keep the presentation and the pure packing \(\mathcal Q\) of Section~\ref{sec:a-flexible-presentation}. Each triangle of \(\mathcal
Q\) is called a \emph{book}. Recall the maximality over root choices: no family of edge-disjoint
triangles in \(J^*\) using at most one label per class can have more than \(xn^2\) members. We
may change the representative of a class in an auxiliary packing, but \(H\) always denotes the
graph of the original roots.

Initially the \textbf{raw graph} consists of \(H\) minus all book edges. A report on a pair
\(ab\) is a common neighbor \(z\) of \(a,b\) in the current raw graph. Its two spokes \(az,bz\)
form a wedge. To \textbf{open} a book, designate one of its three actual edges as the lock, and
add the other two edges, its arms, to the raw graph. The lock is omitted. To put the book back
when an arm is required elsewhere, use a triangle formed by a label in the lock class (the
\textbf{witness}) and two raw spokes on that witness. A witness equal to the lock is actual;
otherwise it is virtual. Even in the virtual case the two added arms are the original ones.

An avoidance assertion for a set of raw edges means that one can realize all \(xn^2\) books,
keeping every still-unopened book, using at most one label per class, and avoiding the
\textbf{entire class} of every requested edge. It is a separate assertion for each request set.
At the start it holds with no size limit. To lift requests through one simultaneous batch, keep
all untouched books, and for every book touched on one or both arms choose a wedge in the
preceding raw graph. Its spokes must avoid all requests already there and all other chosen
spokes. Pass those old requests and the chosen spokes back to the preceding stage. These are
distinct actual roots, hence have distinct classes. At that stage the books of this batch are
still intact. Replacing the touched ones uses their own lock classes and only the newly reserved
classes. This proves the lift and explains why a book hit twice needs only one wedge.

Here is the full schedule. All lists for one batch are taken \textbf{before} adding any of its arms.

\begin{itemize}
\item
  First open all books with an actual label having at least twelve reports, or failing that, a class member with at least sixteen.
\item
  Next open all books with an actual label having at least six reports, or failing that, a class
  member with at least eight. Also open a book if two different members of one of its classes
  have respectively at least six and at least three reports. In this last case the second member
  is a fallback available when the requests are known.
\item
  From this common prefix take two separate continuations. One opens on \textbf{actual} labels
  having at least three reports. The other opens on \textbf{class members} having at least four
  reports.
\end{itemize}

We will prove the following rights of avoidance: \begin{equation}\label{eq:avoidance-schedule}
\begin{array}{c|l}
\text{after the first batch}&\text{any twelve requests}\\
\text{after the second batch}&\text{any six requests}\\
\text{after actual three}&\text{any three requests, or the edges of a simple four-edge path}\\
\text{after class four}&\text{any four requests}.
\end{array}
\end{equation} Three-request avoidance implies triangle-freeness of the corresponding raw graph: a triangle
there could be added to the family avoiding its three classes. Thus the raw graphs used below
are triangle-free, inductively. The union of the two continuations is not claimed to have an
avoidance property.

\subsection{Reports on still-intact books}\label{sec:reports-on-still-intact-books}

At a stage allowing four arbitrary requests, if a member \(ab\) of one class of an intact book
has two reports, neither sibling class has any report. Indeed, a wedge on a sibling label \(cd\)
must collide with both wedges on \(ab\), or the two closed wedges replace one book by two using
at most four requests. If the labels meet, only equality of reporters can cause a collision. If
disjoint, a double collision forces all four cross pairs between their endpoints to be raw: the
reporter for \(cd\) is on \(ab\), and \(c,d\) both report \(ab\). But each of the two labels
contains a vertex of the original book, by the common anchor property. The pair between those
two distinct vertices is an intact book edge, not raw. This proves the assertion, and the
uniqueness of the qualifying lock class in the schedule.

A nonroot in the class of a raw edge has at most one report. With two reports, choose a wedge
missing the root, request that root and the two spokes, and add the triangle closed by the
nonroot. This uses only three requests. Also, on actual edges of an intact book, two different
edges with different reporters give disjoint wedges forming a simple four-edge path: each
reporter is outside the book. Consequently, with either four-request or four-edge-path
avoidance, more than one positive actual label implies that all three have the same unique
reporter.

\subsection{Assigning reporters}\label{sec:assigning-reporters}

In the assignment lemmas let \(F\) be the preceding triangle-free graph. A list at a witness
consists of possible common \(F\)-neighbors. Two intersecting witnesses can interfere only by
using the same reporter. For two disjoint witnesses a spoke collision requires reciprocal
choices: each reporter is an endpoint of the other witness. Call a pair \textbf{heavy} if they
are disjoint and all four cross edges are in \(F\). For a disjoint nonheavy pair there is at
most one colliding pair of choices. The graph on the witnesses joining disjoint pairs with a
possible collision is triangle-free. Indeed such a pair needs at least three cross edges. Among
three pairwise adjacent witnesses, the at most three missing cross edges destroy at most six of
the eight triples selecting one endpoint from each witness, leaving a triangle in \(F\).

\textbf{Full lists.} For \(k\ge3\) distinct witnesses, each a nonedge of \(F\) with at least
\(k\) listed options, we may choose reporters that are distinct and whose spokes are disjoint.
For \(k=2\), lists of length two suffice unless the pair is heavy and neither retains an option
outside the opposite witness.

To see this, call a choice safe if it is not on a heavy neighbor. Make a safe choice and delete
all conflicts, including equal reporters, from the remaining lists. Each loses at most one
option. In fact, a reciprocal conflict precludes equality, and two reciprocal losses would
require a heavy neighbor. For \(k=3\) some witness has at most one heavy neighbor, hence a safe
choice. If the remaining pair is heavy, at least one list retains an outside option. If the
chosen reporter is on one of that pair, at the other it can at worst exclude that endpoint by
equality. If it is on neither, it can exclude only equalities, and the two lists are disjoint by
triangle-freeness. This proves the base case by the stated two-list rule.

For larger \(k\) induct after a safe choice. If none exists the heavy graph has minimum degree
at least \(k/2\). The disjoint neighborhoods at the ends of any edge must then partition this
triangle-free graph into two independent sets of equal size, with all cross edges present. Each
list consists of all \(k\) endpoints of the opposite side, necessarily distinct. The two sets of
endpoints are disjoint as well. In an alternating cycle through the \(k\) witnesses let each
choose an endpoint of its successor. There is no reciprocal pair and all choices are distinct.

In particular if every list initially has at least \(s\ge3\) options, and \(f\) specified
forbidden edges of \(F\) must be avoided, one can restore \(k\) witnesses whenever \(k+f\le s\).
Each forbidden edge costs at most one option at any witness. For two heavy witnesses their
outside options initially number at least \(2(s-2)\) together; each forbidden edge costs at most
one of those options in total, and \(f\le s-2\). This handles the only exception to the
full-list rule. It proves the first two rows of \eqref{eq:avoidance-schedule}: through the second batch six
requests send back at most twelve. It also proves the arbitrary three-request part of the third
row.

\subsection{How to pass more than twelve requests through the first batch}\label{sec:how-to-pass-more-than-twelve-requests-through-the-first-batch}

We need just the following shaped request sets. Partition the requested edges into at most eight
pieces, each an edge or a two-edge wedge. No site centers more than two wedges. The endpoint
pairs of the wedges are distinct and are not witnesses of the first batch. We claim that all
such requests lift through that batch.

Use the actual twelve-report witness when possible (short), and otherwise the class witness with
at least sixteen reports (long). Write \(K\) for the graph of witnesses of the touched books and
\(B\) for the requested edges already in \(F\). Put \(k=|K|, f=|B|\), so \(k+f\le16\). At sites
\(c\) incident with \(K\) put \(q_c=d_K(c), a_c=d_B(c), g_c=q_c+a_c\). We use three
restrictions.

\begin{enumerate}
\item
  If \(q'\) short witnesses meet \(c\) and \(q'>0\), then \(q'+a_c\le10\). Select one requested
  arm at each such book. Together with the forbidden edges at \(c\) they form a star with
  disjoint isolated edges: an off-center arm has both its pairs to \(c\) occupied by its own
  book. Any whole wedge within this selection must therefore be centered at \(c\), giving at
  most \(8+2\) edges.
\item
  No thirteen requests form at most two disjoint stars, since at most four whole wedges can have these centers.
\item
  If \(cu,cv\) are two short witnesses, at most fifteen requests meet \(\{c,u,v\}\). At most six
  wedges have centers there. A further wedge both of whose edges meet the set must have both
  endpoints there. Only \(uv\) is possible because the other two pairs are first-batch
  witnesses.
\end{enumerate}

If every \(g_c\le3\), hold out the last \(\min(k,4)\) witnesses. Each remaining list has at
least \(12-f\ge k-4\) choices and also at least eight by the endpoint degrees. Assign distinct
reporters on these lists. Each held-out witness loses at most four choices to forbidden edges
and intersecting assigned witnesses combined. At most two assigned reporters can land on its
endpoints, costing at most four more options to reciprocal conflicts. At least four choices
remain, sufficient for the held-out family.

Otherwise take \(c\) maximizing \(g=g_c\ge4\), and abbreviate \(q=q_c,a=a_c\). The \(q\)
witnesses at \(c\) are a star; call their other endpoints tips. There are \(m=k-q\) outside
witnesses and \(f'=f-a\) outside forbidden edges, \(m+f'\le16-g\).

\textbf{Loads five or six.} Assign distinct reporters on the outsiders, excluding \(c\) and, for
\(g=6\), one designated tip. Forbidden edges at \(c\) are then harmless. Each list has at least
\(12-1-(g-5)-f'\ge m\) choices. For two heavy outsiders at least twenty outside options were
originally present across the two lists, with at most nine lost to outside forbidden edges and
four to the designated exclusions. Now each star list loses at most \(a\) choices at \(c\), at
most \(g-1\) to forbidden edges or assignments at its tip, and at most two more to one outsider
reporting at that tip. Its residual length is at least \(11-2g+q\). At five this exceeds \(q\);
at six it is \(q-1\) but the designated tip keeps at least \(q+1\). Hall's condition follows.

\textbf{Load four.} If \(m>0\), hold back one outsider. Assign distinct reporters on the others
excluding \(c\); lengths are at least \(11-f'\ge m-1\), with the same two-heavy check
(\(f'\le9\) when \(m-1=2\)). The last outsider loses at most six choices at its endpoints and
four to reciprocal conflicts. Give it any compatible reporter, not necessarily distinct. At a
star tip at most three losses are incident, at most two come from an earlier outsider reporting
there, and at most two further losses come from the held-out choice. Hence each star list has at
least \(12-a-7=q+1\) options. If there are no outsiders this bound holds directly.

\textbf{Load at least seven.} Assign the star first. A long list has length at least
\(16-a-f'\ge q\). For short lists alone, let \(g'=q'+a\le10\) when \(q'>0\). No short list is
empty: twelve forbidden spokes to distinct reporters, with its requested arm, would give
thirteen edges in two disjoint stars. The third site of this actual book is not a reporter. Each
outside forbidden edge removes at most one option across the star, since a tip is not adjacent
to \(c\) in \(F\). For \(2\le j\le q'\) short lists to fail Hall requires at least
\(j(12-a-j+1)\) outside losses. By concavity check just \(2,q'\): the differences from
\(16-g'\ge f'\) are \(6+2q'-g'\) and \(q'(13-g')-(16-g')\). Both are positive except possibly
\(q'=2,g'=10\). Equality there requires eight forbidden edges at \(c\), six more at the two
tips, and two requested arms, all meeting those three sites, contrary to restriction 3.

After assigning distinct reporters to the star, exclude \(c\) at the outsiders. Each endpoint of
an outside witness costs at most one further choice: if a tip, avoid its assigned reporter; if
an assigned reporter, avoid its tip. These roles are disjoint since no tip sees \(c\) in \(F\).
At least \(12-3-f'\ge m\) choices remain. For two heavy outsiders, at most seven outside
forbidden edges and six further exclusions cannot exhaust the twenty outside options. This
proves the claim.

\papersection{bounded-incidence}{Six choices and eight requests: bounded incidence}{Bounded incidence}

This section is a list lemma, without any hypothesis about actual book edges. Let \(F\) be
triangle-free. Let \(K\) consist of \(k\) distinct nonedges, each with at least six common
\(F\)-neighbors. Use all of them as initial options. Let \(B\) be \(f\) forbidden \(F\)-edges.
Suppose \begin{equation}\label{eq:bounded-incidence-condition}
k+f\le8,\qquad d_K(v)+d_B(v)\le5\quad\text{whenever }d_K(v)>0.
\end{equation} Also suppose no list is emptied by \(B\) alone. Then each witness in \(K\) can be assigned a reporter with disjoint spokes avoiding \(B\). The chosen reporters need not be distinct.

It suffices to take \(k+f=8\): one may add isolated forbidden edges on new sites to \(F\) and \(B\), with no change in the lists. Write \(q_v=d_K(v)\), \(a_v=d_B(v)\).

\subsection{Incidence at most two}\label{sec:incidence-at-most-two}

Suppose first that \(q_v+a_v\le2\) at every endpoint of \(K\). Form the triangle-free conflict
graph \(D\) of Section~\ref{sec:reserving-replacements} on disjoint witnesses, joining a pair when reciprocal choices could collide.
Orient each edge towards the list in which we delete all options that could take part in the
collision. This costs at most two options per incoming edge, at most one for an incomplete
rectangle. Two incoming edges from intersecting witnesses together cost at most three. Once
these deletions have been made, only equal choices at intersecting witnesses can interfere.

The components of \(K\) are paths and cycles. Choose reporters greedily along each path or
around each cycle. When just one end of a path has a forbidden edge there, start at that end.
The direct exclusions by \(B\) and equalities with earlier neighbors cost in total at most one
per list, except at the following marked witnesses where they may cost two:

\begin{itemize}
\item
  the last edge on a cycle;
\item
  the last edge of a path with a forbidden edge at each end, including a single edge with both ends affected.
\end{itemize}

Indegree two in \(D\), reduced to one on marked vertices, therefore suffices. A cycle needs no
reduction when its chosen last edge loses at most three options to the orientation or otherwise
keeps at least three before the cycle choices.

The orientation exists if each induced subgraph has no more edges than the sum of its indegree
capacities: apply Hall's theorem to assign each edge to a copy of one endpoint. For \(r\)
vertices the triangle-free bound is \(\lfloor r^2/4\rfloor\), at most \(r\) when \(r\le4\). For
\(r=5,6,7\) it is \(6,9,12\), allowing respectively \(4,3,2\) marks on such a set. For \(k=5\)
there are at most one cycle mark and three path marks, since each path mark uses two forbidden
incidences. For \(k=6\) two cycles leave no path, and otherwise there are at most one cycle and
two path marks. For \(k=7\) the only possible path mark needs at least two edges of \(K\) since
the single forbidden edge cannot itself be a witness. Thus two cycles and a path mark cannot
coexist. At \(k=8\) there are at most two cycle marks and no path marks. Only \(k=r=8\) with at
least fifteen edges in \(D\) remains.

Such a \(D\) is bipartite. A shortest odd cycle would have length five or seven and no chord.
Each outside vertex sees at most two of its vertices (for length seven use absence of shorter
odd cycles). This gives at most \(5+6+2=13\) or \(7+2=9\) edges. Thus \(D\) is \(K_{3,5}\),
\(K_{4,4}\) minus one edge, or \(K_{4,4}\). A cycle of \(K\) lies entirely on one shore:
otherwise it requires at least two missing cross edges of \(D\) at consecutive intersecting
witnesses. Two cycles must lie one on each shore.

At fifteen edges only two cycles need attention. Take a witness \(a\) on one cycle adjacent in
\(D\) to the whole opposite shore. Force two consecutive witnesses of the opposite cycle to
point to \(a\). They cost at most three options; take \(a\) last on its cycle. On the residual
graph give \(a\) capacity zero, the last edge of the other cycle capacity one, and all others
capacity two. On \(r\ge2\) vertices containing \(a\) the capacity is at least \(2r-3\),
sufficient through six. At seven at least one forced edge was deleted, leaving at most eleven,
and at eight thirteen remain. The other sets meet the test directly.

For \(D=K_{4,4}\) with just one cycle, take \(a\) on it. Force two opposite witnesses into \(a\)
if they intersect, or if one has an incomplete rectangle with \(a\). If neither is possible the
eight opposite endpoints are distinct and all eight are actual options at \(a\), so force any
two. Again \(a\) needs no mark. Capacities zero at \(a\) and two elsewhere suffice after these
two deletions, since \(2r-2\ge\lfloor r^2/4\rfloor\) for \(2\le r\le7\). With two cycles name
the shores \(a,d,e,f\) and \(b,p,q,u\) so that \(a,d\) are consecutive on their cycle, \(b\) is
on its cycle, and \(p,q\) are consecutive on that cycle and distinct from \(b\). Give
\(a,d,e,f\) respectively incoming pairs \[
 \{p,q\},\quad\{p,u\},\quad\{b,q\},\quad\{b,u\}.
\] Then all indegrees are two and \(b\) receives from \(a,d\). Both \(a,b\) can be last on their cycles. Without cycles the ordinary capacity test suffices. This completes the sparse case.

\subsection{Isolating a star}\label{sec:isolating-a-star}

Otherwise choose a site \(c\) as follows. If some \(q_v\ge3\) maximize \(q_v\). Failing that, if
some \(q_v=2\) has \(a_v\ge1\), maximize \(a_v\) among sites with \(q_v=2\). Otherwise take a
site with \(q_v=1\) and \(a_v\ge2\). Write \[
 q=q_c,\quad a=a_c,\quad g=q+a,\quad R=6-a,\quad
 m=k-q,\quad f'=f-a,\qquad 3\le g\le5,\quad m+f'=8-g .
\] Here \(R\) is a list length and \(m\) counts witnesses outside the star at \(c\). After
deleting the forbidden spokes at \(c\), each star list has at least \(R\) choices. A forbidden
edge away from \(c\) can remove an option at only one tip, since its other endpoint must be
adjacent to \(c\). Call a tip charged if it loses an option this way.

Assign the outsiders distinct reporters avoiding \(c\), all charged tips, and up to \(g-3\)
further tips of our choice. To justify this, an outside forbidden edge accounts for at most one
deletion at any outside list, even including the exclusion of a charged tip: the two endpoints
of an \(F\) edge cannot both be on a single list, and any spoke lost by this edge uses its own
endpoint as reporter. The residual lengths are at least \(6-1-f'-(g-3)=m\). For \(m=2\) a heavy
pair has at least eight outside options together, in disjoint lists. At most
\(1+(g-3)+2f'=10-g\le7\) of these can be lost, as \(f'=6-g\). The full-list rule applies.

An outside reporter not a tip costs at most one option at each tip of its witness, at most two
in total. A reporter equal to a tip \(u\) can affect only the star list at \(cu\), costing at
most two choices there by reciprocity. Such a tip is uncharged and used by at most one outsider.
Thus:

\begin{itemize}
\item
  total losses beyond those at \(c\) are at most \(2m+f'\);
\item
  an unchosen tip loses at most \(m+f'\);
\item
  a chosen tip loses at most \(2+(q_u-1)\) and at most \(2+(m+f'-1)\).
\end{itemize}

A Hall failure on \(j\) star lists requires at least \(j(R-j+1)\) losses there. We now choose the discretionary exclusions and verify this condition.

\textbf{At least four star witnesses.} We have \(m+f'\le R-2\) so each tip keeps a choice. For
\(j\ge2\) the two endpoint demands at \(j=2,q\) exceed \(2(8-g)\) for all
\((q,a)=(4,0),(4,1),(5,0)\). Concavity gives the intermediate cases.

\textbf{Three star witnesses.} Here \(a\le2\) and \(m+f'=R-1\). A chosen tip loses at most four
choices, enough except possibly for \(a=2\). In that case exclude two tips, giving priority to
those with two outside witnesses incident. If all three have two, the outside witnesses are the
triangle on the tips, none of which can report there. Single lists therefore pass. A failure at
\(j=2\) needs \(2(R-1)\) losses, forcing \(f'=0\) and every outside witness to cost two on this
pair. At most one can join those two tips and at most two others can report at them. This is
insufficient for \(a\le1\) when \(m\ge4\), and for \(a=2\) there is at most one tip report, also
insufficient.

For \(j=3\) the demand \(3(R-2)\) exceeds \(2(R-1)\) unless \(a=2\). Equality then requires
three outsiders, each costing two, and exactly two losses per tip. With one tip report the other
two witnesses must join tips, giving losses \(1,2,1\) before the report, which a double loss at
a single tip cannot complete. With no tip report they form the triangle on the tips. For
failure, all three star lists after the forbidden spokes at \(c\) must have size exactly four.
Assign one outside witness a reporter outside one incident four-list, possible from its original
six. No tip or \(c\) can report on this triangle, and there are no other forbidden edges. Assign
the other two distinctly. This leaves at least three options on that star list, enough together
with the smaller Hall tests.

\textbf{Two star witnesses.} Here \(a=1,2,3\), \(m+f'=R\) and \(K\) has maximum degree two.
Exclude both tips if \(a=3\) and at least one if \(a=2\), prioritizing uncharged tips. A chosen
tip loses at most three, so is safe. To empty an unchosen tip \(u\), every outside witness and
every outside forbidden edge must cost an option there. There is at most one outside witness
incident with \(u\). If none, this would be direct erasure by \(B\) alone. Otherwise \(m=1,\
f'=R-1\) and \(q_u=2\) gives \(f'\le a\) by choice of \(c\). Hence \(a=3,\ f'=2\). Only one tip
can face this situation. Choose the one outside reporter avoiding the needed option, both tips,
\(c\), and the two outside forbidden costs: \(c,u\) are already impossible reporters since the
witness contains \(u\) and \(cu\notin F\). The other star list loses at most one choice.

For failure on the pair, \(2(R-1)\) losses would require \(f'\le2\). A further bound is
\(f'+2+2H\), where \(H\) counts chosen tips, since there are at most two outside incidences at
the tips. At \(a=1\) reaching eight requires \(f'=2,H=2\), in which case neither tip is charged
and the \(f'\) term drops out. At \(a=2\) reaching six requires \(f'=2,H=1\), impossible because
any charge would exclude both tips. At \(a=3\) reaching four requires \(f'=2,m=1\) and the
outside witness joining the two tips, with one forbidden loss at each. Both star lists then have
at least two options before this last witness. If both have just two, choose its reporter
outside one such list, possible from six with at most two further forbidden costs. Either way
some list keeps at least two and both stay nonempty.

\textbf{One star witness.} Here \(a\ge2\). If \(a\ge3\) exclude its tip \(u\); if \(a=2\) even a
chosen tip loses at most three. An unchosen tip with \(q_u=2\) has \(a_u=0\) by the choice of
case and loses at most one choice. If \(q_u=1\) only forbidden edges can remove its options,
which cannot erase the whole list by hypothesis. This finishes \eqref{eq:bounded-incidence-condition}.

\papersection{the-terminal-choices}{The two terminal choices and the six-report fallback}{The terminal choices}

Write \(S\) for the raw graph after the first batch and \(F\) for the graph after the second.
The terminal batches use \(F\) reporters. Their requested spokes will form an edge set \(W\) in
\(F\), to be protected through the second batch. We first specify which shapes of \(W\) we need.

\subsection{Choosing the terminal branches}\label{sec:choosing-the-terminal-branches}

For class four, take any four or fewer requests. If \(h\) books are touched and \(f\) requests
are already in \(F\), then \(h+f\le4\). The full-list rule in Section~\ref{sec:reserving-replacements} supplies compatible choices
with distinct reporters, and \(W\) has \(h\) whole wedges and \(f\) single edges. In particular
when \(|W|=7\) or \(8\) every seven of its edges contain three whole wedges at distinct centers.

For actual three, the arbitrary three requests already proved make the enlarged graph
triangle-free. Take four edges forming a simple path on five sites. Only \(h+f=4\) needs more
than the full-list rule; then each affected book has exactly one requested arm. Delete the
options blocked by the \(f\) old requests, leaving at least \(h-1\) choices per list. The
following separation is useful: at two heavy locks the requested arms are disjoint. Indeed an
arm from one cannot end on the other lock since that cross edge is in \(F\). If two arms shared
an outside site they would complete a triangle with a cross edge in the enlarged graph. The same
separation holds for spokes to outside reporters at the two locks.

For \(h=0\) nothing is needed. At \(h=1\) a complete loss requires three forbidden spokes to
three distinct reporters, forming at most two disjoint stars. The requested arm adds a new leaf
to one of them, not a four-edge path. For intersecting locks forming one star with \(h\ge2\),
Hall can fail only if all lists are identical of size \(h-1\). Every forbidden edge must remove
a choice on every list and therefore meet the center. A requested arm off the center is then
isolated among the requests, since its two sites are already paired to the center in that book.
If all requested arms touch the center the requests form a star. Neither case gives the path.

At \(h=2\) with disjoint nonheavy locks, each initially has at least two options outside the
opposite lock. Their outside spokes are disjoint across the locks, so two forbidden edges cannot
remove all such options. At heavy locks there is at least one outside option each. If all are
lost, the forbidden edges must be one outside spoke at each. Those spokes and the two requested
arms form a disconnected graph by separation. Hence in either case use a surviving outside
option and any choice opposite.

At \(h=3\) there is one forbidden edge. If there is no heavy pair and two locks are disjoint,
choose at one of that pair so as not to interfere with the other, then assign the third and
finally the other. This works since disjoint nonheavy locks have at most one colliding pair of
choices. Three pairwise intersecting nonstar locks form a triangle, and the forbidden edge
cannot hit every list: its own pair is in \(F\). Assign distinctly with the intact list last.
With one heavy pair an outside option survives at one of them. Use it first, assign the third,
then the other heavy lock.

With two heavy pairs let \(L\) be the central lock and \(M,N\) the leaves. All leaf endpoints
lie in an independent set in \(F\), so the leaves can interfere only by equality if they
intersect. If both keep outside options relative to \(L\), choose at \(L\) avoiding their
possible common site. The choice hits at most one leaf; assign that leaf first using an outside
option if hit, then the other. If just \(M\) lacks an outside option, the forbidden edge at
\(M\) goes to an outside site and cannot touch the list of \(L\). Choose at \(L\) outside \(M\),
take the outside option at \(N\), then assign \(M\). If both lack outside options, the forbidden
edge goes from their shared site to a site outside all three locks. The requested arm at \(L\)
then meets none of the other requests by separation, impossible.

\subsection{Four terminal locks on the path}\label{sec:four-terminal-locks-on-the-path}

For \(h=4\) we can choose distinct reporters with disjoint spokes unless all four lists are the
same three-element set. Here are the details. Use the triangle-free conflict graph \(D\) of Section~\ref{sec:reserving-replacements}
on the four locks. On a \(D\) edge the lists are disjoint by triangle-freeness of \(F\). A
reporter outside the other lock costs it no choice, one on it at most two. For a nonedge we need
only avoid equality.

\begin{itemize}
\item
  With no edges, apply Hall; the only possible failure is the stated exception. For one edge
  \(AB\) or a matching \(AB,CD\), choose at \(A\) outside \(B\). With the matching, at least one
  of \(C,D\) has lost no choice; take an outside choice there and then assign the other. In the
  single-edge case assign \(C,D\) distinctly from lists of at least two. Assign \(B\) last,
  avoiding at most two equalities.
\item
  For a path \(ABC\) and an isolate, choose at \(A\) outside \(B\). If \(C\) can still choose
  outside \(B\), do so, then assign the isolate and \(B\). Otherwise take \(B\) outside \(C\),
  then assign the isolate and \(C\). Before the isolate, \(C\) in this last order has at least
  two choices.
\item
  For a path \(ABCD\), start at \(A\) outside \(B\). The lists of \(C,D\) still have at least
  two options each, one at least three. If \(C\) has a choice outside \(D\), take it, then
  assign \(B,D\) in that order. Otherwise \(C\) lost an option and \(D\) has at least three. The
  two remaining choices at \(C\) cannot both belong to both distinct locks \(B,D\). Choose
  outside \(B\), assign \(D\), then \(B\).
\item
  For a three-leaf star, use a center option meeting at most one leaf lock if available. Assign
  that leaf first, then the others distinctly. Otherwise the six leaf endpoints are three sites
  occurring twice each and the leaves form a triangle. All three sites report the central lock,
  making it heavy with each leaf. Its requested arm is isolated by separation.
\item
  For a four-cycle, suppose a choice avoids both locks on the opposite shore. Use it. The other
  lock on the same shore has at least two choices left, so avoid the possible common site of the
  two opposite locks. At most one opposite lock is affected; assign it first and then the other.
  If no such initial choice exists, every list lies on the two opposite locks and contains a
  site exclusive to either specified one of those two. Indeed on three sites all are present and
  on four at most one is absent. Direct the cycle and let each lock choose a site exclusive to
  its successor. This gives distinct choices without a reciprocal pair.
\end{itemize}

\subsection{Shapes sent to the second batch}\label{sec:shapes-sent-to-the-second-batch}

There is nothing further to check for \(|W|\le6\). With seven edges there are three wedges and
one old request. With eight there are four wedges. Except in the identical-three-list case we
may require the following: \begin{equation}\label{eq:wedge-incidence-bounds}
\begin{gathered}
 \text{No seven edges form a star and disjoint isolated edges,}\\
 \text{or two disjoint stars with at most one additional isolated edge.}
\end{gathered}
\end{equation} This follows at once from three whole wedges at distinct centers. In the seven-edge
actual-three case, if the prohibited shape occurs, the three terminal locks are disjoint, using
at most two centers, and no used center is a lock endpoint. With all three at one center their
endpoints form an independent set in \(F\); the one old edge can cost a choice at at most one
lock. Assign distinct reporters, starting there, with no reciprocal conflict possible. If two
use one center, one of those two retains its full list after the old edge is excluded. Change
that one to a third center. The unchanged reporters are not on the changed lock, so this works
also.

In the eight-edge exception let \(Z\) be the common three-element list. Its sites are disjoint
from, and \(F\)-adjacent to, all terminal lock endpoints. The four locks are not a star, as
their requested arms would then be isolated edges or a star with isolated edges. A pairwise
intersecting family of four distinct pairs is a star, so assign a repeated center \(z\in Z\) to
two disjoint locks and the other two centers \(r,s\) to the remaining locks, in an order
specified below. Every seven edges contain three complete wedges; there are at most six edges at
any two of the three centers. Thus \eqref{eq:wedge-incidence-bounds} holds except possibly for two stars
\textbf{with} an isolated edge.

We make two refinements to this choice. The second-batch witnesses were chosen using \(S\):
actual if possible, then a witness with at least eight reports, then a primary of at least six
with a fallback of at least three. If a fallback-eligible primary is a pair of \(Z\) and another
pair of \(Z\) belongs to its class, repeat the site \(z\) \textbf{outside} that primary. At most
one such primary exists: classes are disjoint, there are three pairs, and only one primary is
used in a class.

For the second refinement, let \(B=W\cap S\) and count one obligation for each edge of \(B\) and
one per second-batch book touched on an arm. At eight obligations the following bound is needed
at every site \(c\) with a touched \textbf{actual lock} incident there, regardless of the
selected witness: \begin{equation}\label{eq:star-incidence-bound}
d_B(c)+\#\{\text{touched books with actual lock incident with }c\}\le5.
\end{equation} Indeed take one arm per such book and the \(B\) edges at \(c\). The off-center arms are
isolated within this family, as in Section~\ref{sec:reserving-replacements}. Every whole wedge in it must have center \(c\), so at
distinct centers the bound is \(4+1\). In the repeated case only \(c=z\) could violate it. To
reach six requires an off-center arm in \textbf{each} of the wedges at \(r,s\), since neither
meets \(z\). In the wedge at \(r\) this arm \(ur\) would come from the second-batch triangle
\(zur\) with lock \(zr\): \(zu\) belongs to \(F\), so cannot be that lock. Thus the needed \(u\)
is fixed by the book on \(zr\), if any. The required vertex at \(s\) is different, since the
books cannot share an edge through \(z\). If both orders of the two remaining terminal locks
failed, both required vertices would lie on both locks. Choose the order avoiding this
impossibility. This proves \eqref{eq:star-incidence-bound}. At seven obligations the analogous bound is six by
\eqref{eq:wedge-incidence-bounds}, selecting one arm per touched book even if both are requested.

\subsection{No direct erasure in the second batch}\label{sec:no-direct-erasure-in-the-second-batch}

Let \(K\) now be the witnesses of second-batch books touched by \(W\), initially using the
primary if the fallback rule was used. We have \(k+f=|K|+|B|\le8\). Witnesses with at least
eight reports selected under the class-eight rule are long. Actual witnesses and fallback
primaries are short. All are outside \(F\) because their classes have been punctured, and the
assignment lists are the full \(S\) lists.

No forbidden set \(B\) alone empties a list. This is automatic for long witnesses. Six direct
losses at a short actual witness together with one requested arm would form two stars, excluded
by \eqref{eq:wedge-incidence-bounds} even in the repeated case. At a short virtual witness \(cu\), six losses give
six edges from \(c,u\) to six different reporters. The actual lock shares the anchor with
\(cu\). Its other endpoint and the book apex are both nonneighbors of that anchor in \(S\), so
no endpoint of a requested arm is one of the six reporters. Thus the six edges plus the
requested arm violate \eqref{eq:wedge-incidence-bounds} except possibly in the repeated case.

In that case \(W\) runs between \(Z\) and the terminal lock endpoints, so the nonedge \(cu\) of
\(F\) cannot have one site in each set. Two terminal endpoints have total \(W\)-degree at most
five: degree three requires membership in both singly assigned locks and at most one site can
have that property. A lone site has degree at most four. Hence \(cu\) must consist of \(z\) and
one of \(r,s\), say \(r\). All six edges there were used as forbidden edges. The requested arm
is then \(sx\) with \(x\) a terminal endpoint. The anchor is \(z\) or \(r\) and sees \(x\) in
\(F\), so the actual lock is from the anchor to \(s\), not to \(x\). Thus the primary \(zr\) and
another pair of \(Z\) share a class, contrary to the choice of \(z\).

\subsection{The overloaded site}\label{sec:the-overloaded-site}

At \(k+f\le6\) use Section~\ref{sec:reserving-replacements}. For \(k+f=7,8\), if \(d_K(c)+d_B(c)\le5\) for every endpoint \(c\) of
\(K\), apply Section~\ref{sec:bounded-incidence}. Otherwise take a site \(c\) of incidence \(g\ge6\) meeting \(K\). Put
\(q=d_K(c), a=d_B(c), m=k-q, f'=f-a\), so \(g=q+a\) and \(m+f'\le8-g\). First assign the star at
\(c\). A short virtual witness \(cu\) whose actual lock does not touch \(c\) is
\textbf{movable}: its anchor is \(u\), so it can change to its fallback \(uv\) off the star.
Every other short witness at \(c\) has its actual lock there.

After the \(a\) forbidden spokes, the star lists have lengths at least \(6-a\), or \(8-a\) for
long witnesses. Each outside forbidden edge costs at most one choice across the star. If there
are no movable witnesses, Hall holds: each long list keeps at least \(8-a-f'\ge q\) choices. For
\(q'>0\) short witnesses at eight obligations, \eqref{eq:star-incidence-bound} gives \(6-a\ge q'+1\). Failure on
\(j\ge2\) short lists then needs at least \(j(6-a-j+1)\ge4\) outside losses, but there are at
most two. At seven obligations \(6-a\ge q'\) and at most one outside loss, again sufficient.
Single lists survive by the direct-erasure test.

When a move is available, use the following cases, making no move if Hall already holds.

\begin{itemize}
\item
  At \(g=6\) every list starts with at least \(q\) options after the spokes at \(c\). A failed
  subset of \(j\ge2\) lists needs \(j(q-j+1)\le2\). Thus \(q=2,a=4,f'=2,m=0\), both short lists
  now equal to the same singleton \(\{p\}\). Move one movable witness \(cu\) to \(uv\) and
  assign \(p\) at the other witness \(ct\). Both tips lost the four forbidden neighbors of \(c\)
  and one further option each. The two outside forbidden edges can cost at most two of the three
  fallback choices. The wedge at \(ct\) can interfere only if \(v=t\) or \(v=p\): \(u\) is not a
  reporter of the star, and \(c\) cannot report \(uv\). The latter equality \(v=p\) is
  impossible since \(up\in S\). For the former, the four forbidden spokes at \(c\) have outer
  endpoints on no other \(W\) edge. Both requested arms miss these four sites by the anchor
  argument above, and the two outside losses cannot repeat an option already lost there or use
  one of these sites as a tip. The four spokes must therefore form two wedges centered at \(c\),
  the repeated case with \(c=z\). Neither \(u\) nor \(t\) can be a terminal lock endpoint since
  \(cu,ct\notin F\). Both occur in \(W\) through outside losses and so must be the two other
  sites of \(Z\). Then \(v=t\) contradicts the choice of repeated site. The fallback fits.
\item
  At \(g=7\) each list starts with at least \(q-1\) choices, with at most one outside loss.
  Every proper subfamily passes Hall (singletons survive, and any two lists include one of size
  at least \(q-1\)). Remove one movable witness and assign the rest.
\item
  At \(g=8\) there are no outside debits. Short lists have at least \(q-2\) choices and long
  lists at least \(q\). With a long witness, remove one movable short witness: the remaining
  short-only subsets have size at most \(q-2\). With all short and \(q\le2\) one move suffices
  by nonemptiness. With all short and \(q\ge3\) at least three are movable by \eqref{eq:star-incidence-bound}, or
  all are movable if no actual lock meets \(c\). Try every single movable omission first. If
  none works, omit two; the remaining lists have size at least the number remaining.
\end{itemize}

Except for the completed \(g=6\) case there are at most two outside obligations after the
changes, counting \(f'\) as well. An original outside witness avoids \(c\), the \(f'\) outside
forbidden costs and at most two conflicts against the assigned star, as in Section~\ref{sec:reserving-replacements}. It retains at
least \(6-3-f'\) choices. At a moved \(uv\), \(c\) cannot report, \(u\) is neither a remaining
tip nor a star reporter, and \(v\) costs at most one choice against the star. Hence at least
\(3-1-f'\) choices remain. One outside witness fits. With two, \(f'=0\); if one is original it
has at least three choices, so choose outside the opposite witness and assign the other
distinctly.

For two moved witnesses all initial star lists after the forbidden spokes were the same set of
\(q-2\) options. Indeed after any single movable omission, failure requires all remaining
\(q-1\) lists to be identical of size \(q-2\), by Hall. The sets coincide across omissions since
\(q\ge3\) and at least three omissions were possible. All original tips therefore have a common
\(S\) neighbor and are mutually nonadjacent in \(S\). The two moved witnesses cannot be heavy
neighbors: each contains its original tip. Use the two-list rule of Section~\ref{sec:reserving-replacements}.

\subsection{Passing the requests back}\label{sec:passing-the-requests-back}

When a move was used, the star reporters were distinct and the outside reporters distinct among
themselves. Thus no reporter was used more than twice. For any other successful assignment the
same multiplicity can be arranged as follows. If three witnesses use \(z\), their six endpoints
are distinct and lie in the independent set \(N_S(z)\). Exclude \(z\) on these three lists and
every other reporter already used twice or more. A forbidden edge blocks at most one choice
across the three lists. Each other witness accounts for at most two further deletions: a
reporter on the six endpoints can cause only reciprocity at its own endpoint's list; otherwise
it can conflict by equality at at most two lists. A repeated reporter excluded on all three
lists costs at most three across at least two witnesses. Thus at most \(3+f+2(k-3)\le13\)
options are excluded out of at least eighteen. Change an available choice. It cannot conflict
with either unchanged witness using \(z\). The total excess multiplicity above two decreases,
proving the assertion by iteration.

The assignments send at most eight pieces to the first batch: the edges in \(B\) and one wedge
per touched book. The wedge endpoint pairs belong to different second-batch lock classes, hence
are distinct and cannot be first-batch witnesses. The final lemma of Section~\ref{sec:reserving-replacements} applies. The two
continuations now have exactly the avoidance properties \eqref{eq:avoidance-schedule}. In particular at either
final graph, distinct positive actual edges of one intact book can have only the same single
reporter, and then all three edges have that reporter. Nothing requires simultaneous realization
of the two continuations.

\papersection{the-union-graph}{A common graph for the two terminal comparisons}{The union graph}

All book classifications in this section use the raw graph \(F\) \textbf{just before} the two
terminal choices. Counts of books, edges and reports are divided by \(n^2\) unless indicated
otherwise. Put \(m=|H|/n^2\), \(r=1/n\) and let \(X\ge x\) bound the original pure density. Let
\(y_8\) be the density of books opened through the second batch, \(y_3,y_4\) the cumulative
densities through the respective continuations and \(u\) the cumulative density through their
union. There is no assumption that \(u\le\max(y_3,y_4)\).

Build a graph \(J\) for this section only, starting with \(F\).

\begin{enumerate}
\item
  At each remaining book qualifying at class four, record a witness with at least four reports
  and add the two actual arms. Call this the virtual rule even if the witness equals the actual
  lock. Use this rule \textbf{also} when the lock has two actual reports.
\item
  On the other remaining books, if one actual label has at least two reports, add its two arms. Call this the ordinary rule.
\item
  If all three actual labels have the same unique reporter, add all three labels. Call these the triple-positive books.
\end{enumerate}

The first and second rules include every book in the union not already open. By Section~\ref{sec:reserving-replacements} their lock
classes are unambiguous. The other books outside the union have respectively two reports on one
actual label, three singleton reports, one report in total or none. Write \(b,A,S\) for the
densities of the first three of these four types. We have \begin{equation}\label{eq:overloaded-site-test}
J\subseteq H,\qquad |J|/n^2=m-3x+2u+2b+3A.
\end{equation} We use \(J\) for cuts only. The ability to lift six requests applies on \(F\), not on \(J\).

\subsection{The triangles of the union graph}\label{sec:the-triangles-of-the-union-graph}

Call the added edges marked. Two ordinary books are twins if they have the form \(abz,cdz\) with
locks \(ab,cd\) and the two complete reporter sets are \(\{c,d\},\{a,b\}\) respectively. Each
twin pair yields four triangles in \(J\), one through \(z\) for each cross edge of the two
locks. Each triple-positive book with its reporter gives the four triangles of a complete graph
on four vertices. These are all the triangles. In particular, writing \(T_J\) for the
\textbf{number} of triangles, \begin{equation}\label{eq:union-triangle-bound}
T_J\le4n^2(A+b/2).
\end{equation}

Here is a proof. There are no all-raw triangles. One marked edge in a triangle is possible only
in a triple-positive book, and two from the same book force the book itself, again
triple-positive. Suppose the proposed triangle has \(h=2\) or \(3\) marked edges from distinct
books. Each old book has, besides its target edge, a third site (its satellite) outside the
target. These satellites are distinct: the target edges meet, and equal satellites would repeat
an old edge. We try to keep the target and rebook each donor using one unused class of that
donor and a wedge of \(F\). At most \(2h+3-h\le6\) raw edges are involved. They have distinct
classes if the spokes are disjoint and miss the raw target edges. Avoiding those classes by
\eqref{eq:avoidance-schedule} would produce a forbidden increase.

An ordinary lock consists of one target site \(a_i\) and the satellite \(b_i\). A
triple-positive donor can use its satellite and either endpoint of its marked edge, via its
unique reporter. That reporter is outside the target and outside every involved book: at a
shared target site it has a raw contact, while the other sites of the book meeting it there are
joined to that site by book edges. A donor under the virtual rule uses its recorded witness,
always in the same class as its actual lock and still distinct in class from its requested arm.

\textbf{At least one virtual rule.} If \(h=2\), assign the other donor first avoiding the one
raw target edge, which costs at most one choice at an ordinary or virtual witness. A
triple-positive donor can use either unused label. The virtual list of four then loses at most
three choices. If \(h=3\) with at least two virtual rules, assign the third donor first. Each
remaining list keeps at least two options. If both lose two, both witnesses contain the reporter
just chosen, since a wedge can destroy two options at another witness only by reciprocity. Hence
they intersect and different choices suffice. Otherwise one list has at least three, enough even
for a heavy pair.

For \(h=3\) with exactly one virtual rule, the two other donors can be assigned compatibly. Two
ordinary locks either meet or admit at most one colliding pair of choices: their target sites
are equal or joined by a marked edge. A triple-positive donor can vary its target endpoint to
avoid a conflict at an ordinary choice, and two triple-positive donors may use different target
endpoints. The two assignments cannot destroy four distinct options at the virtual witness. Such
a loss would require four distinct ends of the two selected labels, all common raw neighbors of
the virtual endpoints. Each selected label uses one target vertex. If a virtual endpoint is on
the target, no target site is its raw neighbor. Otherwise a virtual endpoint is the virtual
book's satellite, since the witness meets its actual lock. It sees neither endpoint of its
donor's marked edge in \(F\), leaving at most one target site available. In either case the
virtual list survives.

\textbf{No virtual rule, with a triple-positive donor.} With at most one ordinary donor choose
its reporter first, avoiding the possible raw target edge. Orient the target cyclically,
choosing the ordinary donor's prescribed endpoint when applicable and a different target
endpoint for each triple-positive donor. This prevents equal-reporter conflicts; reciprocal ones
involving a triple-positive reporter are impossible. With two ordinary donors choose compatible
\textbf{different} reporters: if their locks are disjoint, at most one pair of choices collides,
and there are at least two unequal pairs among two options each. The triple-positive reporter
can now conflict with at most one choice, avoidable by changing its selected endpoint.

\textbf{Three ordinary donors.} If the \(a_i\) are distinct, the three pairwise conflicts
exclude at most \(3\cdot2<8\) choices after restricting each list to two. Otherwise exactly two
agree, say \(a_1=a_2\). A choice at the third affects at most one of the other two lists, since
to do so it must equal its satellite. One list retains at least two choices and the other at
least one; choose differently.

\textbf{Two ordinary donors.} If the locks meet, the raw target edge avoids both locks and
different choices suffice. If disjoint and the raw target edge is not \(a_1a_2\), it meets at
most one lock and there is at most one colliding pair of choices left. Finally if that edge is
\(a_1a_2\), both books have the same apex opposite their locks. Exclude \(a_2\) from the first
list and \(a_1\) from the second. Only the mutual satellite choice \(b_2,b_1\) can collide. If
this is forced, the lists were precisely the opposite endpoint pairs. These are twins. Their
reporter pairs determine the opposite locks uniquely. Both books have exactly two reports and
neither qualified for the virtual rule. Thus they are counted by \(b\) and \eqref{eq:union-triangle-bound}
follows.

\subsection{A one-report book}\label{sec:a-one-report-book}

Let \(abc\) be a book with sole report \(p\) on \(ab\), outside the union. Each omitted arm has at most one common \(J\) neighbor, more precisely \begin{equation}\label{eq:union-one-report-bound}
N_J(a)\cap N_J(c)\subseteq\{p\},\qquad
 N_J(b)\cap N_J(c)\subseteq\{p\}.
\end{equation} Suppose \(s\ne p\) belongs to the first intersection. Keep \(abp\) and \(acs\), freeing the
contacts \(as,cs\) if marked. At least one is marked because \(ac\) has no raw reporter. Denote
the possible donors by \(P=asu,\ Q=csv\). Their satellites are outside \(abc\), \(u\ne p\) since
\(ap\) is raw, and \(u\ne v\) if both exist. Again at most six raw requests suffice.

No witness of a different class can lose two distinct options to \(ap,bp\): that would require a
witness with one endpoint \(p\) and another seeing both \(a,b\) in \(F\), a second report. Thus
if there is a virtual donor and the other contact is raw, the four-list loses at most two
options. Two virtual lists each keep at least three after \(ap,bp\), so they are compatible.
With just one virtual and one other donor, choose the other first. An ordinary donor retains at
least one choice; a triple-positive \(P\) can use \(su\), and a triple-positive \(Q\) can use
\(cv\) since its reporter sees \(c\) and cannot be \(a,b\). The virtual donor loses at most two
additional options.

For the remaining cases we give the choices explicitly. Each named pair is closed with the corresponding donor's reporter.

\begin{itemize}
\item
  If \(cs\) is raw, use \(su\) for a triple-positive \(P\), or its prescribed ordinary lock. At
  \(su\) avoid \(c\), at \(au\) avoid \(p\); a triple-positive reporter cannot be \(c\) because
  \(ac\) is occupied.
\item
  If \(as\) is raw, use \(cv\) for a triple-positive \(Q\), or the prescribed lock. At \(cv\)
  neither \(a\) nor \(b\) can report. At \(sv\) avoid \(a\); \(b\) cannot report since \(sb\)
  together with \(sa\) would give a second report on \(ab\).
\item
  If both are marked and \(Q\) is triple-positive, use \(cv\). Its reporter is outside
  \(\{a,b,s,u\}\), since \(ac,bc,sc,su\) are occupied. Use \(su\) at triple-positive \(P\) or
  its ordinary lock, avoiding \(p\) at \(au\). No reciprocal conflict occurs.
\item
  For triple-positive \(P\) and ordinary \(Q\), the reporter of \(P\) is neither \(c\) nor
  \(v\). At \(cv\) use \(su\) for \(P\). At \(sv\) with \(v\ne p\) use \(su\) and distinct
  reporters. At \(sp\) instead use \(au\) for \(P\) and exclude \(b\) at \(sp\); \(a\) is
  impossible there.
\item
  For two ordinary donors the only necessary exclusions for \(ap,bp\) are \(p\) at \(au\) and
  \(b\) at \(sp\). If the locks both contain \(s\), the \(su\) list retains two choices; take
  distinct reporters. Otherwise the target ends in \(\{a,c,s\}\) are joined by a nonraw pair. A
  reciprocal collision requires \(v\) at \(P\) and \(u\) at \(Q\). If both lists lost a choice
  then \(v=p\) and the choice at \(P\) was excluded. Otherwise a list of size at least two
  suffices.
\end{itemize}

These choices give the forbidden increase. Interchanging \(a,b\) proves \eqref{eq:union-one-report-bound}.

\subsection{Turning omitted arms into crossing edges}\label{sec:turning-omitted-arms-into-crossing-edges}

Let \(K\) be any upper bound on the maximum cut of \(H\) divided by \(n^2\). Let \(B\) consist
of the two arms from each of the \(Sn^2\) one-report books outside the union, and \(L\) their
locks. In \(G=J\cup B\cup L\) write \(d_i,w_i,q_i\) for the degrees in \(J,B,L\) divided by
\(n\), respectively, \(h_i=d_i+w_i+q_i\), and \(\mathbb E\) for the uniform vertex mean. We have
\(q_i\le w_i\) and \(\mathbb E w=4S,\ \mathbb E q=2S\). Starting a cut at the neighborhood in
\(J\) of a uniform pivot gives expected crossing density on \(J\cup B\) at least \[
 \mathbb E(d^2+dw)-6T_J/n^3-4rS.
\] Indeed an edge \(ij\) crosses with probability \(d_i+d_j-2|N_J(i)\cap N_J(j)|/n\). Use \eqref{eq:union-one-report-bound} on \(B\).

Fix \(16\le N\le n\) and put \(\mu=.46\). We prove \begin{equation}\label{eq:union-cut-comparison}
\begin{gathered}
 2u+Qb+PA+R_1 S\le B_2:=K/(4\mu)+\mu/4-m+3X,\\
 Q=2-\frac3{\mu N},\quad P=3-\frac6{\mu N},\quad
 R_1=\max\{.8-.86/(\mu N),\ .729\}.
\end{gathered}
\end{equation}

For the first option add each \(B\) neighbor of the pivot to its neighborhood side independently
with probability \(.2\). A move of \(j\) at pivot \(i\) earns at least \(n(h_j-2d_i)\) crossings
by itself; adjacent moves cost two of these gains. After averaging, the extra is at least
\(.2\mathbb E[w h-2wd]-.04\mathbb E[w^2-rw]\). The original \(L\) crossings were simply omitted,
not subtracted again. Combining terms gives \[
 K\ge\mathbb E(d+.4w)^2+.2\mathbb E(wq)+.04r\mathbb E w-6T_J/n^3-4rS.
\] Here \(\mathbb E(wq)\ge r\mathbb E q=2rS\) by integrality. Take the square tangent at
\(\mu\), use \(\mathbb E d=2(m-3x+2u+2b+3A)\) and \eqref{eq:union-triangle-bound}, and divide by \(4\mu\). This
gives the first option of \eqref{eq:union-cut-comparison}.

For the other option use a separate probability \(a_{ij}\in[0,1/2]\) to move \(j\) at pivot \(i\) for each directed arm. Put \[
 z_{ij}=\min(d_i,w_j),\quad u_{ij}=\min(w_i,h_j-z_{ij})-r,\quad
 g_{ij}=a_{ij}(h_j-2z_{ij})-a_{ij}^2u_{ij}.
\] Then \begin{equation}\label{eq:second-observation-cut-bound}
K\ge\mathbb E(d^2+dw)-6T_J/n^3-4rS+
       n^{-2}\sum_{ij\text{ directed in } B} g_{ij}.
\end{equation} In fact take \(z'\) to be the fraction of sites in \(N_J(i)\) joined to \(j\) in \(G\). The
gain for moving \(j\) alone uses \(h_j-2z'\). Apply \(2a_{ij}a_{ik}\le a_{ij}^2+a_{ik}^2\) on
adjacent moves. The other movable neighbors of \(j\) number at most both \(nw_i-1\) and
\(n(h_j-z')-1\), excluding \(i\) itself. This proves the change formula with \(z'\) instead of
\(z_{ij}\). By \eqref{eq:union-one-report-bound} at most one \(J\) contact and at most \(nw_j-1\) contacts of \(B\)
contribute to \(nz'\). Thus \(z'\le z_{ij}+e_{ij}\) with \(ne_{ij}\) the number of \(L\)
contacts from \(j\) into \(N_J(i)\). Increasing the argument of \(g\) loses at most
\(2a_{ij}\le1\) per unit, and \(g\) is nonincreasing. Each such \(L\) edge initially crossed and
is counted at most once for this pivot, since \(j\) is its outside endpoint. The initial \(L\)
crossings pay for this replacement, proving \eqref{eq:second-observation-cut-bound}.

For an arm order the two endpoint triples \((d,w,q),(D,W,Q')\) so \(w\le W\). Here \(D\) is a
local degree, not the packing parameter. Write \(g\) for the gain moving the first endpoint,
using \(h=d+w+q,\ z=\min(D,w),\ u=\min(W,h-z)-r\), and \(g'\) for the reverse. With
\(\ell=.055\) we can achieve \begin{equation}\label{eq:terminal-report-bounds}
\frac{(d-\mu)^2}{w}+d+g+\frac{(D-\mu)^2}{W}+D+g'
    +\ell(1-q/w-Q'/W)\ \ge\ 2\mu\cdot.729+2r.
\end{equation}

\begin{itemize}
\item
  For \(w\ge.275\) take both probabilities \(.2\). Use \(z\le D,\ u\le W-r\) and their reverses.
  Completing both squares gives the lower bound \(1.6\mu+.08r+\ell+(.2-\ell/w)q+(.2-\ell/W)Q'\).
  The last two terms are nonnegative and \(.791+.08r\ge.67068+2r\).
\item
  For \(w<.275,W\le.31\) take the same probabilities with \(z\le w,\ u\le W-r\) and their
  reverses. Completing the squares gives at least
  \(2.4\mu-.60(w+W)+.08r+\ell-(\ell-.2w)_+-(\ell-.2W)_+\). This decreases in both degrees and
  suffices at \(.275,.31\).
\item
  Otherwise move the first endpoint with probability \(a=.326\) and the second with \(b'=.189\).
  Write \(p_0=.220,\ y_0=.3202\). Since \(0\le a-p_0\le a^2\), charge the minimum in \(u\) with
  weight \(a-p_0\) on \(h-z\) and the rest on \(W\). Thus \[
  \begin{aligned}
   g&\ge p_0h-(a+p_0-y_0)w-y_0D-(a^2-a+p_0)W+a^2r,\\
   g'&\ge b'(D+W+Q'-2d)-b'^2(w-r).
  \end{aligned}
  \] The linear coefficients of \(d,D\) are now \(1+p_0-2b',1+b'-y_0\). Completing their squares and using \(b'W\ge\ell\), \(0\le q\le w\), gives at least \[
   \mu(2+p_0-b'-y_0)+(a^2+b'^2)r+.001238w+.00002064W-(p_0w-\ell)_+.
  \] At \(n=16\) the integer \(nw\) forces \(w\le.25\), so the last loss vanishes and the
  constant is \(.7958428125>.79568\). At \(n\ge17\) the loss is at most \(.0055\) and the
  difference after dropping both positive terms is smallest at \(r=1/17\), exceeding \(.00149\).
\end{itemize}

Sum \eqref{eq:terminal-report-bounds} over all \(2Sn^2\) arms and divide by \(n^2\). The \(\ell\) terms cancel
since \(\sum_i nq_i=2|L|=|B|\). The squared terms count one full mean square per incident
vertex, with the unused squares nonnegative. Thus \eqref{eq:second-observation-cut-bound} gives \(K\ge2\mu\mathbb E
d-\mu^2-6T_J/n^3+4\mu\cdot.729 S\). The same substitution as before proves \eqref{eq:union-cut-comparison}.

\papersection{cuts-after-the-last-opening}{Cuts after the last opening}{Cuts after the last opening}

The estimates here apply to one history of openings at a time. They do not require two histories
to produce the same cut. Throughout this section, \(e(G)\) and \(\operatorname{mc}(G)\) count
edges, the latter in a largest cut. The parameters \(m,x,y\) below are normalized by \(n^2\).
All decimals are exact.

\subsection{The estimate and its hypotheses}\label{sec:the-estimate-and-its-hypotheses}

Let \(H\) be a graph with \(mn^2\) edges on \(n\) sites. Suppose \(xn^2\) edge-disjoint
triangles of \(H\) have been selected. Start \(S\) with all the other edges of \(H\). In
\(yn^2\) of the selected triangles, put two of the three edges back into \(S\). Assume:

\begin{itemize}
\item
  \(S\) is triangle-free.
\item
  In each selected triangle still entirely outside \(S\), either at most one pair has a common
  neighbor in \(S\), or all three pairs have exactly one common neighbor each and it is the same
  site for all three.
\end{itemize}

No hypothesis on the number of common neighbors is needed for the one pair in the first alternative. Put \(w=.89\). Then \begin{equation}\label{eq:terminal-cut-bounds}
\frac{\operatorname{mc}(H)}{n^2}\ \ge\
 w(2m-4x+2y)-\frac{w^2}4-
 \begin{cases}
 .71/n^2 & (16\le n\le19),\\
 1.6(x-y)/n & (n\ge20).
 \end{cases}
\end{equation}

To make the comparison graph \(J\), keep \(S\), ignore the third edge of each opened triangle,
and add the following edges to \(S\). In the first alternative keep two pairs having no common
neighbor; in the second keep all three pairs. Write \(C=J-E(S)\) for the graph of the added
edges. Each edge of \(C\) has at most one common neighbor in \(S\). Call a triangle with two
edges in \(S\) and one in \(C\) a \emph{wedge}, with its two \(S\)-edges as spokes and its
\(C\)-edge as closing pair. The wedges come in groups of three, one group at each occurrence of
the second alternative. A group consists of three leaves pairwise joined in \(C\) and one center
joined to them in \(S\). Spokes may be shared by groups. If there are \(Z\) groups, then \begin{equation}\label{eq:terminal-comparison-graph}
e(S)=(m-3x+2y)n^2,\qquad e(C)=2(x-y)n^2+Z,\qquad
 e(J)+e(S)-Z=(2m-4x+2y)n^2.
\end{equation} We will prove the bounds for \(J\), a subgraph of \(H\). The first bound pays a fixed
rounding loss even if many groups survive. The second pays proportionally to the number of
remaining triangles, which matters when only a few remain.

\subsection{A cut from one vertex}\label{sec:a-cut-from-one-vertex}

For any triangle-free spanning \(S\subseteq J\), let \(T\) count all wedges and let \(O\) count
incident pairs of edges, one in \(S\) and one in \(C=J-E(S)\), whose other ends are nonadjacent
in \(J\). Set \[
 s_i=d_S(i),\qquad c_i=d_C(i),\qquad D_i=s_i+c_i/2,\quad
 \beta(J)=e(J)-\operatorname{mc}(J),\quad
 \sigma(J,S)=n^2/4-e(S)-\beta(J).
\] For each pivot \(v\), let \(J_v,S_v\) be the induced graphs on \(N_C(v)\). Put \(N_S(v)\) on
one side and all nonneighbors of \(v\) in \(J\), including \(v\), on the other. Cut \(J_v\)
optimally, reversing both sides with probability one half. Summing these expected cut sizes
gives \begin{equation}\label{eq:single-vertex-cut}
n\operatorname{mc}(J)\ \ge\
 \sum_i D_i^2+O/2-3T+\sum_v \sigma(J_v,S_v).
\end{equation} Indeed, writing \(A=N_S(v)\) and \(B=N_C(v)\), the fixed sides contribute \(\sum_{i\in A}
d_J(i)-2e(J[A])-e_J(A,B)\); the remaining contribution is \(\sum_{i\in B} d_J(i)/2-\beta(J_v)\).
Over the pivots, \(\sum e(J[A])=T\) and \(\sum e_J(A,B)=\sum_i s_ic_i-O=2T+2\sum_v e(S_v)\), by
counting triangles with one or two \(S\)-edges. Substitution gives \eqref{eq:single-vertex-cut}.

\subsection{A fixed rounding loss for grouped wedges}\label{sec:a-fixed-rounding-loss-for-grouped-wedges}

We first allow groups with just two leaves as well as those with three. A two-leaf group is one
wedge. Suppose the wedges are partitioned into such groups and no closing pair belongs to two
wedges. If \(z,p\) count the three- and two-leaf groups respectively, define \[
 P=e(J)+e(S)-z-p/2.
\] We prove \begin{equation}\label{eq:fixed-grouped-rounding}
\operatorname{mc}(J)\ge wP-w^2n^2/4-\kappa
\end{equation} in two cases: first \(w=1,\ \kappa=1/4\); then \(.89\le w\le1,\ t=(1-w)n\le2.9,\
\kappa=.71\). The first case controls smaller induced graphs even in the proof of the second.
The second, with \eqref{eq:terminal-comparison-graph}, proves the short-order part of \eqref{eq:terminal-cut-bounds}.

\textbf{Reduction.} In either case fix \(w\) and choose a failure minimizing first \(n\), then
\(e(S)\). At orders at most three the claim is immediate: \(wP-w^2n^2/4\le P^2/n^2\) for
\(n>0\), with \(P\le4.5\) on a triangle; if there is no triangle all edges can be cut. A spoke
shared by at least two groups could be moved into \(C\). In each affected group the price falls
by \(1/2\), because it loses a leaf, and the moved edge cannot close a new wedge by
triangle-freeness. Thus \(P\) would not decrease. It follows that no spoke is shared in this
minimal failure.

Write \(m_i=n-1-d_J(i)\), excluding the missing loop. At a group with center \(r\) and \(\ell\) leaves, call the \(k_a=s_a-1\) other \(S\)-neighbors of leaf \(a\) its extras. Then \begin{equation}\label{eq:shared-spoke-neighbors}
m_r\ge K:=\sum_{a} k_a,\qquad m_a\ge s_r-\ell.
\end{equation} Each extra \(x\) at \(a\) is missing from \(r\) in \(J\): an \(S\)-edge would give a triangle
and a \(C\)-edge a second group using \(ra\). The lists of extras at different leaves are
disjoint because the closing pair has a unique common neighbor. The second assertion follows in
the reverse direction on the same spoke.

If site \(i\) occurs as a leaf in \(d\) groups, deletion loses at most \(s_i+d_J(i)-d/2\) from
\(P\). On reinsertion we can cut at least \(\lceil d_J(i)/2\rceil\) incident edges. Minimality
implies \begin{equation}\label{eq:grouped-degree-pairs}
w(s_i-d/2)-(w-1/2)(m_i+1)+w^2/4-(1-w)^2n/2
 -\tfrac12\mathbf{1}_{d_J(i)\text{ odd}}>0.
\end{equation} Here and below, a leaf's degree means its \(S\)-degree. By \eqref{eq:grouped-degree-pairs} a degree-one leaf
is universal in \(J\) and \(n\) is odd. A degree-two leaf has \(m_i\le2\), or \(m_i\le1\) if
used twice as a leaf.

Two degree-one leaves are impossible except in the same two-leaf group. In all other cases
deleting both saves at least one unit in group price, so loses at most \(2n-2\) from \(P\).
Putting them back on opposite shores in the better orientation cuts at least \(n-1\) edges,
enough since \(2w-w^2\le1\). The same proof excludes a degree-one leaf and a degree-two leaf
with \(m_i=1\) in the same three-leaf group: the loss is at most \((2n-4)+3-1\), and reinsertion
cuts at least \(1+\lceil(2n-5)/2\rceil=n-1\) edges.

\textbf{Accounting at the pivot.} Each \(J_v\) inherits groups by restriction, dropping groups
without their center or with fewer than two leaves. By the first case of \eqref{eq:fixed-grouped-rounding}, by
induction when proving that case, \(\sigma(J_v,S_v)\) is at least minus the inherited group
price minus \(1/4\). A group at \(r\) can cost at most its weight in each of just \(c_r\)
children. Expand \(D_i^2\) around \(wn/2\) in \eqref{eq:single-vertex-cut}, and subtract \(n\) times the right
side of \eqref{eq:fixed-grouped-rounding}. At a site \(r\) let \(u=s_r\), let \(f,g\) count three- and two-leaf
groups centered there, and put \(h=f+g/2,\ \tau=\kappa-1/4\). Our lower bound for the difference
is \(O/2\) plus a sum over sites of \begin{equation}\label{eq:grouped-leaf-cases}
\tau+\frac{(u-m_r-1+t-2h)^2}{4}+h(2u-h)-9f-3g.
\end{equation} Indeed the price term is \((wn-c_r)h\) before completing the square and \(T=\sum_r(3f+g)\).
Since \(u\ge3f+2g\), the last three terms are at least \(5f^2+6fg+7g^2/4-9f-3g\), nonnegative
when \(f+g\ge2\). For a single group the only negative values, before the square and \(\tau\),
are: \[
\begin{array}{c|cc}
 & u=\ell & u=\ell+1\\\hline
 \ell=3 & -4 & -2\\
 \ell=2 & -5/4 & -1/4
\end{array}
\]

\textbf{Counting distinct open pairs.} For each extra \(x\) of a leaf \(a\) and each sibling \(b\), the edge \(bx\) is not in \(S\). Record one of the pairs counted by \(O\): \[
 \mathrm{I}:\ rb,bx\quad\text{if }bx\in C;\qquad
 \mathrm{II}:\ xa,ab\quad\text{if }bx\notin J.
\] Within either list all records are distinct. In I the spoke \(rb\) fixes its group and \(x\)
identifies \(a\); in II the closing edge \(ab\) fixes its group and \(xa\) identifies \(a\). In
a collision keep I. If II is lost, the group producing I must have center \(x\) and leaves
\(a,y\), where \(y\) is an extra of \(b\) (it cannot be \(r\) since \(xr\) is absent). Then
\(ay\) lies in \(C\), so \(ra,ay\) is a surviving I in the original group. This pairing of lost
and surviving records is injective, since the common \(S\)-neighbor \(x\) of \(a,y\) is unique.
At least half of each group's records survive. With three leaves each having one extra, at least
four of the six records survive: each sibling pair can lose at most one of its two records, and
losing one at all three pairs forces an \(S\)-triangle on the three extras.

At \(u=\ell+1\), \eqref{eq:shared-spoke-neighbors} excludes degree-one leaves. For \(\ell=3\) we get at least four
records (use the last observation when \(K=3\)); for \(\ell=2\) at least one. These pay the
corresponding entries from \(O/2\). It remains to treat \(u=\ell\).

\textbf{The case \(w=1\).} Without a degree-one leaf, a three-leaf group has \(K\ge3\) and gets
at least \(m_r^2/4+2\ge4\) from the square and \(O/2\). A two-leaf group gets at least
\(m_r^2/4+1/2\ge5/4\). A group containing a degree-one leaf may fall short by \(5/4\) for two
leaves. For three leaves it has \(K\ge2\), at least two type I records at the universal leaf,
and at least one surviving record between the other two. Its shortage is at most
\(4-1-3/2=3/2\). Such a group is unique and possible only at odd \(n\ge5\). In that case \[
 \operatorname{mc}(J)-P+n^2/4\ \ge\ -1/4-3/(2n)>-3/4.
\] The left side lies in \(1/4+(1/2)\mathbb Z\), so is at least \(-1/4\). This proves the first case.

\textbf{The shifted case.} We can use \(\tau=.45\), rounding down from \(.46\). A degree-one
leaf contributes \(\tau+t^2/4\). Each degree-two leaf can contribute to each group claiming it
at least \[
 B=\min\{\tau+(t-1)_+^2/4,\ \tau/2+t^2/8\},
 \qquad a_+=\max\{a,0\}.
\] Use its entire site contribution when claimed once and halves when claimed twice, by \eqref{eq:grouped-degree-pairs}. It cannot itself be a center, since one spoke is already in use.

For two leaves, \(K\ge3\) gives \(\tau+1\) from the center and the surviving records. At \(K=2\)
without a degree-one leaf use \(\tau+1/2+2B\). With a degree-one leaf use \(2\tau+1/2\) for
\(K>0\), and \(3\tau\) otherwise.

For three leaves without a degree-one leaf the following lower bounds all exceed four: \[
\begin{array}{c|l}
 K\ge5& \tau+5/2+(5-2.9)^2/4\\
 K=4& \tau+2+(4-t)^2/4+2B\\
 K=3& \tau+2+(3-t)^2/4+3B.
\end{array}
\] In the last two rows the sums of the square terms, on the two branches of \(B\), are at least \(1.5,2\) and \(.75,1.35\) respectively, by completing squares.

Finally let \(a\) have degree one in a three-leaf group with siblings \(b,c\). The center and
\(a\) contribute \(2\tau+[(m_r-t)^2+t^2]/4\ge2\tau+m_r^2/8\). There are \(m_r\) open pairs
\(ra,ax\), one per missing neighbor \(x\) of \(r\), including any already counted there. No
other group can claim them: \(ra\) is unshared and \(ax\) cannot close a wedge since \(a\) has
just the neighbor \(r\) in \(S\). At least one record survives between \(b,c\). Thus \(m_r\ge3\)
suffices, since \(2\tau+9/8+2>4\).

If \(m_r=2\), both \(b,c\) have degree two and their distinct extras exhaust the missing
neighbors of \(r\). Each nonuniversal one of \(b,c\) misses at least two sites by the two-leaf
deletion argument, hence misses at least one \(C\)-neighbor \(v\) of \(r\) (only the opposite
extra could be missing otherwise). This gives a further open pair \(rb,rv\) or \(rc,rv\). It is
not a type I on that spoke, since its \(C\)-edge is at \(r\), nor a type II, since \(r\) uses
all its spokes as center and \(rv\) cannot close a wedge.

If neither is universal we have at least five pairs, giving at least \(3\tau+1/2+5/2\). If one
is universal we have at least four pairs: either the other contributes a further pair or both
sibling records are type I. A universal degree-two leaf supplies at least half its square
\((1+t)^2/4\). The total is at least \[
 3\tau+2+\frac{(2-t)^2+t^2+(1+t)^2/2}{4}
 \ \ge\ 3\tau+2+.90>4.
\] This finishes \eqref{eq:fixed-grouped-rounding}.

\subsection{A linear bound for the smaller cuts}\label{sec:a-linear-bound-for-the-smaller-cuts}

For the second part of \eqref{eq:terminal-cut-bounds} a loss of \(1/4\) on every child in \eqref{eq:single-vertex-cut} can be
too much. We use a different induction. On an arbitrary order \(h\), assume only that \(S\) is
triangle-free and each edge of \(C\) has at most one common neighbor in \(S\). Then \begin{equation}\label{eq:lower-order-cut-cost}
\sigma(J,S)\ \ge\ -3h/8-T/4.
\end{equation} In particular the loss \(3h/8\) can be reduced by \(1/8\) for odd \(h\), since \(4\sigma+T\) is integral.

Choose a failure minimizing \(h\), then \(e(S)\). Orders at most three satisfy the bound
directly. The graph \(J\) is connected by additivity of cut sizes over components and
superadditivity of \(h^2/4\). Each \(S\)-edge belongs to at most three wedges: moving one on
four or more to \(C\) increases \(\sigma\) by one but decreases \(T/4\) by at least one, without
creating a new wedge.

We use the connected-graph bound \(\operatorname{mc}(J)\ge e(J)/2+(h-1)/4\). Here is a proof.
Split at a cut vertex if there is one and combine the cuts, agreeing at that vertex. Otherwise
delete an odd-degree vertex and recover at least half its degree plus \(1/2\) on return. In the
remaining 2-connected even-degree case, delete adjacent vertices whose removal leaves the graph
connected. The first to return has an odd number of neighbors already present, gaining the
required \(1/2\) above half. For existence, delete \(u\) and, if the remaining graph has a cut
vertex, choose a smallest component obtainable by removing one cut vertex of that graph. No
vertex in the component can disconnect the graph without \(u\), or a smaller component would
result. Some vertex there sees \(u\) by 2-connectivity. That vertex and \(u\) are the desired
pair; in the absence of a cut vertex after deleting \(u\), take any neighbor. This proves the
bound by induction starting at orders one and two.

In this subsection write \(d_i=s_i\) and \(l_i=h-d_J(i)\) \textbf{including} the missing loop. Set \[
 U=\sigma+3h/8+T/4,\qquad
 A=\sum_i[3/8-d_i/2+(l_i+1)/4]+T/4.
\] The connected-graph bound gives \(A\le U+1/4\). Since \(U<0\) implies \(U\le-1/8\), it follows that \begin{equation}\label{eq:group-counts}
hU+3A\le(h+3)U+3/4\le(3-h)/8<0.
\end{equation}

For an oriented \(S\)-edge \(ij\), set \(p_{ij}=|N_S(i)\cap N_C(j)|\). At pivot \(i\) in
\eqref{eq:single-vertex-cut}, switch at most one vertex \(j\) of \(N_S(i)\) to the opposite side before the
fair flip. This gains at least \(p_{ij}-l_i\) on the fixed sides, leaving the expectation on the
other edges unchanged. Taking the best switch or none gives a gain at least \[
 H_i=\frac{1}{d_i}\sum_{j\in N_S(i)}(p_{ij}-l_i)_+
\] when \(d_i>0\), and zero otherwise. A wedge centered at \(i\) with leaves \(j,k\) disappears
from every child whose pivot lies in \(N_S(i)\cup N_S(j)\cup N_S(k)\). This union has size
\(d_i+d_j+d_k-1\): the first set is disjoint from the other two, whose sole intersection is
\(i\). Summing these sizes over wedges gives \[
 L=\frac12\sum_{ij\text{ oriented in }S} p_{ij}(d_i-1+2d_j).
\] Apply \eqref{eq:lower-order-cut-cost} in the smaller children of \eqref{eq:single-vertex-cut} and use \(D_i=(h+d_i-l_i)/2\). Since \(h-c_i=d_i+l_i\) and \(\sum_v T_v\le hT-L\), we obtain \begin{equation}\label{eq:linear-penalty-prices}
hU\ge \sum_i\left[\frac{(d_i-l_i)^2}{4}+\frac38(d_i+l_i)+H_i\right]
       +O/2-3T+L/4.
\end{equation}

Add \(3A\) to the right side. Isolated vertices of \(S\) give positive contributions; distribute
each other site's share evenly among its incident \(S\)-edges, keeping the corresponding summand
of \(H_i\) on each edge. For an edge \(ij\) write \[
 d=d_i\le s=d_j,\qquad l=l_i,\ k=l_j,\ p=p_{ij},\ q=p_{ji}.
\] Then \(0\le p\le d-1\), \(0\le q\le s-1\), \(p+q\le3\), \(l\ge s-q\), \(k\ge d-p\). For
example, of the \(k\) missing sites at \(j\), exactly \(d-p\) are \(S\)-neighbors of \(i\). At
most \(l-1\) of the \(k\) are missing from \(i\) as well, since \(i\) itself is not shared. The
rest give open pairs using \(ij\). Count also in the reverse direction, using only the larger
bound. With \[
 F(d,l,p)=\frac{15+2(d-l)^2-9(d-l)+8(p-l)_+}{8d},
\] the amount at \(ij\) is at least \begin{equation}\label{eq:local-arithmetic-target}
\begin{aligned}
 &F(d,l,p)+F(s,k,q)
 +\frac{p(d+2s-10)+q(s+2d-10)}8\\
 &\hspace{20mm}+\frac12\max\{0,k-d+p-l+1,l-s+q-k+1\}.
 \end{aligned}
\end{equation} Here \(2T=\sum_{ij}p_{ij}\) on oriented edges, and every counted open pair has just one \(S\)-edge.

This is nonnegative. Indeed \(F\ge5/(8d)\) by the integer minimum at \(d-l=2\) after dropping
the positive part. Thus \(s+2d\ge10\) is immediate. Otherwise clip \(l,k\) above at \(s\): each
\(F\) can only decrease, and the last maximum cannot increase, since \(d-p,s-q\ge1\). For
clarity the exact minima of \eqref{eq:local-arithmetic-target} in the remaining short ranges are \[
\begin{array}{c|c|l}
 d&s&\text{minima in increasing order of }s\\\hline
 1&1,\ldots,7&15/4,\ 13/8,\ 7/6,\ 17/16,\ 99/40,\ 9/2,\ 405/56\\
 2&2,\ldots,5&0,\ 1/24,\ 5/32,\ 11/16\\
 3&3&1/6 .
\end{array}
\] To reproduce the table, substitute \(p=0,\ldots,\min(3,d-1)\), \(q=0,\ldots,\min(3-p,s-1)\),
\(l=s-q,\ldots,s\), \(k=d-p,\ldots,s\). This contradicts \eqref{eq:group-counts} and proves
\eqref{eq:lower-order-cut-cost}.

\subsection{A proportional loss from order twenty}\label{sec:a-proportional-loss-from-order-twenty}

Return to the comparison graph of \eqref{eq:terminal-comparison-graph}. In \eqref{eq:single-vertex-cut}, apply \eqref{eq:lower-order-cut-cost} to
each child, retaining the \(1/8\) for odd order. For a group centered at \(r\) with leaves
\(a,b,c\) write \[
 L_r=n-\frac13\sum_{\{i,j\}\subset\{a,b,c\}}
       |N_C(r)\cap N_C(i)\cap N_C(j)|.
\] Here \(L_r\) is specific to that group, even if other groups have the same center. Thus
\(L_r\ge n-c_r\) and \(\sum_v T_v=3\sum_{\mathrm{groups}}(n-L_r)\). Expand \(D_i^2\) at
\(.445n\). Since \(\sum_i c_i=4(x-y)n^2+2Z\) and \(T=3Z\), the desired second bound of
\eqref{eq:terminal-cut-bounds} follows if \begin{equation}\label{eq:large-order-site-price}
\sum_i V_i+O/2\ \ge\ \sum_{\mathrm{groups}}(9.8-.14n-.75L_r),\qquad
 V_i=(D_i-.445n)^2+.025c_i+\tfrac18\mathbf{1}_{c_i\text{ odd}}.
\end{equation} Indeed, charging \(.40\sum_i c_i\) in place of \(.375\sum_i c_i\) leaves the \(.025c_i\) in
\(V_i\); the portion \(1.6(x-y)n^2\) of that charge is exactly the allowed loss in the sum of
the \(n\) cuts.

At a center \(r\) put \(u=s_r\) and \(j=n-c_r\ge u+1\). A positive term needs \(j\le9\). There are at most \[
 G(u)=\left\lfloor\frac{u\lfloor (u-1)/2\rfloor}{3}\right\rfloor
\] groups at \(r\), since each leaf uses two distinct closing pairs per group and cannot repeat
either. Improve \(G(5)\) to two: two triples on five sites must share exactly one site, and the
unused pairs then form a four-cycle. For \(n=20\), substitution of \(D_r-.445n=u+.055n-j/2\)
gives the following values of \(V_r-G(u)(9.8-.14n-.75j)\): \[
\begin{array}{c|c|l}
 u& j & \text{value or minimum}\\\hline
 3&4,\ldots,9 & .81,\ -.19,\ -.94,\ -.94,\ -.69,\ .31\\
 4,5,6,7,8&u+1,\ldots,9& .51,\ 2.46,\ 5.91,\ 10.11,\ 19.56\ \text{(minima by }u\text{)} .
\end{array}
\] Each increase of \(n\) by one adds, before the parity term, \[
 .11(u+.055n-j/2)+.055^2+.025+.14G(u).
\] This is at least \(1/8\) except on the first step for \(u=3,j=9\), where it is \(.124025\)
and the balance stays positive. These are local arithmetic tables only; the companion check for
Section~\ref{sec:cuts-after-the-last-opening} evaluates both tables in rational arithmetic.

Only \(u=3\) with \(j=5,6,7,8\) can still fall short. Its center supports just one group. If a
spoke \(ra\) is shared, the other group is centered at \(a\) with leaves \(r,b',c'\). Both
\(b',c'\) lie in \(N_C(r)\) but are \(S\)-neighbors of \(a\). Thus both wedges at \(r\)
containing \(a\) disappear in both of those children, four extra disappearances beyond the \(j\)
sites outside \(N_C(r)\). This increases \(.75L_r\) by at least one, paying the full shortfall.

Now assume all three spokes unshared. The extras of the three leaves are disjoint and missing from \(r\) by the argument of \eqref{eq:shared-spoke-neighbors}. Hence \begin{equation}\label{eq:unshared-spoke-budget}
\sum_{a\text{ leaf}}(s_a-1)\le j-4.
\end{equation} Two open pairs on these three spokes suffice to pay the shortfall; neither can be charged
elsewhere since each uses a unique, unshared \(S\)-edge. Suppose there is at most one such pair.
Call a spoke clean if it carries none. For a clean spoke \(ra\), with siblings \(b,c\), one has
\begin{equation}\label{eq:equality-neighbor-set}
N_C(a)=N_C(r)\cup\{b,c\}.
\end{equation} Indeed a \(C\)-neighbor of \(r\) is adjacent to \(a\) by cleanliness, and cannot be an
\(S\)-neighbor of \(a\) by nonsharing. Conversely each \(C\)-neighbor of \(a\) is adjacent to
\(r\), whose only \(S\)-neighbors are \(a,b,c\).

Among the centers now under consideration, a leaf \(a\) can occur on a clean spoke only once. If
\(wa\) were a second such spoke, \(w\) and \(r\) would be nonadjacent by nonsharing. Neither
\(b\) nor \(c\) could be another leaf at \(w\), since that would repeat a closing pair. By
\eqref{eq:equality-neighbor-set} at \(w\) both \(b,c\) must then belong to \(N_C(w)\). But \(rb,bw\) and
\(rc,cw\) are two open pairs at \(r\), a contradiction. A clean leaf with \(s_a\le3\) cannot be
a center itself, since any such group would use \(ar\). Its entire \(V_a\) is therefore
available.

For \(j=5,6,7,8\) respectively each such leaf supplies at least \(.75,.40,.50,.35\). In fact \[
 V_a=(s_a+1+.055n-j/2)^2+.025(n-j+2)+\tfrac18\mathbf{1}_{n-j\text{ odd}}.
\] For \(j=5,6\) use \(s_a=1,n=20\) even without the parity term. For \(j=7\) the minimizing
positive integer degree is one; substitution at \(20,\ldots,24\) gives at least \(.50\), and
thereafter the linear term suffices. For \(j=8\) the linear term always suffices. By
\eqref{eq:unshared-spoke-budget} all three leaves have degree at most three if \(j\le6\), and at least two do if
\(j=7,8\). Without an open pair, these three or two contributions suffice. With one open pair
lose at most one contribution but add \(1/2\). This pays every remaining entry in the table,
proving \eqref{eq:large-order-site-price} and \eqref{eq:terminal-cut-bounds}.

\papersection{the-surviving-labels}{Counting reports on the surviving labels}{The surviving labels}

We give the report bounds needed in the terminal estimates and the two signed tests. All counts
of edges, classes, books and reports are divided by \(n^2\); a report itself is counted once
before this division. A common \textbf{degree} is the number of reporters on the given label
divided by \(n\), so a sum of normalized common degrees has one further factor \(r=1/n\).

\subsection{The terminal counts}\label{sec:the-terminal-counts}

Let \(B_2\) and the weights \(Q,P,R_1\) be as in \eqref{eq:union-cut-comparison}, or more generally any numbers satisfying \[
 2u+Qb+PA+R_1 S\le B_2 .
\] Give each book outside the union weight \(w_i=Q,P,R_1,0\) according as its actual report count \(a_i\) on \(F\) is \(2,3,1,0\). Take \begin{equation}\label{eq:report-prices}
0\le\alpha\le\tfrac12,\qquad \beta\ge\tfrac12,\qquad
 q=\alpha+2\beta\in[2,3],\qquad
 \alpha+\beta w_i\ge a_i,\qquad J_0=\alpha X+\beta B_2.
\end{equation} The nonunion allowances \(\alpha+\beta w_i\) sum to at most \(J_0-qu\), as there are at most
\((X-u)n^2\) such books. In particular a zero book retains its own \(\alpha\); that allowance
has not paid for another book.

Let \(T,I,L\) denote the densities of books opened at both terminal choices, at actual three
only, and at class four only, respectively. Here \(L\) is a density, not a list of transferred
labels. Write \(V\) for any common upper bound on \(y_3,y_4\). Then \begin{equation}\label{eq:union-report-inventory}
y_3=y_8+T+I,\quad y_4=y_8+T+L,\quad
 u=y_8+T+I+L,\qquad I+(V-y_3)\ge L.
\end{equation} The books of type \(L\) have at most two actual reports, because only the qualifying class
can have any. Each book of type \(I\) has exactly three, all on \textbf{one actual root}: it did
not qualify at four. Thus the reports on \(F\) on the intact books surviving actual three have
total at most \begin{equation}\label{eq:three-report-density}
W_3\le J_0-qu+2L\le J_0-qy_3.
\end{equation} At class four, with the separate choice \(\alpha=0,\beta=3/2\) and the same weight test, the total on the intact books surviving that choice is at most \begin{equation}\label{eq:four-report-density}
W_4\le \tfrac32 B_2-3u+3I=\tfrac32 B_2-3y_4.
\end{equation} These are two comparisons, not a bound on \(u\) by \(V\). Every actual label on a surviving
book before actual three has at most two \(F\) reporters. After either terminal choice, puncture
in the comparison graph one further actual label of each intact book except the triple-positive
ones, choosing its only positive label if there is one. These are cut purchases, not openings.
By \eqref{eq:avoidance-schedule} and the last observation of Section~\ref{sec:the-terminal-choices}, every retained label outside the final raw
graph then has zero common neighbors in that graph except the three labels of each
triple-positive book, with one each. Thus if \(Z\) is the density of those books and \(y\) the
terminal opening density, the surviving nonraw graph has density \(2(x-y)+Z\) and the number of
triangles with two raw edges is \(3Zn^2\). Here the reports and \(Z\) are measured
\textbf{after} the terminal choice, unlike \eqref{eq:three-report-density}--\eqref{eq:four-report-density}.

\subsection{Which reports enter a signed comparison?}\label{sec:which-reports-enter-a-signed-comparison}

At \(j=8\) observe the raw graph immediately \textbf{before} the second batch; at \(j=4\)
observe \(F\) immediately \textbf{before} class four. In either case omit from \(H\) the actual
locks of all books opened through the indicated batch. Thus \(y=y_8\) or \(y=y_4\) counts the
omitted roots, and the surviving graph is \(H\) minus those roots, not the union graph of Section~\ref{sec:the-union-graph}.
The arms added by the current batch have no reports in the observed graph, even on their
alternative names, by Section~\ref{sec:reserving-replacements}. Roots already raw have no reports on themselves. For their nonroots
the bound is one.

For each retained class take two names: the root and any distinct alternative if available,
repeating the root for a singleton. The mixed report sum \(W_2\) is the sum of the two common
degrees divided by \(2n^2\) over these classes. Let \(C_8,C_4\) be the densities of nontrivial
classes surviving the respective batches, \(l\) the density of all nonroots of the currently
surviving classes, and \(c_S\) the density of nontrivial classes with an already raw root at the
current observation. In particular \(C_j\le l\). At eight every currently raw class also
survives at four.

Use the increasing concave price \[
 \rho_i=z^2+\gamma i/N-(z-i/N)_+^2,\qquad
 \Lambda=(\rho_3-\rho_1)/2,
\] with \(N\le n,\ z,\gamma>0\). Thus \(\rho_0=0\) and \(\rho_i\le i\rho_1\). The raw test uses
\(\rho_i\) as an upper cost on an ordinary position with at most \(i\) reports. A transferred
fraction of an unpunctured nonroot at the unshifted tangent \(d=z+s/2\) can instead be priced
per unit at \begin{equation}\label{eq:two-name-prices}
C(i)=d^2-(d-i/N)_+^2.
\end{equation} Indeed the transferred square retains at least \((d-i/N)_+^2\) since the softened common degree is at most \(i/n\). No estimate here assumes \(i/N\le d\).

At four take \begin{equation}\label{eq:four-report-charge}
U_0=\tfrac32B_2-3y,\qquad W=\rho_1U_0,\qquad
 W_2\le r(U_0+1.5l).
\end{equation} The first quantity bounds actual reports by \eqref{eq:four-report-density}, and the second bounds the
ordinary root price. Each change of a name can increase the sum of the two counts by at most
three, since a surviving nonroot has at most three reports. No transfer on these \(l\) positions
is needed. Charging them \(\rho_3\) each leaves \(2\Lambda c_S\) available for the mixed
projection: choose just one alternative of price at most \(\rho_1\) per nontrivial raw class.

\subsection{The exceptional alternative at eight}\label{sec:the-exceptional-alternative-at-eight}

For \(j=8\) call a surviving nonroot exceptional if it has six or seven reports at the
observation. It cannot have more, by the class-eight rule. Its root was not raw, by Section~\ref{sec:reserving-replacements}. Nor can
it belong to a sibling of the just-opened lock. Its book stayed intact, and by the six/three
fallback \textbf{every other member of the class has at most two reports}. Both sibling classes
have none. In particular the exception is unique in the book. It opens at class four because the
raw graph only grows. Thus its book lies in \(T\) or \(L\). Write \(E_T,E_L\) for the respective
exceptional densities and \(E=E_T+E_L\). At this observation all actual labels on books not
opening in the second batch have at most five reports each. On a book in \(T\) only one class
has any, since at \(F\) the qualifying class excludes its siblings.

The following quantities bound the actual report count and ordinary root price, respectively: \begin{equation}\label{eq:eight-report-charges}
\begin{aligned}
 U_0&=J_0+(5-q)V-5y,\\
 q'&=\min(q,\rho_5/\rho_1),\\
 W&=\rho_1 J_0+(\rho_5-q'\rho_1)V-\rho_5 y .
\end{aligned}
\end{equation} For the first, add \(5T+3I+2L\) to \(J_0-qu\) and use \eqref{eq:union-report-inventory}. For the second, the
nonunion price is at most \(\rho_1(J_0-q'u)\). On \(T\) allow \(\rho_5\) per book, reduced to
\(\rho_2\) on \(E_T\), on \(I\) allow \(\rho_3\) (one actual label), and on \(L\) allow
\(\rho_2\). The spare in \(W\) is at least \[
 (\rho_5-\rho_2)E_T+(q'\rho_1-\rho_2)L+
 (\rho_5-\rho_3)I+(\rho_5-q'\rho_1)(V-y_3).
\] All coefficients are nonnegative since \(q'\rho_1\ge\rho_2\). By \eqref{eq:union-report-inventory} this spare is at least \begin{equation}\label{eq:exceptional-name-spare}
\big[\rho_5-\rho_2-(\rho_3-q'\rho_1)_+\big] E .
\end{equation} In particular there is no requirement \(\rho_5\ge3\rho_1\).

\subsection{The two-name charge}\label{sec:the-two-name-charge}

Put \(h=3-2\alpha\in[2,3]\). Count two lists in ordinary report units for now, without averaging. On a nonunion book with \(c\) changed names, their total is at most \[
 2(\alpha+\beta w_i)+hc.
\] Indeed with no change use \eqref{eq:report-prices}. Otherwise the second list has total at most three:
if any class maximum is at least two, both other maxima vanish, and no class reached four. When
\(a_i\ge1\) the sum is therefore at most \(2a_i+2c\); when \(a_i=0\) use \(3\le2\alpha+hc\).
Classes already raw and siblings of current openings likewise need at most \(h\) per changed
name. On books of types \(T,I,L\) the combined bills are at most \(10,6,8\) respectively, except
for at most one extra unit on \(E_L\). In fact a nonexceptional \(L\) costs at most \(2+5\) if
the qualifying class changes name, at most four otherwise. An exception in either \(T\) or \(L\)
costs at most \(2+7\). The sibling classes on those books have no cost; on \(I\) each list costs
at most three. No change-of-name allowance is needed on the lock classes punctured by four.

The total change allowance still required is therefore at most \(h C_4\). Subtracting \(2U_0\) from the remaining upper bill gives at most \[
 (8-2q)L-4I-(10-2q)(V-y_3)+E_L\le(5-2q)_+ E_L
\] by \eqref{eq:union-report-inventory} and \(2\le q\le3\). Thus \begin{equation}\label{eq:pre-correction-charge}
W_2\le r\big[U_0+(3/2-\alpha)C_4+(5-2q)_+ E_L/2\big].
\end{equation} In particular the stronger effective charge below does not follow by simply dropping the last two terms of \eqref{eq:pre-correction-charge}.

\subsection{Paying the extra terms on the same labels}\label{sec:paying-the-extra-terms-on-the-same-labels}

In the combined signed test the mixed cost is \(4eW_2\) with \(e\ge0\), in addition to the
projection cost \(2\Lambda c_S\). Suppose the nonraw pair bound on a directed price multiplied
by \(\lambda\) is valid through common degree \(5/N\), with further loss at most
\(\varepsilon_*/2\) on a name up to \(7/N\). It is used twice in the mixed comparison. Only
\textbf{one} name per exceptional class can incur this extra charge, so allow
\(\varepsilon_*E\). For instance the continuation with slope magnitude at most \(.187\) and
correlation coefficient at most \(1.8^2\) gives
\(\varepsilon_*=(4/N)(.187\lambda\cdot1.8^2-e)_+\) by extending the comparison across length at
most \(2/N\). Here the linear common-degree cost \(e\) is already included. The raw and nonraw
price lemmas supply these hypotheses separately.

Charge each of the \(l\) nonroots at \(\rho_5\) or, for its transferred fraction, at \(C(5)\),
using the transfer only if it is cheaper. Put \(\Delta=(\rho_5-C(5))_+\). The total cost at
these positions, before exceptions or rebates, is \(\rho_5 l-\Delta h_1\) if \(h_1\) denotes the
chosen amount of transfer, \(0\le h_1\le l\). There is no transfer here when \(\Delta=0\). Check
the following two inequalities, omitting terms involving \(C\) if no such transfer is used: \begin{equation}\label{eq:two-name-payment}
\begin{aligned}
 &\rho_5-\rho_2-(\rho_3-q'\rho_1)_+
 \ge\max\{\rho_7-\rho_5,C(7)-C(5)\}\\
 &\hspace{4em}{}+2(e/N)(5-2q)_++\varepsilon_*,\\
 &\min\{\rho_5-\rho_3,\ C(5)-C(3),\
       \rho_5-\rho_1-2\Lambda,\ C(5)-C(1)-2\Lambda\}
 \ge 4(e/N)(3/2-\alpha).
\end{aligned}
\end{equation} The first line spends \eqref{eq:exceptional-name-spare} on the exceptional nonroot itself, paying the larger of
the two increases since its two fractions sum to one. It also pays the extra mixed and angular
costs of the exception in \eqref{eq:pre-correction-charge}. In every nontrivial class surviving at four, choose
one nonroot. It has at most three reports at the earlier observation and at most one if its root
is already raw. The second line therefore pays \(4er(3/2-\alpha)C_4\) while reserving the
\(2\Lambda c_S\) projection. This uses no exceptional label: every exception was in a class
punctured by four.

Consequently, \textbf{in the combined inequality}, the effective mixed cost at eight is just
\(4erU_0\), with ordinary root charge \(W\) from \eqref{eq:eight-report-charges} and nonroot charge
\(\rho_5l-\Delta h_1\). At four use \(4er(U_0+1.5l)\), \(W\) from \eqref{eq:four-report-charge}, and
\(\rho_3l\). At both observations the projection cost is already paid. The raw count bound
\(U_0\) itself was not reduced for the free-cut estimate. Neither price substitution uses a
simultaneous packing on the union, and none buys a saving by adding two different optimum cuts.

\papersection{two-signed-cut-bounds}{Two signed cut bounds on one presentation}{Two signed cut bounds}

The terminal cut of Section~\ref{sec:cuts-after-the-last-opening} deals with the state \textbf{after} an opening.
We now use the state \textbf{before} it as well. A counterexample puts an upper bound on
\emph{each} cut, so two different cuts give two necessary inequalities on the same data. We add
those inequalities, keeping the contribution of each site until the end.

\subsection{The graphs being tested}\label{sec:the-graphs-being-tested}

Use the observations of Section~\ref{sec:the-surviving-labels}, indexed by \(j=8,4\). Let \(S\) be the triangle-free raw graph just
before the indicated batch. Thus at eight this is the state before the second batch, and at four
it is the state just after that batch. Write \(y=y_j\). Puncture the classes of all the actual
locks through this batch, including the locks of the batch itself. These are the openings, not
the additional purchases used for the terminal cut. Write

\begin{itemize}
\item
  \(J\) for \(H\) minus the \(yn^2\) punctured roots;
\item
  \(\mathcal L\) for the set of nonroots in unpunctured classes, with density \(l\);
\item
  \(R'=|E(S)|/n^2\), \(u_i=|N_S(i)|/n\), \(c_{ij}=|N_S(i)\cap N_S(j)|/n\).
\end{itemize}

In particular \(S\subseteq J\subseteq J^*\), with \(J\) of density \(m-y\). There are
\((t+y)n^2\) labels in \(J^*\setminus J\); \((t-l+y)n^2\) of these are outside \(\mathcal L\).
Each unpunctured class has one actual root. All previously raw labels are actual roots and none
of the punctured classes contains one. All these statements are about the original labels, not
about replacements used to prove avoidance.

Use \(\mathbb E_i\) and \(\mathbb E_2\) for uniform averages over sites and ordered pairs of
sites, respectively, \textbf{including the diagonal}. Use \(\sum'\) for sums over unordered
pairs divided by \(n^2\). Write \(s_{ij}\) for the adjacency indicator of \(S\). Then \(\mathbb
E_i u_i=2R'\). Also \(R'\le1/4\): on each edge the endpoint degrees sum to at most \(n\), so
\(\mathbb E_i u_i^2\le R'\) and \((2R')^2\le R'\).

Take lower bounds \(0\le\delta\le r^2\) and \(0\le b\le ar^2\), using the \textbf{flexible}
vacancy count \(a\) of V. For any subset \(T'\) of the extra labels \(J^*\setminus J\), the
signed comparison of Section~\ref{sec:vacancy-pairs} gives \begin{equation}\label{eq:partial-cut-charge}
W(J)+2\,\mathrm{cross}(T')\le I,\qquad I=D+y-2(\delta+b).
\end{equation} Here \(\mathrm{cross}\) is the density of crossing edges, not the signed gain. Indeed with
\emph{all} extras the left side equals \(W(J^*)+t+y\); discarding extras cannot increase it. We
shall sometimes draw a subset with specified inclusion probabilities, independently of any
initial choice of signs. This does not assume that a collection of nonroots can all be realized
as roots.

\subsection{Completing any partial cut}\label{sec:completing-any-partial-cut}

We use Edwards's bound \cite{edwards} in the following form and include a proof. For a simple
unweighted graph with \(e\) edges let \(d_*\) be the greatest number of crossed edges minus
uncut edges, in ordinary counts. Then \begin{equation}\label{eq:partial-cut-score}
e\le 2d_*^2+d_* .
\end{equation} Indeed, insert the vertices in uniformly random order, always choosing the better side
against earlier neighbors. A vertex of degree \(k_i\) has a uniform number of earlier neighbors
from \(0\) to \(k_i\) and gains at least one whenever this number is odd. Thus \(2d_*\ge B\),
where \(a_i=1/(k_i+1)\), \(b_i=1-a_i\) and \(B=\sum b_i\). Expanding and using \(k_i a_i=b_i\)
gives \[
 B^2+B-2e=
 \sum_{i\ne j,\ ij\text{ missing}} b_i b_j
       -\sum_{ij\text{ edge}}(a_i-a_j)^2
\] with the first sum ordered, the second unordered. For a nonzero square put the larger degree
first, \(k_i>k_j\). It costs at most \((k_i-k_j)a_i a_j^2\). There are at least \(k_i-k_j\)
neighbors \(h\ne j\) of \(i\) missing at \(j\). Charge \(a_i a_j^2\) to each of that many
ordered pairs \((j,h)\). A given pair is charged at most \(k_j a_j^2\le b_j b_h\), since
\(k_h,k_j\ge1\) on any charge. This proves \eqref{eq:partial-cut-score}.

Now prescribe signs on any subset of sites \(U\). Put \(\tau'=|T'|/n^2\), \(\rho=m-y+\tau'\) and
\(Q=I-\tau'\). By \eqref{eq:partial-cut-charge} every cut of \(J\cup T'\) has signed gain at most \(Q\). Write
\(G_U\) for the prescribed gain on its induced graph on \(U\), \(w\) for the density of uncut
edges there, and \(w_J\) for the part of \(w\) from \(J\). Write \(g_*\) for the best gain on
its induced graph outside \(U\). These densities all have denominator \(n^2\).

Independently reversing that best cut with probability \(1/2\) gives \(G_U+g_*\le Q\).
Separately the cut between \(U\) and its complement crosses at most \((\rho+Q)/2\). Subtracting
this and \(G_U+2w\) from \(\rho\), the exterior edge density is at least \[
 (\rho-3Q)/2-2w+g_*\ \ge\ (m-y-3I)/2-2w_J+g_*.
\] By \eqref{eq:partial-cut-score} the same density is at most \(2n^2 g_*^2+g_*\). Thus \begin{equation}\label{eq:partial-cut-extension}
g_*\ge\frac{\sqrt{(m-y-3I-4w_J)_+}}{2n}.
\end{equation} The cancellation of the linear term is useful for small orders. The right side does not depend on \(T'\). The completion itself may depend on it.

\subsection{The cut at a raw edge}\label{sec:the-cut-at-a-raw-edge}

Choose an order interval \(N\le n\le n^+\) and put \(\iota=1/n^+\), using \(\iota=0\) if there is no upper endpoint. Fix the following parameters: \[
 0<\mu_r<s<\gamma<1,\quad \gamma\ge1/4,\quad z>0,\quad
 d=z+s/2,\quad T,R_c\ge0,\quad e_0\ge 1-\gamma^{1/4}.
\] The subscript in \(\mu_r\) distinguishes this parameter from the union-cut tangent. The amount \(T\) here is a transfer limit, not the type of a book in Section~\ref{sec:the-surviving-labels}. Put \[
 A_i=A(u_i),\qquad A(u)=\min(1,(\gamma/u)^{1/4}),\quad A(0)=1.
\] Choose \(0<R\le R'\); we verify positivity in the final separation. Select \textbf{all} of
\(\mathcal L\) for \(T'\) and a sample of total expected density \(\theta\le T\) on the other
extras. Of the labels of \(\mathcal L\), designate a total density \(h_1\) for transfer
accounting, \(\theta+h_1\le T\). Fractions of a label are allowed; for example transfer weight
\(a\) on a label in \(\mathcal L\) means it is transferred to weight \(a\) and ordinary to
weight \(1-a\), not that it is included twice. Write \(\tau_{ij}\) for the symmetric transfer
weights, zero on the diagonal and on \(J\).

We use a weighted form of the two-neighborhood cut of Erdős, Faudree, Pach and Spencer
\cite[proof of Theorem~1]{efps}. Choose a uniform edge \(uv\) of \(S\). The lists
\(N_S(u),N_S(v)\) are disjoint. Activate sites independently on the first list with probability
\(A_u^2\) and on the second with probability \(A_v^2\). Prescribe opposite signs to the two
activated lists. Complete this cut as in Section~\ref{sec:completing-any-partial-cut}.

We compute the expected prescribed gain multiplied by \(R'\). Only the \(S\) edges need be kept in the positive between-list term. They contribute \[
 \tfrac12\mathbb E_{u,v,i,j}s_{uv}s_{ui}s_{ij}s_{jv} A_u^2 A_v^2.
\] Here the indices in the expectation are uniform independent sites; the factor \(1/2\) orders
the pivot edge. Sum over the two middle sites of the length-two walks joining opposite positions
\(u,j\). By interchanging \(u,j\), we can first replace \(A_u^2\) by \((A_u^2+A_j^2)/2\).
Cauchy's inequality then gives a lower bound \(\tfrac12\mathbb E_2 g_{ij}^2\), where \[
 c'_{ij}=\mathbb E_k A_k s_{ik}s_{jk},\qquad
 g_{ij}=\tfrac12(A_i+A_j)c'_{ij}.
\] Indeed \(c_{ij}\mathbb E_k A_k^2 s_{ik}s_{jk}\ge(c'_{ij})^2\). Repeated opposite positions, including \(i=j\), must be counted.

For a site \(i\), let \(w_i\) be the density of ordinary edges inside \(N_S(i)\) (all of \(J\)
and the ordinary fraction of \(\mathcal L\)), \(a_i\) the corresponding transferred density. The
negative same-list term is exactly \(-\mathbb E_i A_i^4 u_i(w_i+a_i)\), since the probability of
seeing \(i\) as one end of the chosen edge is \(u_i/(nR')\). Thus \eqref{eq:partial-cut-charge} yields \begin{equation}\label{eq:raw-edge-cut}
R'(I-l-\theta)\ge
 \tfrac12\mathbb E_2 g_{ij}^2-\mathbb E_i A_i^4 u_i(w_i+a_i)+R'\mathbb E g_* .
\end{equation} The random sample outside \(\mathcal L\) used here needs only its marginals.

Use \(U_0\) from \eqref{eq:four-report-charge} or \eqref{eq:eight-report-charges} to bound the actual report density on \(J\).
As \(A_i^4u_i\le\gamma\), the same-list calculation gives \(R'\mathbb E w_J\le\gamma rU_0\). If
\(\iota>0\), use a number \(D_0>0\) satisfying \[
 m-y-3I=m-3D-4y+6(\delta+b)\le (D_0\iota/2)^2 .
\] Set \(\xi=1/D_0\) in this case; set \(\xi=0\) if \(\iota=0\). By \eqref{eq:partial-cut-extension}, \(R'\mathbb E g_*\) is at least \begin{equation}\label{eq:free-gain}
E_{\mathrm{free}}=\xi\{ R[m-3D-4y+6(\delta+b)]-4\gamma rU_0\}.
\end{equation} In fact \(\sqrt{x_+}/(2n)\ge x/D_0\) in the indicated range, and if the coefficient of \(R\) is negative we may simply use zero.

\subsection{Retaining the site remainder}\label{sec:retaining-the-site-remainder}

Set \(H_i=\mathbb E_j s_{ij}u_j\). Since \(N_S(i)\) is independent in \(S\), \(H_i\le R'\): it
counts the edges incident with that list once. Summing the \(c'\) terms over their common middle
site and then bounding the loss of the endpoint factors by \(c_{ij}\) gives \begin{equation}\label{eq:site-moments}
\begin{aligned}
 \mathbb E_2 g_{ij}&\ge\mathbb E_i[A_i u_i^2-(1-A_i)H_i],\\
 \mathbb E_2 \tau_{ij}g_{ij}&\ge\mathbb E_i[2A_i a_i-(1-A_i)H_i].
 \end{aligned}
\end{equation} Apply the tangent \(g^2\ge2zg-z^2\) on unused positions, and its version at \(d=z+s/2\) on
transferred positions. On ordinary positions keep the full square. Here are the costs relative
to the linear part \(z\mathbb E_2g+(s/2)\mathbb E_2\tau g\) in \eqref{eq:raw-edge-cut}.

\begin{itemize}
\item
  An unused position contributes the tangent constant \(-z^2\) per unordered unit. Thus the
  baseline cost outside \(J\) is \(z^2(1/2-m+y)\), with half weight at each loop. Taking all of
  \(\mathcal L\) removes \(z^2l\) from this baseline. For transfer outside \(\mathcal L\) add
  \((d^2-z^2)\theta\).
\item
  An ordinary label with at most \(i\) reports costs at most \(2zg_{ab}-g_{ab}^2+\gamma
  c_{ab}\le \rho_i\) in the notation of Section~\ref{sec:the-surviving-labels}, including its same-list charge. A transferred
  fraction of \(\mathcal L\) retains the residual square \((g_{ab}-d)^2\) and costs at most
  \(C(i)\) from \eqref{eq:two-name-prices}, its same-list charge now being included with \(a_i\) instead. We
  use \(W\) and the effective nonroot prices of Section~\ref{sec:the-surviving-labels}. The exceptional and projection corrections
  will be balanced only after the mixed comparison.
\item
  On the diagonal we have \(\gamma^{1/4}u_i\le g_{ii}\le u_i\). Indeed on an edge of \(S\),
  \(A_i A_j\ge\gamma^{1/4}\): if both degrees exceed \(\gamma\), then \(u_i
  u_j\le1/4\le\gamma\). Keeping the unused diagonal squares thus contributes at least
  \(\iota\mathbb E_i\max(0,\gamma^{1/4}u_i-z,z-u_i)^2/2\). No off-diagonal label has been used
  here.
\end{itemize}

By \eqref{eq:site-moments} and \(a_i\le T\) the remaining linear part, including the negative transferred same-list term, is at least the mean of \[
 z A_i u_i^2-d(1-A_i)R' -[\min(u_i,\gamma)-s A_i]_+ T .
\] Keep the tangent \(z(2\mu_r u_i-\mu_r^2)\) and define the site remainder \begin{equation}\label{eq:site-error-function}
\begin{aligned}
 \mathcal F(u)={}&z(u-\mu_r)^2-(1-A(u))(zu^2+dR_c)\\
 &-T[\min(u,\gamma)-s A(u)]_+
       +\tfrac{\iota}{2}\max(0,\gamma^{1/4}u-z,z-u)^2 .
 \end{aligned}
\end{equation} It can be negative. Replacing \(R'\) by \(R_c\) in the site term costs at most \(e_0d(R'-R_c)_+\). For \[
 Z=4z\mu_r-I,\qquad
 C_{\mathrm{clip}}=e_0d(R-R_c)_+ + (e_0d-Z)_+/4
\] we have \[
 R'(Z+\theta+l)-e_0d(R'-R_c)_+\ge R(Z+\theta+l)-C_{\mathrm{clip}},
\] by \(R\le R'\le1/4\). Define \(i_4=3,i_8=5\) and let \(\Delta\) be zero except when using the
cheaper transfer at eight, in which case \(\Delta=(\rho_5-C(5))_+\). Collecting
\eqref{eq:raw-edge-cut}--\eqref{eq:site-error-function}, the raw contribution, in the joint accounting of Section~\ref{sec:the-surviving-labels}, is \begin{equation}\label{eq:raw-signed-comparison}
\begin{aligned}
 T_1={}&RZ-z\mu_r^2-z^2(1/2-m+y)-W-C_{\mathrm{clip}}+E_{\mathrm{free}}\\
       &+(R-zs-s^2/4)\theta+(R+z^2-\rho_{i_j})l+\Delta h_1
 \end{aligned}
\end{equation} plus \(\mathbb E_i\mathcal F(u_i)\). This is a lower bound on the right side minus the left
of \eqref{eq:raw-edge-cut}, subject to the corrections in Section~\ref{sec:the-surviving-labels}. In particular we will not impose \(T_1\le0\) by
itself.

\subsection{What an unresolved direction costs}\label{sec:what-an-unresolved-direction-costs}

For the second test the site colors have common minority probability \(1/3\), \textbf{not
necessarily independent}. We explain why, over an entire class of options, savings can still be
priced by just two of its labels.

Fix one row. Let \(F_x\) be its fixed sites, \(A_x\) its active centers and \(W_x\) the rest of
its neighbors. Thus \(W_x\) includes both leaves at every active slot, not just the one unused
in the current booking. Remove the active edges of this row from the label forest, keeping the
label vertices. A target \(u\in W_x\) is eligible at \(a\in A_x\) if \(au\in J^*\) and its
remaining component is isolated or centered at \(a\). Group eligible targets at \(a\) by this
remaining component.

Assign to each center two eligible targets in different groups, using each target at most once.
The old slots give one such assignment. Every such assignment gives a legal presentation with
the same number of active slots: it joins different components and respects their centers.
Different centers do not use the same component, as a nontrivial component has one center and an
isolated label can be written from \(A_x\) to \(W_x\) in just one way.

Let \(B_x\) consist of targets omissible individually, that is, unused in at least one assignment. At a center \(a\) put \[
 i(a)=\min(2,\ \text{number of groups at }a\text{ meeting }B_x).
\] Exactly \(i(a)\) of the two old targets of \(a\) belong to \(B_x\). To see this, use the
directed flow network from a source to targets, then to all eligible group nodes, then to their
centers and the sink. Capacities are one except for the last arcs, of capacity two. In the
residual network of the old assignment, the omissible targets are exactly those reachable from
the source. For a used target a simple path to it closes on the reverse source arc and reroutes
the flow to omit it. Conversely, changing to an assignment that omits it gives a circulation in
the residual network; decomposing into cycles gives such a path. An unused target is reached
directly. Every group meeting \(B_x\) is reached: a used target is reached via its own group and
has forward arcs to the rest. A reached used group exposes its old target. A reached unused
group reaches the center and therefore exposes both old targets. These facts give the asserted
count, and \[
 |W_x\setminus B_x|=\sum_{a\in A_x}(2-i(a)).
\]

No \(J^*\) edge within \(W_x\) has an endpoint in \(B_x\). First, an edge between leaves of
different slots, or involving a genuine vacancy, would augment: take the other leaf at each
affected slot, retain the remaining slots and insert that edge. The active choices and the new
edge form a matching, so choose roots to leave them unused, erase the row, and reinstall them
along with the row's fixed slots. Thus only a pair of leaves of one slot could be present. If
either is omissible, make an assignment omitting that leaf, and the same augmentation applies.

Buy all fixed labels and all uncut labels of \(J^*\). At each row buy the minority spokes
outside \(B_x\), and also the majority spokes of centers of type \(2\). The only possible
uncovered mixed edges run from a majority fixed site or a majority center of type \(0\) or \(1\)
to a minority target in \(B_x\). For such a direction \(a\to u\) on a \(J^*\) label:

\begin{itemize}
\item
  At a fixed site \(a\), the label cannot be isolated or centered at \(a\). Otherwise omit \(u\)
  in an assignment and activate the fixed slot \(aa'\) by adding its fixed label to the forest
  and joining it to \(au\). The component of \(au\) would be unaffected by reassignment at the
  other centers. This would increase the number of active slots. Thus the direction goes
  \textbf{toward} the anchor \(u\) of a nontrivial class.
\item
  At an active center, an ineligible direction is likewise toward the anchor \(u\). An eligible
  one requires type \(1\), and its unique group meeting \(B_x\) contains one old target. This
  group is one proper side of the old slot edge in its tree, since no second edge at this row is
  in the same tree. Such a direction goes \textbf{away} from the anchor.
\end{itemize}

Buy a physical label whenever its ordered colors occur in any of the necessary directions, just
once regardless of the number of rows needing it. The result is a cover: pure triangles already
have an uncut edge or a fixed label.

Write \(d_{ij}\) for the probability of either one specified orientation of a crossing of label
\(ij\). Both orientations have equal probability by the equal marginals, and \(0\le
d_{ij}\le1/3\). The spoke purchase has mean \((2/3)p+t/3\) less \(1/3\) per type-one slot in
normalized counts: the center with its \(2-i\) compulsory targets uses \((3-i)/3\) in
expectation, plus \(2/3\) if \(i=2\). Start the clique bill at \(M\). Each direction not needed
on a \(J^*\) edge saves \(d_{ij}\).

An isolated class saves twice its price. For a nontrivial class with \(h\) type-one slots, if
\(h=0\) we save at least one price per label. If \(h=1\) we save \(1/3\) and one price, since
the forward directions occupy only one proper side. If \(h\ge2\) we save at least \(2/3\). In
each case the saving is at least the price of the root plus that of a cheapest distinct
alternative. For \(h=1\) the missing price either belongs to the root or is at least the
cheapest alternative. These deductions use the old presentation. Local rearrangements were only
contradiction tests, not changes to the cut or the observation.

\subsection{Projecting the mixed bill onto sites}\label{sec:projecting-the-mixed-bill-onto-sites}

Suppose every nonraw label has \(d_{ij}\ge1/8\). Each punctured class then saves at least
\(1/4\). In every unpunctured class take the root and the cheapest alternative just described,
repeating an isolated root. Write \(Z_{ij}\) for the multiplicity of each selected label,
extended symmetrically with zero diagonal, and \[
 X_{ij}=d_{ij}-2/9 .
\] Here \(2/9\) is the directed price for independent colors. The expected cover price is at most \[
 M+2p/3+t/3-y/4-4(m-y)/9-\textstyle\sum' Z_{ij} X_{ij}.
\] Comparing with \(2(p+v)+\delta\) gives \begin{equation}\label{eq:projection-comparison}
D\ge 2\delta+2p/3-m/9-2t/3-7y/18+\mathbb E_2 Z_{ij}X_{ij}.
\end{equation}

Take \(\lambda\ge0\) and site functions \(h(u),q(u)\) with \(q\ge0\). Here \(q(u)\) is unrelated
to the constant \(q\) of Section~\ref{sec:the-surviving-labels}. Use constants \(G,e,\ell,k\) with \(e\ge0\), \(k\ge2G\). We require
the following prices, with subscripts indicating evaluation at the corresponding \(u_i\). Recall
\(\Lambda=(\rho_3-\rho_1)/2\). \begin{equation}\label{eq:site-and-pair-prices}
\begin{aligned}
 ij\in S:\quad &\lambda X_{ij}\ge h_i+h_j,\quad
       \lambda X_{ij}\ge2(h_i+h_j)-G-\Lambda,\\
 ij\notin S,\ i\ne j:\quad &\lambda X_{ij}\ge G-q_i-q_j-e c_{ij}
             &&(c_{ij}\le i_j/N),\\
 \text{site:}\quad &
 4[u h(u)-(1-\iota-u)q(u)]+\mathcal F(u)\ge\ell+ku .
\end{aligned}
\end{equation} In the common-degree cutoff \(i_j=3,5\) the index refers to the batch, not the second site.
For an exceptional name at eight allow the additional loss \(\varepsilon_*/2\) in the second
line, as in \eqref{eq:two-name-payment}. Section~\ref{sec:gaussian-cuts} supplies these prices.

Every raw label appears twice except for one copy missing at each of the \(c_S n^2\) nontrivial
raw classes of Section~\ref{sec:the-surviving-labels}. The second raw bound in \eqref{eq:site-and-pair-prices} allows the same two copies of the site
charge there at a debit \(G+\Lambda\). The ordered mass of selected names off \(S\) is
\(4(m-y-R')+2c_S\), so the \(G\) debit cancels. Off \(S\) no multiplicity exceeds two and loops
have none. Therefore \begin{equation}\label{eq:projected-report-gain}
\begin{aligned}
 \lambda\mathbb E_2 Z_{ij} X_{ij}\ \ge{}&
 4\mathbb E_i[u_i h_i-(1-\iota-u_i)q_i]+4G(m-y-R')\\
 &-4e W_2-2\Lambda c_S-\varepsilon_* E ,
\end{aligned}
\end{equation} where \(W_2=\sum' Z_{ij}c_{ij}/2\) and the exceptional term is absent at four. The factor
\(\varepsilon_* E\) is for just one possible exceptional name per exceptional class, counted in
both orders.

Add the right side minus the left of \eqref{eq:projection-comparison}, scaled by \(\lambda\), to the analogous
difference from \eqref{eq:raw-edge-cut}. The site terms give at least \(\ell+2kR'\) by \eqref{eq:site-and-pair-prices}.
Together with \(4G(m-y-R')\) we may lower \(R'\) to \(R\) since \(k\ge2G\). The exact
corrections in Section~\ref{sec:the-surviving-labels}, including \eqref{eq:two-name-payment}, pay both the projection and the exceptional costs.
Thus, putting \(L_4=3/2,L_8=0\), we obtain the \textbf{necessary inequality} \begin{equation}\label{eq:joint-necessary-inequality}
\begin{aligned}
 0&\ge T_1+T_2,\\
 T_2&=\lambda[2p/3-m/9-2t/3-7y/18-D+2\delta]\\
    &\hspace{7mm}+4G(m-y-R)+\ell+2kR-4er(U_0+L_j l).
\end{aligned}
\end{equation} Here \(T_1\) is exactly \eqref{eq:raw-signed-comparison}. In particular the \(-4\gamma rU_0\) in \eqref{eq:free-gain}
still pays the full actual report bound: it has not been reduced by the savings on the selected
names. The remaining task is to supply the site prices and show that \eqref{eq:joint-necessary-inequality} cannot hold.

\papersection{gaussian-cuts}{Gaussian cuts and the site inequalities}{Gaussian cuts}

We verify \eqref{eq:site-and-pair-prices} directly. The file \texttt{site.py} constructs the witnesses and
verifies their inequalities with integers and rational numbers. \texttt{separation\_data.py}
contains the common parameters. Only the norm, site and pair inequalities on the resulting
arrays enter the proof.

\subsection{A random direction}\label{sec:a-random-direction}

For each degree \(u\) we use two nonnegative numbers \(a(u),b(u)\), unrelated to the vacancy
counts. Let \(\sigma\ge0\) with \(n\sigma^2\le1\). Write \(a_i=a(u_i)\), \(b_i=b(u_i)\) and
\(p_i=a_i u_i-\sigma b_i\). Require \begin{equation}\label{eq:vector-norm}
a_i^2 u_i+b_i^2-p_i^2\le1.
\end{equation} Give site \(i\) the following vector, extended to unit length by a private coordinate: \[
 a_i\mathbf1_{N_S(i)}/\sqrt n-\sigma b_i\sqrt n\,\mathbf e_i
                -p_i\mathbf1/\sqrt n .
\] Its original squared length is \(a_i^2 u_i+n\sigma^2 b_i^2-p_i^2\), at most one by
\eqref{eq:vector-norm}. The private coordinates are mutually orthogonal and orthogonal to the displayed
space. For distinct sites the inner product is \begin{equation}\label{eq:vector-correlation}
x_{ij}=-p_i p_j+a_i a_j c_{ij}-\sigma(a_i b_j+a_j b_i)s_{ij}.
\end{equation}

Take one standard Gaussian vector in this space and color a site minority if its projection
falls below the normal quantile \(z_*\) for \(1/3\). Thus the marginal is exactly \(1/3\). Put
\(\eta=z_*^2\). The bivariate case of Plackett's differentiation formula \cite{plackett} gives,
for either specified direction of a crossing, \begin{equation}\label{eq:gaussian-minority-integral}
d_{ij}=2/9+\mathcal P(x_{ij}),\qquad
 \mathcal P(x)=-\int_0^x\frac{\exp(-\eta/(1+t))}{2\pi\sqrt{1-t^2}}\,dt .
\end{equation} Indeed, differentiate the density \[
 \frac{\exp(-(s^2-2t s v+v^2)/(2(1-t^2)))}{2\pi\sqrt{1-t^2}}
\] in \(t\). The result equals its mixed derivative in \(s,v\). Integrating over \(s,v\le z_*\)
gives the integrand of \eqref{eq:gaussian-minority-integral} for the derivative of the joint minority probability.
Differentiation under the integral is justified on compact subintervals of \((-1,1)\) by
Gaussian decay, and continuity gives the endpoints. Subtract this joint probability from \(1/3\)
to obtain \eqref{eq:gaussian-minority-integral}.

\subsection{Bounds on the actual correlations}\label{sec:bounds-on-the-actual-correlations}

The witnesses use \(a\le1.8\), \(\sigma\le.2294\), and \(b\ge.595\) on positive degrees. In the bounded order ranges \(b(0)\le1/2\). From \eqref{eq:vector-norm}, \[
 (1-\sigma^2)b^2+2\sigma uab+a^2 u(1-u)\le1,
 \qquad -.236<-\sigma/\sqrt{1-\sigma^2}\le p_i\le1.8 .
\] In particular a raw correlation, where \(c_{ij}=0\), is at most \(.236\cdot1.8<.646\).

On every \textbf{actual} nonraw pair we have \(|x_{ij}|\le.646\). First suppose \(\sigma>0\) and
both degrees are positive. Represent the two neighborhoods by measurable sets of masses
\(u_i,u_j\) with intersection of mass \(c_{ij}\) in a space of mass one. Their union omits both
sites, so two disjoint additional sets of mass \(\sigma^2\le1/n\) fit outside that union. On
this space use for vector \(i\) the function \(a_i\) times its neighborhood indicator, minus
\(b_i/\sigma\) times its own additional indicator, minus \(p_i\), and likewise for \(j\). After
private completion these are unit vectors with the same inner product \eqref{eq:vector-correlation}, by
\eqref{eq:vector-norm}. On the two additional sets alone the squared distance is at least
\((b_i+b_j)^2/2\) by the two-term square inequality. Thus \(x_{ij}\le1-.595^2\). If
\(p_i+p_j\ge0\), the squared norm of the sum there is at least \(b_i^2+b_j^2\), giving
\(x_{ij}\ge-1+.595^2\). Otherwise the negative part of \(-p_i p_j\) is at most \(.236^2\), also
sufficient. If one site has degree zero the absolute value is at most \(.5\sigma\cdot1.8\).
Finally for \(\sigma=0\) there are no additional sets: the witnesses satisfy \(b\ge.595\) even
at zero and the two centered parts before private completion each have squared norm at most
\(1-.595^2\). Use Cauchy's inequality.

The function \(\mathcal P\) is decreasing and concave. Indeed the derivative of the logarithm of the integrand has the sign of \[
 t^2+(1-\eta)t+\eta>0,\qquad .1855259<\eta<.1855261 .
\] The bounds on \(\eta\) are justified below. The magnitude of the slope at \(.646\) is less
than \(.187\); for example bound the exponential above by \(1-v+v^2/2\) at \(v=.1855259/1.646\)
and use \(\pi>3.1415926\). For purposes of a \textbf{lower} test, use the following concave
function on the whole real line: keep \eqref{eq:gaussian-minority-integral} on \([-.86,.646]\), extend constantly to the
left, and continue with slope \(-.187\) to the right. Concavity follows by comparing one-sided
derivatives. The left continuation only lowers physical prices, and no physical argument exceeds
the right endpoint. This convention allows the certificate to test hypothetical coefficient
pairs that do not come from any graph or even from unit vectors.

The lower evaluation at \(.646\) verifies \(2/9+\mathcal P(.646)\ge1/8\). This gives the
puncture price in Section~\ref{sec:projecting-the-mixed-bill-onto-sites}. If the common degree of an exceptional nonraw name grows from \(5/N\) to
at most \(7/N\), the argument increases by at most \(1.8^2\) times the increase of common
degree. Since the continued function has slope magnitude at most \(.187\) and \eqref{eq:site-and-pair-prices}
already subtracts \(e\) per unit common degree, the additional per-copy loss is at most \[
 \varepsilon_*/2=\frac{2}{N}(.187\lambda\,1.8^2-e)_+.
\] This is the one-copy term required by \eqref{eq:two-name-payment}.

\subsection{Directed bounds for the Gaussian integral}\label{sec:directed-bounds-for-the-gaussian-integral}

All decimal numbers in the proof and companion denote rationals. For clarity we detail the only
transcendental evaluation. The alternating arctangent series through indices 11 and 12 in
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) gives \(3.1415926<\pi<3.1415927\) (the identity follows
by the tangent addition formula). At \(x=\eta\) we have \[
 36x\left(\int_0^1 e^{-xv^2/2}\,dv\right)^2=2\pi ,
\] because the normal mass between zero and \(|z_*|\) is \(1/6\). The left side increases, as is
also seen by substituting \(\sqrt x\,v\) in the integral. Truncation of the exponential series
at degree eight for the upper bound at \(.1855259\) and at degree nine for the lower bound at
\(.1855261\) proves the interval in Section~\ref{sec:bounds-on-the-actual-correlations}.

The function named \texttt{px} uses step \(1/H=10^{-5}\), scale \(T_Q=10^{14}\). On the negative
side \(\mathcal P\) is a positive integral and we use lower rectangles at the more negative
endpoints. On the positive side it is the negative of an integral and we use upper rectangles at
the more positive endpoints. Use respectively the upper and lower endpoints of the bounds for
\(\eta,\pi\). The integer square root of \((H^2-k^2)T_Q^2\) rounds the square-root denominator
down; add one when an upper denominator is required. For the exponential, \(0\le
X/Y=\eta_{\mathrm{end}}/(1+k/H)<1.33\). The alternating Taylor truncations at degrees 21 and 20
give lower and upper bounds respectively. Evaluate by nested multiplication, starting at
\(T_Q\), replacing \(v\) by \(T_Q-\lfloor Xv/(mY)\rfloor\) for descending \(m\). The sum of all
propagated rounding errors is at most \(\sum_{j\ge0}1.33^j/j!<10\) units: every step introduces
less than one and subsequent multipliers have product at most \(1.33^j/j!\). Subtract or add ten
as appropriate. The final division rounds outward too. The accumulated table is a lower price in
units \(1/(H T_Q)\). Round an argument \textbf{up} to its grid point since the price decreases;
on the right continuation round the extra loss up. This accounts for every nonrational function
in the pair checks.

\subsection{From knots to whole rectangles}\label{sec:from-knots-to-whole-rectangles}

For finite \(n^+\) the possible degrees lie in \(\{0\}\cup[\iota,1-\iota]\). Use a separate knot
at zero and all points \(i/L\) in this interval, taking \(L=190,184\) for \(N=16,20\)
respectively; otherwise use the least multiple of \(n^+\) at least 180. When \(\iota=0\) use
\textbf{one} grid on \([0,1]\) with \(L=200\). The construction in
Section~\ref{sec:construction-of-the-knot-witnesses} (routine \texttt{knots}) gives rational \(a,b\) with
denominator \(10^8\); interpolate them linearly, never across the gap at an isolated zero. We
need no optimality property of this choice.

Here is the polynomial check used throughout. Write a polynomial in the Bernstein basis \(\binom
di t^i(1-t)^{d-i}\) on \(0\le t\le1\). The basis functions are nonnegative and sum to one. For
factors of degrees \(d,e\) with coefficients \(A_i,B_j\), the coefficient at \(k\) in the
product is \[
 \sum_{i+j=k}A_i B_j\binom di\binom ej\big/\binom{d+e}k .
\] Multiplication by the constant one raises the degree without changing the polynomial. Thus
the check that every coefficient of \(a^2u+b^2-(au-\sigma b)^2\) at degree four is at most one
proves \eqref{eq:vector-norm}. The isolated zero, if present, is immediate. The linear endpoint checks
give the remaining bounds on \(a,b,\sigma\) used above.

On each interval elevate \(a,b\) to degree two and form the degree-two coefficients of
\(p=au-\sigma b\) exactly. For an interval with endpoints denoted by subscripts 0 and 1, the
middle coefficients are \((a_0+a_1)/2,(b_0+b_1)/2\) and \[
 (a_0 u_1+a_1 u_0-\sigma(b_0+b_1))/2.
\] For each pair of intervals, including degenerate isolated types, \eqref{eq:vector-correlation} is of degree
at most two in each variable separately. Its tensor-product coefficients are obtained by
substituting the two triples of coefficients. Test the raw case \(s_{ij}=1,c_{ij}=0\) and the
two nonraw cases \(s_{ij}=0,c_{ij}\in\{0,i_j/N\}\), with \(i_4=3\) and \(i_8=5\) according to
the observation. Concavity gives at least the same convex combination of the tested lower
prices, first on the degree rectangle and then between the two common-degree endpoints. This is
why it is valid to round the \textbf{values at coefficients} down. We do not assert that the
rounded lookup function itself is concave.

The site functions \(h,q\) are also given by linear interpolation, with final constant shifts.
In units \(10^{-12}\) the routine \texttt{run} first constructs proposed knot arrays by
iterating upper and lower bounds and taking integer midpoints. Convergence is not assumed. With
the rounded lower evaluation of \(\mathcal P\) understood, the two raw conditions in
\eqref{eq:site-and-pair-prices} are one upper bound on \(h_i+h_j\): \[
 \min\{\lambda\mathcal P,\ (\lambda\mathcal P+G+\Lambda)/2\}.
\] The nonraw conditions are lower bounds on \(q_i+q_j\) by \(G-ec-\lambda\mathcal P\). The
function \texttt{price} rounds the former down and the latter up. Its common denominator
includes the factors \(10^9\) and both reduced denominators, so the four integer conversions are
exact before the final directed divisions. The final loop tests every unordered pair of elevated
coefficients, not just pairs of knots. At a middle coefficient it rounds the proposed \(h\) down
and \(q\) up, costing at most two units per pair when restored. The permitted excess of either
test before restoration is \(399998\) units. Subtract \(.0000002\) from \(h\) and add
\(.0000002\) to \(q\) everywhere. This repairs \(400000\) units per pair. The actual largest
excesses on the 64 parameter rows are \(204934\) and \(157599\) respectively. Nonnegativity of
\(q\), \(\lambda>0\), \(e\ge0\) and \(k\ge2G\) are checked as well.

\subsection{The site interpolation}\label{sec:the-site-interpolation}

At a knot the lower site test is made before those two shifts with \(\ell_0-.000090\) in place
of \(\ell\), allowing a deficit \(10^{-9}\). The fourth roots in \eqref{eq:site-error-function} are rounded down
to multiples of \(10^{-8}\) by two integer square roots after scaling. This lowers, not raises,
the tested expression: it decreases the diagonal term and the terms increasing in \(A(u)\).

For the linear interpolants the difference between the chord of \(4[u h-(1-\iota-u)q]\) and the value at fractional position \(t\) of one interval is \[
 4t(1-t)\,\frac{(h+q)_1-(h+q)_0}{L}.
\] The positive increment check therefore bounds the loss by \(.000025\). For \(\mathcal F\) an
upper second derivative suffices. Apart from the diagonal term, it is \(2z\) below \(\gamma\)
where smooth, with a downward derivative jump at \(s\). Above \(\gamma\) it equals \[
 A(u)\left[\frac{21z}{16}+\frac{5(dR_c+Ts)}{16u^2}\right].
\] The derivative jump at \(\gamma\) is \(T-(z\gamma^2+dR_c+Ts)/(4\gamma)\le0\) by the parameter
check. The diagonal term has continuous derivative and adds at most \(\iota\) to the upper
bound. The script verifies the resulting bound \(.70\). Subtracting \(.70u^2/2\) gives a concave
function on each interval, so the chord loss is at most \(.70/(8L^2)<.000003\). The two final
shifts cost at most \(.0000008\) in the site inequality. All losses including the knot tolerance
fit inside \(.000035\).

Consequently \eqref{eq:site-and-pair-prices} holds on the full degree domain with \begin{equation}\label{eq:certified-site-intercept}
\ell=\ell_0-.000125.
\end{equation} This certificate uses no sampling of graphs, and no assumption that checking a nonlinear inequality only at the mesh points would suffice.

\papersection{the-final-separation}{Excluding a counterexample}{The final separation}

We now rule out a counterexample. All continuous variables below are relaxations of quantities
on the \textbf{single} presentation of Section~\ref{sec:the-mixed-packing}. We specify the full domain and the function tested on
it. We treat the intervals separately.

\subsection{Order intervals and initial data}\label{sec:order-intervals-and-initial-data}

The table gives \((A_N,B_N)\) used from the pressure result \eqref{eq:pressure-output}. It also gives the
internal breakpoints of the \(m\) interval \([0,1/2]\) and a threshold \(c\) for the choice of
observation. A dash means that we use integrality instead of a positive threshold.

\begin{center}\small
\begin{tabular}{@{}rrrrlr@{}}
\toprule
\(N\) & \(n^+\) & \(A_N\) & \(B_N\) & internal breakpoints & \(c\) \\
\midrule
16 & 19 & .04040 & .485 & .290, .320, .350 & -- \\
20 & 23 & .04650 & .470 & .310, .335, .355 & -- \\
24 & 27 & .05045 & .455 & .320, .343, .360 & -- \\
28 & 31 & .05400 & .445 & .320, .343, .360 & -- \\
32 & 35 & .05630 & .432 & .338 & .005 \\
36 & 39 & .05811 & .426 & .338 & .005 \\
40 & 47 & .05927 & .427 & .338 & .007 \\
48 & 63 & .06165 & .413 & .338 & .007 \\
64 & 89 & .06250 & .410 & .338 & .007 \\
90 & 149 & .06500 & .410 & .338 & .008 \\
150 & 249 & .06500 & .410 & .338 & .008 \\
250 & \(\infty\) & .06500 & .410 & .338 & .008 \\
\bottomrule
\end{tabular}
\end{center}

In the last two lines we weaken the bound with lower endpoint 90 by using \(1/N\) in place of
\(1/90\). At \(N=48\) we weaken \(.223\) in \eqref{eq:pressure-statement} to \(.220\) as used in \eqref{eq:relaxed-pure-density}.
Closed intervals may overlap at a density breakpoint. Put \begin{equation}\label{eq:relaxed-pure-density}
\begin{aligned}
 \iota&=1/n^+,\qquad \iota\le r\le1/N,\quad M=(1-r)/2,\quad p=M-m,\\
 v&=(m-D)/4,\qquad
 g=A_N+.220(1/N-r)+B_N(m-1/4+r/4-v)-v,\\
 X&=v-g_+ .
 \end{aligned}
\end{equation} By \eqref{eq:pressure-output}, \(v-x>g\), so \(x\le X\). In fact \(x>0\). Otherwise \(H\) would be
triangle-free and \(m\le1/4\), whence \eqref{eq:normalized-counterexample} gives \(v<r/4\). Then \(2v<1/32\)
contradicts \eqref{eq:pressure-output}. For bounded intervals let \[
 \delta=2r/N-1/N^2,\qquad \sigma_2=(1/N+\iota)r-\iota/N .
\] These are a tangent and a secant: \(0\le\delta\le r^2\le\sigma_2\). For the unbounded interval take \(\iota=\delta=0\) and \(\sigma_2=r/N\). In all intervals impose \begin{equation}\label{eq:relaxed-packing-domain}
3m+D\ge2M+2\delta,\qquad d_0=p+2\delta-D.
\end{equation} The second expression here defines a useful abbreviation; it need not be nonnegative.

\subsection{Two independent inventories}\label{sec:two-independent-inventories}

Recall that \(a'\) counts distinct vacancy pairs when all actually booked mixed labels are
fixed, and \(a\) counts them with the active forest left in place. In each application of Section~\ref{sec:vacancy-pairs} the
fixed owners are optimized \textbf{only for that test}. Neither optimization changes the leave
it is being used to bound.

\textbf{The rigid inventory.} Choose a number \(b'\le a'r^2\). Then by \eqref{eq:vacancy-rigid-discount}, using a random balanced cut and separately a maximum cut, \begin{equation}\label{eq:rigid-cut-cap}
D\ge2(\delta+b')+\iota m,\qquad
 \operatorname{MaxCut}(H)/n^2\le K=(m+D)/2-\delta-b'.
\end{equation} The first inequality is imposed as a constraint. At \(N=250\) use \(b'=0\). Otherwise put \[
 h=\begin{cases}
 10 & N=16,\ m\le .320\text{ in the first two pieces},\\
 9 & N=16\text{ in the last two pieces},\\
 10 & N=20,24,\\
 \lfloor .42N\rfloor & N\ge28.
 \end{cases}
\] There are two cases. For \(a'\le h\) use \(b'=2d_0/(h-3)\), except for the improvement below.
This is valid by \eqref{eq:vacancy-rigid-discount}, since \(d_0\le a'(a'-3)r^2/2\). A negative \(b'\) is harmless.
For \(a'\ge h+1\) use \(b'=(h+1)\delta\), weakened to \(h\delta\) at \(N=20\).

In the first two pieces at \(N=16\) and \(a'\le10\), use \(b'=d_0/2.8\). Through \(a'=8\) the
original inequality already implies this. At \(a'=9,10\) the non-tree deductions in
\eqref{eq:vacancy-cycle-cover} are respectively 21 and 28, sufficient in counts. In the tree case let \(B\) be
the \(a'+1\) sites of its nonisolated support. With the fixed labels of this rigid comparison we
have from \eqref{eq:vacancy-degree-bound} \[
 d_0 n^2\le \binom{a'+1}{2}-a'-d_B/2,\qquad
 d_B\ge\binom n2-.320 n^2-\binom{n-a'-1}2+a'.
\] In particular the \(d_B/2\) credit includes the case of exactly one occupied site of \(B\)
and one vacancy outside it: the occupied site belongs to a two-site slot, so another occupied
site is outside. With the tied sign positive the three signs give \(\mathbb E|1+S_2|=3/2\), with
\(S_2\) the sum of two independent fair signs. Further independent sites do not decrease this.
Subtracting the one vacancy leaves \(1/2\). The displayed lower bound on \(d_B\) is concave in
\(n\); its minima on \([16,19]\) are respectively \(28.48,37.48\), at least \(a'(a'-6.6)\). This
proves the claimed divisor.

\textbf{The flexible inventory.} Partition the possible integers \(a\) into the ranges below, and write \(i\) for the lower endpoint of the chosen range. Use \(b=i\delta\) and \[
 W'=D-t-2\delta-\iota(m+t),\qquad \chi=d_0-t.
\] Equation \eqref{eq:vacancy-tied-cover} with balanced signs implies \(W'\ge2ar^2\). Thus impose \begin{equation}\label{eq:flexible-slot-cap}
0\le t\le\frac{D-2(1+i)\delta-\iota m}{1+\iota}.
\end{equation} We list every further restriction on \(t\) in the different ranges. The letter
\(V_{\mathrm{vac}}\) below is the maximum number of genuine vacancies in a row, denoted \(V\) in
Section~\ref{sec:vacancy-pairs}. In transferring \eqref{eq:vacancy-cycle-cover}, \eqref{eq:vacancy-flexible-bounds} or \eqref{eq:single-vacancy-bound} to
these restrictions, note that \[
 \chi n^2\le f-T_{\mathrm{act}}-\omega
\] where \(T_{\mathrm{act}}=tn^2\) and \(f=(p-t)n^2\) are counts. In particular \(\omega\ge f-.75T_{\mathrm{act}}-B\) gives \(\chi+.25t\le B r^2\).

\begin{itemize}
\item
  \textbf{\(N=16\).} Use the singletons \(0,1,\ldots,11\) and the range \(12\) or more. For \(i=0,1,2,3\) impose, respectively, \begin{equation}\label{eq:flexible-vacancy-regimes}
\begin{array}{rl}
  0:&\chi+.27p\le0,\\
  1:&\chi+.25t+.085(p-t)+.59\delta\le0,\\
  2:&\chi+.25t+\delta\le0,\\
  3:&\chi+.23t\le0 .
  \end{array}
\end{equation} These are \eqref{eq:vacancy-flexible-bounds}, \eqref{eq:single-vacancy-bound}, \eqref{eq:vacancy-flexible-bounds} with no vacancy triple, and
  \eqref{eq:vacancy-flexible-bounds} including the possible triple. In particular the one-pair comparison uses
  maximality of the active slot count in the original flexible presentation; we did not apply
  \eqref{eq:single-vacancy-bound} to the rigid inventory. For \(4\le i\le11\) use one of the following
  alternatives: \[
   \chi+.25t\le i(i-3)\sigma_2/2
   \quad\text{or}\quad
   \chi\le(i-2)(i-3)\sigma_2/2.
  \] The first applies if \(V_{\mathrm{vac}}\le2\), by \eqref{eq:vacancy-flexible-bounds}; otherwise a vacancy triple
  gives a cycle, so use \eqref{eq:vacancy-cycle-cover} in the non-tree case. For \(i=12\) use no extra condition.
\item
  \textbf{\(N=20,24\).} The ranges have lower endpoints \(0,1,4,6,8,10,12\); the last is
  unbounded. At zero impose \(\chi+.23p\le0\), and for \(1\le a\le3\) impose \(\chi+.23t\le0\),
  by \eqref{eq:vacancy-flexible-bounds}. At \(N=24\) the latter first needs \(T_{\mathrm{act}}\le85\). For this one
  range the replay first uses just \(\chi\le0\) from \eqref{eq:vacancy-cycle-cover}, and checks \(27^2 t\le85\)
  throughout the enlarged domain by the vertex procedure below. This uses no site price or
  transfer estimate. At \(i=12\) no extra condition is used.

  For \(i=4,6,8,10\) we know \(a=i\) or \(i+1\). Take the first line below if \(V_{\mathrm{vac}}\le2\), the second otherwise. Use \textbf{both} inequalities on the chosen line. \begin{equation}\label{eq:tree-vacancy-regimes}
\begin{array}{rll}
   &\chi+.25t\le(i+1)(i-2)\sigma_2/2,
   &\chi+.25t\le(i-1)W'/2-i(i+1)\delta/2,\\
   &\chi\le(i-1)(i-2)\sigma_2/2,
   &\chi\le(i-2)W'/2-[i(i+1)/2-3]\delta .
  \end{array}
\end{equation} For the left column maximize the deduction at \(a=i+1\). For the right column the two
  deductions \(a(a-3)/2\) and \((a-2)(a-3)/2\) equal respectively \((i-1)a-i(i+1)/2\) and
  \((i-2)a-i(i+1)/2+3\) at both endpoints of this two-integer range. Apply \(2ar^2\le W'\) to
  each positive term and \(r^2\ge\delta\) to each negative one. In particular the right column
  gives an \textbf{upper} bound for \(t\), since \((i-1)(1+\iota)/2>.75\) and
  \((i-2)(1+\iota)/2>1\).
\item
  \textbf{\(N=28\).} Use singletons through 12 and the range 13 or more. At zero impose \(\chi+.20p\le0\): the same row estimate as for \eqref{eq:vacancy-flexible-bounds} gives \[
   (2k+1)\binom{2k}k-4^k>.20k\,4^k\qquad(1\le k\le15).
  \] This last check is a fifteen-term integer comparison (multiply by five). At \(1\le i\le12\)
  impose \(\chi\le i(i-3)\delta/2\) for \(i\le3\) and \(\chi\le i(i-3)\sigma_2/2\) otherwise, by
  \eqref{eq:vacancy-cycle-cover}. Use no extra bound at \(i=13\).
\item
  \textbf{\(32\le N\le150\).} Use lower endpoints \(0,4,7,10,13\), with no upper limit on the
  last range. At \(i=0\) use \(\chi\le0\), and at \(i=4,7,10\) use
  \(\chi\le(i+2)(i-1)\sigma_2/2\), all by \eqref{eq:vacancy-cycle-cover}. No extra condition is used at 13.
\item
  \textbf{\(N=250\).} One range starting at zero, no extra condition. Here \(b=b'=\delta=0\).
\end{itemize}

All these cases keep \eqref{eq:flexible-slot-cap}. The choice for the rigid inventory is always separate. We never charge \(a+a'\) to a single cut.

\subsection{The union and the two individual histories}\label{sec:the-union-and-the-two-individual-histories}

All subsequent quantities refer only to the presentation of Section~\ref{sec:the-mixed-packing}.

Use the actual twelve/class sixteen batch, then the actual six/class eight batch including the
six/three fallback, then the two terminal branches of Section~\ref{sec:the-terminal-choices}. Denote the cumulative densities opened
through the second batch, through actual three, and through class four by \(y_8,y_3,y_4\),
respectively. The common prefix is essential. Apply \eqref{eq:union-cut-comparison} to the union, with \[
 B_2=K/1.84+.115-m+3X.
\] For the comparison in Section~\ref{sec:the-surviving-labels}, use the coefficients below in \eqref{eq:report-prices}, with \(q=\alpha+2\beta\) and \(J_0=\alpha X+\beta B_2\).

\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
\(N\) & \(\alpha\) & \(\beta\) & weight \(R_1\) used \\
\midrule
16 & 0 & 1.374 & .729 \\
20 & .140 & 1.220 & \(.8-.86/(.46N)\) \\
24 & .166 & 1.155 & \(.8-.86/(.46N)\) \\
28 through 48 & .200 & 1.112 & \(.8-.86/(.46N)\) \\
64 and above & .360 & .950 & \(.8-.86/(.46N)\) \\
\bottomrule
\end{tabular}
\end{center}

The smaller weight at some entries is allowed by nonnegativity. The replay verifies
\(\alpha+\beta w_i\ge a_i\) for the three positive weights of \eqref{eq:report-prices}, and separately
\(1.5w_i\ge a_i\). At sixteen one needs the asymmetric motion in Section~\ref{sec:the-union-graph}; for example
\(1.374\cdot.729>1\).

We need an upper bound on \(y_3\) and \(y_4\) separately, not on their union. Each of those
histories meets the two conditions of Section~\ref{sec:the-estimate-and-its-hypotheses} by Sections~\ref{sec:reserving-replacements}--\ref{sec:the-terminal-choices}. Use \eqref{eq:terminal-cut-bounds} with the cap
\eqref{eq:rigid-cut-cap}, and set \[
 w=.89,\quad
 (\epsilon,\kappa)=
 \begin{cases}
 (0,.71\sigma_2)&N=16,\\
 (1.6/N,0)&N\ge20.
 \end{cases}
\] For \(y'=y_3\) or \(y_4\), we obtain \begin{equation}\label{eq:union-and-terminal-caps}
\begin{aligned}
 K&\ge w(2m-4x+2y')-w^2/4-\epsilon(x-y')-\kappa,\\
 y'&\le V_*:=\frac{(4w+\epsilon)X+K-2wm+w^2/4+\kappa}{2w+\epsilon}.
 \end{aligned}
\end{equation} Here \(x-y'\ge0\) and \(x\le X\). The code writes the numerator equivalently as \[
 (w+\epsilon)X+2.67X+.055^2-.78(m-1/4)-2v-\delta-b'+\kappa .
\] For the counts in Section~\ref{sec:the-surviving-labels}, take \(V=V_*\). There is no restriction that \(y_8+T+I+L\) in \eqref{eq:union-report-inventory} be at most \(V_*\).

The branch choice and all the remaining bounds on \(y,l,R\) are as follows.

\begin{itemize}
\item
  If the table has no positive \(c\), use \(j=4\) when \(y_8>0\) and \(j=8\) otherwise. In the
  first case \(y_8\ge r^2\ge\delta\) by integrality; put \(c_*=\delta\). In the second case
  \(y_8=0\).
\item
  If \(c>0\), use \(j=4\) when \(y_8\ge c\) and \(j=8\) when \(y_8\le c\), with \(c_*=c\). Either is valid at equality.
\end{itemize}

In these alternatives impose \begin{equation}\label{eq:observation-density-bounds}
\begin{array}{lll}
 j=4:\quad y=y_4,& c_*\le y\le V_*, &R=m-3X+2c_*,\\
 j=8:\quad y=y_8,& 0\le y\le\min(c,V_*), &R=m-3X.
\end{array}
\end{equation} In the last line read a dash as \(c=0\). Always take \(0\le l\le t\), except that \(l=t\)
when \(j=8\) with no positive \(c\): no class has been punctured in that case. The bound
\(y_8\le V_*\) follows from \(y_8\le y_4\). For \eqref{eq:raw-edge-cut} the raw density at four is
\(m-3x+2y_8\), and at eight it is at least \(m-3x\) because the first batch only adds arms. This
proves \(R\le R'\) in \eqref{eq:observation-density-bounds}.

\subsection{Prices and transfers}\label{sec:prices-and-transfers}

For each row of the order table Section~\ref{sec:parameters-for-the-signed-comparisons} gives the supplementary
parameters. Equivalently, the file \texttt{separation\_data.py} gives, in order, the upper
endpoint (zero for infinity), \(10^4\sigma\), \(1000c\) (zero for a dash), the density endpoints
including \(0,1/2\) in thousandths, and three arrays. Each array lists the \(j=4\) pieces in
increasing order of \(m\), then the \(j=8\) pieces in the same order. The arrays have the
following meanings:

\begin{enumerate}
\item
  \(z,\mu_r,s,\gamma,R_c,T\) in thousandths and \(e_0\) in hundred-thousandths;
\item
  \(G,e,\ell_0,k,\lambda\) in billionths with a final unused zero column; take \(\ell\) as in \eqref{eq:certified-site-intercept};
\item
  \(D_0\) in whole units for \eqref{eq:free-gain}, the zero entries denoting the unbounded case \(\xi=0\).
\end{enumerate}

Use the exact formulas of \eqref{eq:two-name-prices}--\eqref{eq:eight-report-charges}, with \((\alpha,\beta)\) from Section~\ref{sec:the-union-and-the-two-individual-histories}. More explicitly, \begin{equation}\label{eq:raw-report-certificate}
\begin{array}{lll}
 j=4:& U_0=1.5B_2-3y,& W=\rho_1 U_0,\\
 j=8:& U_0=J_0+(5-q)V_*-5y,&
 W=\rho_1J_0+(\rho_5-q\rho_1)_+ V_*-\rho_5y.
\end{array}
\end{equation} In the last entry \(\rho_5-q'\rho_1=(\rho_5-q\rho_1)_+\); this change of coefficient applies
only to \(W\). We retain the positive parts in both \(\rho_i\) and \(C(i)\) even when \(i/N>z\)
or \(i/N>d\). At eight the replay checks both lines of \eqref{eq:two-name-payment}, including the possible
transferred price, with \(2\Lambda=\rho_3-\rho_1\) and \(\varepsilon_*\) from Section~\ref{sec:bounds-on-the-actual-correlations}. Two of the
terms in the minimum there are identical. At four the reserve is exactly \(\rho_3-\rho_1\) on
the indicated nonroot. No additional credit is used.

In \eqref{eq:raw-signed-comparison} put \[
 \theta=\min(T,t-l+y).
\] This is available on extras outside \(\mathcal L\). Use \(\Delta=0,h_1=0\) except for \(j=8\)
with \(N\le28\). In that case \(y=0,\ l=t,\ \theta=0\), so we may take
\(\Delta=(\rho_5-C(5))_+\) and, if positive, designate \(h_1=\min(T,t)\) on \(\mathcal L\),
otherwise zero. Thus the term in the code \(\Delta\min(T,t+y)\) is always \(\Delta h_1\). It
spends no label twice. The coefficient \(R-zs-s^2/4\) of \(\theta\) will be checked nonnegative
wherever \(\theta\) is not identically zero.

For clarity, \eqref{eq:rigid-cut-cap} uses \(b'\) for the union and individual-history comparisons.
Equations \eqref{eq:partial-cut-charge}, \eqref{eq:free-gain} and \eqref{eq:raw-signed-comparison} use \(b\) instead. The bracket
multiplied by \(\lambda\) in \eqref{eq:joint-necessary-inequality} includes \(2\delta\) and neither discount. All of
them are tests on the same graph. Even when each is valid for every cut, a saving on one graph
cannot simply be added to the saving on the other.

\subsection{Why the finite check covers the real domain}\label{sec:why-the-finite-check-covers-the-real-domain}

We give the reduction explicitly since a test of vertex values alone would be insufficient for the products in \eqref{eq:joint-necessary-inequality}.

Fix the order row, density piece, choice of \(j\), sign of \(g\) in \eqref{eq:relaxed-pure-density}, rigid branch,
flexible range and the alternative for that range if needed. For fixed \(m,D,y,r\), the variable
\(t\) is between the greater of its lower bounds and the lesser of its upper bounds. There are
at most four endpoint expressions: zero, one additional lower bound, the upper bound in
\eqref{eq:flexible-slot-cap}, and the upper bound from the right column of \eqref{eq:tree-vacancy-regimes} when present. If the
additional lower bound is absent use zero again. Eliminate \(l\) by taking the endpoints \(0,t\)
or just \(t\) when prescribed. These substitutions include every vertex of the feasible polygon
in \((t,l)\); using extra feasible substitutions does no harm.

Here is a precise description of the outer vertex test, common to all substitutions. For each
expression for \(t\) and \(l\) just given, keep its feasibility inequalities. Also keep the
intervals for \(m,r\), the chosen weak sign of \(g\), the first inequality of \eqref{eq:relaxed-packing-domain}, the
first inequality of \eqref{eq:rigid-cut-cap} and the bounds on \(y\) in \eqref{eq:observation-density-bounds}. These are all affine
in \(m,D,y,r\). The resulting polyhedron is bounded. Indeed \eqref{eq:flexible-slot-cap} bounds \(D\) below
since \(t\ge0\). For an upper bound, \(V_*\ge0\) and \(X\le v\) bound its numerator above by \[
 (1.56+\epsilon)v-\delta-b'-.78(m-1/4)+.055^2+\kappa .
\] As \(D\) tends to infinity the coefficient of \(D\) in this upper bound is at most \(-1.56/4+1/2.8<0\) in every branch. Now \(y\) is bounded as well.

The routine \texttt{vertices} in \texttt{polar.py} evaluates the affine rows at zero and at the
four unit vectors to recover their coefficients. It clears denominators by positive factors and
considers every four linearly independent tight rows. Cramer's rule, followed by a check of all
inequalities, gives precisely the vertices; zeros and duplicates of input rows can be discarded.
The reuse of three-row minors in the code does not omit any invertible basis. The assertion
follows also for a lower-dimensional polyhedron: otherwise a direction annihilating every tight
row would permit a small move in both directions, contradicting extremality. We use the
elementary fact that a bounded polyhedron is the convex hull of its vertices. For example, from
a point that is not a vertex, move in such a direction to the two endpoints of its maximal
segment. The ranks of the tight systems increase, so recursively taking convex combinations ends
at vertices.

At these outer vertices the code checks \[
\begin{gathered}
 m\ge D,\quad R>0,\quad U_0,W\ge0,\\
 m-3D-4y+6(\delta+b)\le (D_0\iota/2)^2\quad(\iota>0),
 \qquad R-zs-s^2/4\ge0
\end{gathered}
\] with the last check unnecessary if \(j=8\) and the table has a dash. They are affine checks,
so they hold everywhere under the substitution, and then throughout the inner polygons as well.
In particular \(R>0\) was not assumed when producing these vertices. The
\(T_{\mathrm{act}}\le85\) preliminary check of Section~\ref{sec:two-independent-inventories} works by the same affine method, first
replacing the extra lower bound for \(t\) at \(N=24,i=1\) by \(d_0\) and checking \(27^2t\le85\)
at every feasible vertex.

Write \(\mathcal B=T_1+T_2\) and recall that failure requires \(\mathcal B\le0\). For fixed
outer variables this function is concave in \((t,l)\): the only nonlinearities there are the two
minima in Section~\ref{sec:prices-and-transfers} with nonnegative coefficients. Thus it suffices to prove positivity at the
indicated endpoint substitutions.

For each such substitution, write \begin{equation}\label{eq:separated-products}
\begin{aligned}
 U'&=l+\theta-D-y+2(\delta+b)
             +\xi[m-3D-4y+6(\delta+b)],\\
 U''&=-4e(U_0+L_j l)-4\gamma\xi U_0 .
 \end{aligned}
\end{equation} After substituting the definitions, the only products of nonconstant affine factors are of
the forms \(R U'\) and \(r U''\), with the following qualification about \(\theta\). At a convex
combination of vertices one may first replace \(\theta\) by the same convex combination of its
vertex values, a lower bound by concavity because its full coefficient is \(R-zs-s^2/4\ge0\) or
\(\theta\) is identically zero. Make this replacement also in the linear terms involving
\(\theta\). Do the same with the nonnegative multiple of the other minimum, and use the weighted
vertex values as a lower bound for \(-C_{\mathrm{clip}}\) by concavity. Thus all terms other
than the two products can be bounded by linear interpolation and the factors of the two products
can now be interpolated separately.

Specifically, for any two vertices \(a,b\) within the \textbf{same} substituted polyhedron put \begin{equation}\label{eq:polarized-vertex-coefficient}
\mathcal P_{ab}=\tfrac12\big[
 \mathcal B_a+\mathcal B_b
 +(R_b-R_a)(U'_a-U'_b)
 +(r_b-r_a)(U''_a-U''_b)\big].
\end{equation} For convex weights \(\omega_a\) the lower bound just described is exactly
\(\sum_{a,b}\omega_a\omega_b\mathcal P_{ab}\) by expansion. The test includes \(a=b\) and all
pairs of distinct vertices. Thus positive coefficients prove strict positivity everywhere,
without assuming that the quadratic is concave or that its minimum occurs at a vertex.

\clearpage
\subsection{Results and reproduction}\label{sec:results-and-reproduction}

Here are the numbers of ordered pairs tested in \eqref{eq:polarized-vertex-coefficient}, summed over both observations,
density pieces and all substitutions in the indicated order row. The last column is the floor of
the smallest coefficient multiplied by \(10^9\). Repeated feasible substitutions are counted as
in the supplied loop; the counts are for reproducibility, not multiplicity factors in the proof.

\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
\(N\) & ordered pairs & \(\lfloor10^9\min\mathcal P_{ab}\rfloor\) \\
\midrule
16 & 194942 & 370776 \\
20 & 189092 & 373495 \\
24 & 171088 & 218740 \\
28 & 138747 & 278746 \\
32 & 73712 & 469149 \\
36 & 62782 & 1083054 \\
40 & 58876 & 862266 \\
48 & 53272 & 832517 \\
64 & 47288 & 796186 \\
90 & 46558 & 1386169 \\
150 & 47494 & 909347 \\
250 & 9984 & 81846 \\
\bottomrule
\end{tabular}
\end{center}

In total there are \(1{,}093{,}835\) ordered pairs. The smallest entry in
the last column is \(81{,}846\), from the unbounded interval. Thus every
coefficient in \eqref{eq:polarized-vertex-coefficient} is at least \(81{,}846/10^9\). Since the
weights \(\omega_a\omega_b\) sum to one, this is also a lower bound for
\(\mathcal B\) throughout each tested domain.

\paragraph{Reproduction.}
The computation uses only exact arithmetic. Appendix~\ref{sec:numerical-certificates} gives the certificate
data and the construction of the witnesses. The text gives the tests for the finite profiles (\ref{sec:exact-integer-check-and-the-last-four-profiles}), pressure bounds (\ref{sec:marking-nonedges-and-choosing-a-cut} and~\ref{sec:combining-the-bounds}), vacancy rows (\ref{sec:vacancy-pairs}), grouped cuts (\ref{sec:a-linear-bound-for-the-smaller-cuts} and~\ref{sec:a-proportional-loss-from-order-twenty}), site witnesses (\ref{sec:gaussian-cuts}), and outer domains (\ref{sec:why-the-finite-check-covers-the-real-domain}). These data and tests do not require optimization software.

For the separate implementation, place the seven files of the companion archive \emph{Tuza Proof
Checks} in a single directory. Use Python 3.10 or later with assertions enabled. Run the six
drivers in this order: \texttt{base\_check.py}, \texttt{pressure.py},
\texttt{vacancy\_check.py}, \texttt{grouped.py}, \texttt{site.py} and \texttt{polar.py}. The
first computes the four profiles in Section~\ref{sec:exact-integer-check-and-the-last-four-profiles}. The next three check the packing, vacancy and
grouped-cut calculations. The last two read \texttt{separation\_data.py}. The site calculation
reports the order row, observation, parameter index and two pre-shift excesses of Section~\ref{sec:from-knots-to-whole-rectangles}. The final
calculation reports the order row, observation, density piece (indexed from zero), ordered pair
count and minimum floor.

\paragraph{Conclusion.}
If a counterexample had \(n\ge16\), its packing statistics would belong
to one of the domains just tested. Section~\ref{sec:projecting-the-mixed-bill-onto-sites}
requires \(\mathcal B\le0\), contradicting the strict lower bound above.
The last interval includes every finite \(n\ge250\), since its entire domain \(0\le r\le1/250\)
was tested and no positive lower bound on \(r\) was used. Together with the finite base this
proves \(\tau(G)\le2\nu(G)\) for every finite split graph. \hfill\(\square\)

\clearpage
\appendix
\papersection{numerical-certificates}{Numerical certificates}{Numerical certificates}
\subsection{Data for the packing inequality}\label{sec:data-for-the-packing-inequality}

The following data specify the witnesses for Sections~\ref{sec:the-packing-inequality}, \ref{sec:gaussian-cuts} and~\ref{sec:the-final-separation}
independently of the companion files. All decimals are rational.
For each estimate of \eqref{eq:marked-cut-lemma}, read the successive pairs
\(1000q:1000h_1\), where \(h_1\) is the right endpoint of the interval
on which that \(q\) is used. The left endpoint is zero for the first
pair and the previous right endpoint thereafter. Test both endpoints.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}\toprule
$N$ & Crossing estimate (\(E_0\)) & Mark estimate (\(V_0\)) \\
\midrule
16 & 502:322 335:551 161:723 100:1000 & 544:398 317:560 153:761 100:1000 \\
20 & 524:382 321:629 118:1000 & 592:386 431:471 352:558 133:1000 \\
24 & 532:292 351:508 200:681 110:1000 & 575:346 425:470 353:525 262:618 119:1000 \\
28 & 492:527 222:646 110:1000 & 517:512 273:604 116:1000 \\
32 & 520:272 429:330 307:558 144:776 110:1000 & 561:332 400:454 320:544 237:597 168:675 110:1000 \\
36 & 501:488 245:597 133:785 100:1000 & 545:486 273:590 116:1000 \\
40 & 405:602 125:735 90:1000 & 423:600 126:772 90:1000 \\
48 & 518:500 255:598 150:676 110:1000 & 547:485 284:575 208:613 110:1000 \\
64 & 365:624 51:1000 & 356:633 1:1000 \\
90 & 206:641 1:1000 & 206:641 1:1000 \\
\bottomrule\end{tabular*}\end{center}
For the combination in \ref{sec:combining-the-bounds}, number the inequalities
from zero in the order specified there. The multiplier of inequality \(i\)
is \(w_i/10^{10}\). Unlisted multipliers are zero. Read the pairs across
each row, continuing until the next value of \(N\).

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrr@{}}\toprule
$N$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ \\
\midrule
16 & 0 & 912616180 & 1 & 1208312961 & 2 & 791788379 & 3 & 306914727 & 7 & 367463563 \\
 & 8 & 58524129 & 9 & 132025284 & 10 & 1471138883 & 11 & 1633707234 & 15 & 95574 \\
 & 18 & 828305 & 19 & 63716 & 22 & 159289 & 23 & 29357638 & 28 & 66012642 \\
 & 38 & 33006321 & 54 & 192293250 &  &  &  &  &  &  \\
\addlinespace[3pt]
20 & 0 & 727102596 & 1 & 602683018 & 2 & 469748329 & 3 & 308748632 & 7 & 353121712 \\
 & 8 & 33004518 & 9 & 215429416 & 10 & 1364325029 & 11 & 1675651407 & 18 & 64346609 \\
 & 19 & 16086652 & 22 & 16086652 & 23 & 16502259 & 28 & 145331971 & 30 & 1314380 \\
 & 33 & 5257519 & 38 & 36795464 & 39 & 18592451 & 45 & 864724 & 54 & 79304252 \\
\addlinespace[3pt]
24 & 0 & 615763345 & 1 & 546888864 & 2 & 371576077 & 3 & 194975885 & 7 & 308218697 \\
 & 9 & 246352396 & 10 & 1236294044 & 12 & 1740779333 & 14 & 4937054 & 18 & 88866976 \\
 & 19 & 29622325 & 22 & 22216744 & 27 & 2468527 & 28 & 143148592 & 30 & 10763059 \\
 & 33 & 48433764 & 34 & 16144588 & 38 & 62364961 & 39 & 11331579 & 52 & 38099325 \\
\addlinespace[3pt]
28 & 0 & 533307418 & 1 & 488573413 & 2 & 287544564 & 3 & 171572727 & 5 & 20112528 \\
 & 8 & 282546898 & 10 & 65092497 & 11 & 194657988 & 12 & 1167947927 & 14 & 1775546236 \\
 & 21 & 80394055 & 22 & 32157622 & 25 & 20098514 & 28 & 4019703 & 31 & 34586886 \\
 & 33 & 16161313 & 36 & 80806563 & 37 & 2190946 & 41 & 41325855 & 42 & 104778 \\
 & 48 & 19823473 & 51 & 129771992 & 61 & 32442998 & 75 & 4012766 &  &  \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\noindent\textbf{Packing multipliers, continued.}
Each pair gives the index \(i\) and the numerator \(w_i\).

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrr@{}}\toprule
$N$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ & $i$ & $w_i$ \\
\midrule
32 & 0 & 449976289 & 1 & 449976289 & 2 & 257418510 & 3 & 31981718 & 9 & 213967620 \\
 & 10 & 1152812 & 12 & 83772727 & 13 & 147617633 & 14 & 1021968230 & 17 & 1849804471 \\
 & 24 & 98504490 & 25 & 45968762 & 28 & 24914325 & 31 & 6249604 & 32 & 1152812 \\
 & 34 & 3289897 & 36 & 10213105 & 39 & 96891749 & 40 & 13985388 & 43 & 7012095 \\
 & 44 & 18841433 & 51 & 20546554 & 54 & 63316836 & 56 & 5851492 & 59 & 32914642 \\
 & 64 & 21132124 & 71 & 10105373 & 74 & 110713225 & 84 & 18452204 &  &  \\
\addlinespace[3pt]
36 & 0 & 414511523 & 1 & 412996738 & 2 & 237149049 & 6 & 4617886 & 9 & 191337957 \\
 & 10 & 7257740 & 12 & 12945746 & 13 & 186815884 & 14 & 965737506 & 18 & 1890419044 \\
 & 24 & 95056822 & 25 & 48498378 & 28 & 25578640 & 31 & 3558812 & 32 & 5742956 \\
 & 33 & 757392 & 34 & 12222793 & 36 & 1165463 & 39 & 84936738 & 43 & 12701759 \\
 & 44 & 9309024 & 51 & 28509915 & 54 & 25906086 & 56 & 12999453 & 59 & 79621652 \\
 & 64 & 19882208 & 71 & 26725850 & 74 & 140111913 & 84 & 23351986 &  &  \\
\addlinespace[3pt]
40 & 0 & 431477830 & 1 & 384101847 & 2 & 230512360 & 5 & 13314812 & 9 & 191182588 \\
 & 10 & 95265005 & 13 & 104893418 & 14 & 980264285 & 18 & 1895176965 & 19 & 2034987 \\
 & 24 & 51976036 & 25 & 27027539 & 28 & 18689346 & 29 & 36241829 & 33 & 10373180 \\
 & 34 & 12663459 & 39 & 83834743 & 43 & 13413559 & 44 & 8008424 & 51 & 28680307 \\
 & 54 & 26944780 & 59 & 83834743 & 63 & 13413559 & 64 & 867763 & 71 & 28680307 \\
 & 74 & 95061977 & 76 & 3812610 & 79 & 45005327 & 83 & 3388243 & 84 & 16426610 \\
 & 91 & 15396559 &  &  &  &  &  &  &  &  \\
\addlinespace[3pt]
48 & 0 & 338987185 & 1 & 295935404 & 2 & 177778325 & 5 & 9937437 & 6 & 10103277 \\
 & 11 & 154248841 & 12 & 59346577 & 17 & 85191683 & 18 & 825048697 & 23 & 1949975228 \\
 & 30 & 47101455 & 31 & 29158044 & 34 & 17569590 & 35 & 18084835 & 39 & 11588453 \\
 & 40 & 5333744 & 45 & 63056709 & 49 & 8007201 & 50 & 10173623 & 57 & 25680991 \\
 & 60 & 17454294 & 65 & 63056709 & 69 & 8007201 & 70 & 4113348 & 77 & 25680991 \\
 & 80 & 23514569 & 85 & 63056709 & 89 & 8007201 & 90 & 1083211 & 97 & 25680991 \\
 & 100 & 23425555 & 102 & 2695060 & 105 & 56908777 & 109 & 4531452 & 110 & 2570849 \\
 & 117 & 23177134 & 120 & 79121062 & 122 & 2418903 & 125 & 19048863 & 130 & 9333212 \\
 & 137 & 7757995 &  &  &  &  &  &  &  &  \\
\addlinespace[3pt]
64 & 0 & 355973554 & 1 & 216101355 & 2 & 150490940 & 5 & 7533269 & 10 & 136098935 \\
 & 11 & 143018727 & 16 & 1013825163 & 21 & 1898453649 & 22 & 71509364 & 31 & 35754682 \\
 & 36 & 35754682 & 37 & 3086735 & 42 & 58647967 & 46 & 6516441 & 47 & 11318029 \\
 & 54 & 25722793 & 62 & 58647967 & 66 & 6516441 & 67 & 12861396 & 74 & 25722793 \\
 & 77 & 21575994 & 82 & 58647967 & 86 & 7826019 & 87 & 763822 & 91 & 1309578 \\
 & 94 & 25722793 & 97 & 67441219 & 100 & 20731794 & 102 & 186586144 & 107 & 27929198 \\
 & 114 & 81836028 & 118 & 139167308 &  &  &  &  &  &  \\
\addlinespace[3pt]
90 & 0 & 328373444 & 1 & 244738547 & 2 & 145651391 & 10 & 137781719 & 11 & 143277998 \\
 & 16 & 1006466210 & 21 & 1908026484 & 22 & 55657739 & 31 & 14355431 & 32 & 42928137 \\
 & 34 & 13473438 & 36 & 881993 & 37 & 3092331 & 42 & 58754287 & 46 & 6528254 \\
 & 47 & 11338547 & 54 & 25769424 & 57 & 15003531 & 62 & 58754287 & 66 & 6528254 \\
 & 67 & 5382946 & 74 & 25769424 & 77 & 21921190 & 82 & 58754287 & 86 & 8452371 \\
 & 91 & 1924117 & 94 & 25769424 & 97 & 110905940 & 100 & 20699537 & 102 & 186295833 \\
 & 107 & 6100916 & 114 & 81708698 & 118 & 130500605 &  &  &  &  \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\subsection{Parameters for the signed comparisons}\label{sec:parameters-for-the-signed-comparisons}

Use the order intervals, thresholds and density breakpoints in
\ref{sec:order-intervals-and-initial-data}. Number density pieces \(p_*\) from zero
in increasing order. The key is \((N,j,p_*)\) in both tables.
The first table supplies the parameters of \eqref{eq:free-gain}--\eqref{eq:raw-signed-comparison}
and \eqref{eq:vector-norm}--\eqref{eq:vector-correlation}. The scale factors in the headings
multiply the parameters. When \(N=250\) the zero in the last column
means \(\xi=0\), not division by zero.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrr@{}}\toprule
$N$ & $j$ & $p_*$ & $10^4\sigma$ & $10^3z$ & $10^3\mu_r$ & $10^3s$ & $10^3\gamma$ & $10^3R_c$ & $10^3T$ & $10^5e_0$ & $D_0$ \\
\midrule
16 & 4 & 0 & 2294 & 195 & 291 & 369 & 437 & 171 & 62 & 18695 & 19 \\
16 & 4 & 1 & 2294 & 216 & 289 & 339 & 425 & 197 & 45 & 19259 & 20 \\
16 & 4 & 2 & 2294 & 238 & 185 & 334 & 410 & 171 & 49 & 19981 & 21 \\
16 & 4 & 3 & 2294 & 262 & 214 & 312 & 386 & 167 & 60 & 21179 & 25 \\
\addlinespace[3pt]
16 & 8 & 0 & 2294 & 185 & 295 & 358 & 372 & 173 & 46 & 21903 & 19 \\
16 & 8 & 1 & 2294 & 201 & 245 & 323 & 381 & 172 & 40 & 21435 & 20 \\
16 & 8 & 2 & 2294 & 228 & 275 & 312 & 370 & 163 & 28 & 22008 & 21 \\
16 & 8 & 3 & 2294 & 308 & 177 & 286 & 348 & 155 & 38 & 23195 & 25 \\
\addlinespace[3pt]
20 & 4 & 0 & 2085 & 180 & 251 & 382 & 442 & 193 & 71 & 18463 & 24 \\
20 & 4 & 1 & 2085 & 199 & 266 & 337 & 426 & 189 & 62 & 19211 & 25 \\
20 & 4 & 2 & 2085 & 216 & 225 & 316 & 386 & 167 & 53 & 21179 & 26 \\
20 & 4 & 3 & 2085 & 229 & 238 & 301 & 386 & 174 & 54 & 21179 & 31 \\
\addlinespace[3pt]
20 & 8 & 0 & 2085 & 181 & 301 & 372 & 374 & 175 & 66 & 21798 & 24 \\
20 & 8 & 1 & 2085 & 191 & 262 & 318 & 389 & 171 & 44 & 21026 & 25 \\
20 & 8 & 2 & 2085 & 202 & 230 & 301 & 377 & 177 & 41 & 21642 & 26 \\
20 & 8 & 3 & 2085 & 214 & 243 & 295 & 365 & 153 & 42 & 22273 & 31 \\
\addlinespace[3pt]
24 & 4 & 0 & 1922 & 180 & 250 & 370 & 420 & 180 & 55 & 19497 & 29 \\
24 & 4 & 1 & 1922 & 190 & 260 & 330 & 400 & 180 & 45 & 20473 & 30 \\
24 & 4 & 2 & 1922 & 200 & 240 & 310 & 390 & 180 & 40 & 20975 & 31 \\
24 & 4 & 3 & 1922 & 215 & 240 & 300 & 380 & 160 & 35 & 21487 & 36 \\
\addlinespace[3pt]
24 & 8 & 0 & 1922 & 180 & 250 & 370 & 420 & 180 & 55 & 19497 & 29 \\
24 & 8 & 1 & 1922 & 190 & 260 & 330 & 400 & 180 & 45 & 20473 & 30 \\
24 & 8 & 2 & 1922 & 200 & 240 & 310 & 390 & 180 & 40 & 20975 & 31 \\
24 & 8 & 3 & 1922 & 215 & 240 & 300 & 380 & 160 & 35 & 21487 & 37 \\
\addlinespace[3pt]
28 & 4 & 0 & 1794 & 185 & 250 & 350 & 420 & 180 & 55 & 19497 & 34 \\
28 & 4 & 1 & 1794 & 190 & 260 & 330 & 400 & 180 & 45 & 20473 & 35 \\
28 & 4 & 2 & 1794 & 200 & 240 & 310 & 390 & 180 & 40 & 20975 & 36 \\
28 & 4 & 3 & 1794 & 215 & 240 & 300 & 380 & 160 & 35 & 21487 & 42 \\
\addlinespace[3pt]
28 & 8 & 0 & 1794 & 180 & 250 & 350 & 420 & 180 & 55 & 19497 & 34 \\
28 & 8 & 1 & 1794 & 190 & 260 & 330 & 400 & 180 & 45 & 20473 & 35 \\
28 & 8 & 2 & 1794 & 200 & 240 & 310 & 390 & 180 & 40 & 20975 & 36 \\
28 & 8 & 3 & 1794 & 215 & 240 & 300 & 380 & 160 & 35 & 21487 & 42 \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\noindent\textbf{Raw cut and correlation parameters, continued.}
The key and units are unchanged.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrr@{}}\toprule
$N$ & $j$ & $p_*$ & $10^4\sigma$ & $10^3z$ & $10^3\mu_r$ & $10^3s$ & $10^3\gamma$ & $10^3R_c$ & $10^3T$ & $10^5e_0$ & $D_0$ \\
\midrule
32 & 4 & 0 & 1688 & 198 & 255 & 337 & 435 & 171 & 52 & 18788 & 38 \\
32 & 4 & 1 & 1688 & 202 & 220 & 319 & 407 & 160 & 50 & 20128 & 46 \\
\addlinespace[3pt]
32 & 8 & 0 & 1688 & 175 & 236 & 350 & 375 & 170 & 69 & 21746 & 39 \\
32 & 8 & 1 & 1688 & 192 & 250 & 303 & 382 & 162 & 41 & 21384 & 48 \\
\addlinespace[3pt]
36 & 4 & 0 & 1599 & 198 & 255 & 337 & 435 & 171 & 52 & 18788 & 42 \\
36 & 4 & 1 & 1599 & 202 & 220 & 319 & 407 & 160 & 50 & 20128 & 52 \\
\addlinespace[3pt]
36 & 8 & 0 & 1599 & 175 & 236 & 350 & 375 & 170 & 69 & 21746 & 43 \\
36 & 8 & 1 & 1599 & 192 & 250 & 303 & 382 & 162 & 41 & 21384 & 53 \\
\addlinespace[3pt]
40 & 4 & 0 & 1457 & 200 & 200 & 340 & 475 & 155 & 59 & 16982 & 50 \\
40 & 4 & 1 & 1457 & 200 & 210 & 330 & 412 & 157 & 55 & 19884 & 61 \\
\addlinespace[3pt]
40 & 8 & 0 & 1457 & 188 & 250 & 334 & 400 & 168 & 52 & 20473 & 52 \\
40 & 8 & 1 & 1457 & 177 & 249 & 304 & 387 & 163 & 45 & 21128 & 65 \\
\addlinespace[3pt]
48 & 4 & 0 & 1258 & 200 & 200 & 340 & 475 & 155 & 59 & 16982 & 68 \\
48 & 4 & 1 & 1258 & 200 & 210 & 330 & 412 & 157 & 55 & 19884 & 82 \\
\addlinespace[3pt]
48 & 8 & 0 & 1258 & 188 & 250 & 334 & 400 & 168 & 52 & 20473 & 71 \\
48 & 8 & 1 & 1258 & 177 & 249 & 304 & 387 & 163 & 45 & 21128 & 87 \\
\addlinespace[3pt]
64 & 4 & 0 & 1058 & 194 & 178 & 349 & 543 & 174 & 66 & 14158 & 96 \\
64 & 4 & 1 & 1058 & 195 & 182 & 352 & 452 & 166 & 69 & 18006 & 117 \\
\addlinespace[3pt]
64 & 8 & 0 & 1058 & 179 & 221 & 337 & 470 & 167 & 53 & 17202 & 101 \\
64 & 8 & 1 & 1058 & 174 & 236 & 312 & 384 & 154 & 53 & 21281 & 124 \\
\addlinespace[3pt]
90 & 4 & 0 & 818 & 180 & 277 & 352 & 525 & 160 & 57 & 14879 & 162 \\
90 & 4 & 1 & 818 & 204 & 166 & 339 & 535 & 169 & 54 & 14476 & 195 \\
\addlinespace[3pt]
90 & 8 & 0 & 818 & 180 & 219 & 318 & 420 & 170 & 60 & 19497 & 171 \\
90 & 8 & 1 & 818 & 170 & 225 & 311 & 400 & 162 & 57 & 20473 & 209 \\
\addlinespace[3pt]
150 & 4 & 0 & 633 & 180 & 277 & 352 & 525 & 160 & 57 & 14879 & 273 \\
150 & 4 & 1 & 633 & 204 & 166 & 339 & 535 & 169 & 54 & 14476 & 327 \\
\addlinespace[3pt]
150 & 8 & 0 & 633 & 180 & 219 & 318 & 420 & 170 & 60 & 19497 & 287 \\
150 & 8 & 1 & 633 & 170 & 225 & 311 & 400 & 162 & 57 & 20473 & 351 \\
\addlinespace[3pt]
250 & 4 & 0 & 0 & 178 & 233 & 362 & 624 & 281 & 78 & 11122 & 0 \\
250 & 4 & 1 & 0 & 190 & 180 & 356 & 486 & 146 & 60 & 16506 & 0 \\
\addlinespace[3pt]
250 & 8 & 0 & 0 & 185 & 218 & 309 & 407 & 165 & 58 & 20128 & 0 \\
250 & 8 & 1 & 0 & 165 & 259 & 313 & 391 & 156 & 59 & 20925 & 0 \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\noindent\textbf{Site and pair prices.}
Divide each of the last five columns by \(10^9\).
The third price is the unshifted intercept \(\ell_0\); use
\(\ell_0-.000090\) at the knots and \(\ell_0-.000125\) in the final
comparison. The unused column of zeros mentioned in
\ref{sec:prices-and-transfers} is omitted.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}\toprule
$N$ & $j$ & $p_*$ & $10^9G$ & $10^9e$ & $10^9\ell_0$ & $10^9k$ & $10^9\lambda$ \\
\midrule
16 & 4 & 0 & 2207755 & 76361000 & $-2990114$ & 33675140 & 165510148 \\
16 & 4 & 1 & 401586 & 10650176 & $-652143$ & 6283571 & 28335165 \\
16 & 4 & 2 & 225 & 3671 & $-11206080$ & 47682544 & 10000 \\
16 & 4 & 3 & 231 & 4088 & $-4964575$ & 21228787 & 10000 \\
\addlinespace[3pt]
16 & 8 & 0 & 1568856 & 70772058 & 413118 & 18001997 & 136210287 \\
16 & 8 & 1 & 445476 & 18184740 & $-2773653$ & 15919340 & 36621079 \\
16 & 8 & 2 & 277 & 2826 & $-45661$ & 554 & 10000 \\
16 & 8 & 3 & 215 & 4532 & $-9540654$ & 45079092 & 10000 \\
\addlinespace[3pt]
20 & 4 & 0 & 2220686 & 76508467 & $-7010233$ & 48245789 & 170963417 \\
20 & 4 & 1 & 865969 & 29979643 & $-482182$ & 10918351 & 67903779 \\
20 & 4 & 2 & 311409 & 10592738 & $-3280546$ & 16970725 & 25017132 \\
20 & 4 & 3 & 282779 & 5615502 & $-1256900$ & 6175093 & 13294042 \\
\addlinespace[3pt]
20 & 8 & 0 & 1717543 & 70857956 & 384904 & 17647831 & 139187209 \\
20 & 8 & 1 & 896705 & 36118142 & $-637707$ & 12107507 & 72254957 \\
20 & 8 & 2 & 511444 & 20928368 & $-2358327$ & 15402242 & 42308954 \\
20 & 8 & 3 & 283296 & 11679113 & $-460265$ & 5087012 & 23961325 \\
\addlinespace[3pt]
24 & 4 & 0 & 2250830 & 68600757 & $-7177903$ & 46017526 & 156367010 \\
24 & 4 & 1 & 1490344 & 50582391 & $-2563726$ & 24177972 & 114005987 \\
24 & 4 & 2 & 694295 & 20890137 & $-2963453$ & 17772784 & 48991969 \\
24 & 4 & 3 & 263339 & 6212242 & $-2603186$ & 12104439 & 15626996 \\
\addlinespace[3pt]
24 & 8 & 0 & 2442638 & 88236970 & $-7680062$ & 51356943 & 184549576 \\
24 & 8 & 1 & 1859945 & 78420160 & $-3203602$ & 32770023 & 162962224 \\
24 & 8 & 2 & 1237729 & 44252999 & $-3438349$ & 25167840 & 93215146 \\
24 & 8 & 3 & 898840 & 23847187 & $-3550593$ & 19670453 & 51814062 \\
\addlinespace[3pt]
28 & 4 & 0 & 2051933 & 101683319 & $-6758760$ & 54541142 & 240042968 \\
28 & 4 & 1 & 1247931 & 37244100 & $-2232558$ & 18932911 & 85402692 \\
28 & 4 & 2 & 898785 & 27072109 & $-2754532$ & 18607271 & 62477675 \\
28 & 4 & 3 & 637142 & 15494829 & $-2966400$ & 15909565 & 37422154 \\
\addlinespace[3pt]
28 & 8 & 0 & 2054496 & 77517853 & $-5252979$ & 40190567 & 166896756 \\
28 & 8 & 1 & 1755764 & 64828514 & $-2964486$ & 28327168 & 139554570 \\
28 & 8 & 2 & 1432753 & 52216974 & $-3443992$ & 27313085 & 112658676 \\
28 & 8 & 3 & 1102860 & 30414439 & $-3439703$ & 21113117 & 67004615 \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\noindent\textbf{Site and pair prices, continued.}
The key and units are unchanged.

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}\toprule
$N$ & $j$ & $p_*$ & $10^9G$ & $10^9e$ & $10^9\ell_0$ & $10^9k$ & $10^9\lambda$ \\
\midrule
32 & 4 & 0 & 2577705 & 110704068 & $-7619761$ & 58695796 & 264039950 \\
32 & 4 & 1 & 1325590 & 41028572 & $-5429707$ & 32999035 & 93975620 \\
\addlinespace[3pt]
32 & 8 & 0 & 1736439 & 62766517 & $-5220131$ & 35604761 & 137642215 \\
32 & 8 & 1 & 921111 & 26508424 & $-1473181$ & 12145063 & 58766230 \\
\addlinespace[3pt]
36 & 4 & 0 & 2544211 & 136072277 & $-8788696$ & 69874849 & 329928711 \\
36 & 4 & 1 & 1644387 & 53122401 & $-6015714$ & 38071115 & 122038826 \\
\addlinespace[3pt]
36 & 8 & 0 & 2067029 & 76376751 & $-6152438$ & 42119510 & 169336368 \\
36 & 8 & 1 & 1063321 & 35158521 & $-1364310$ & 14207378 & 78572754 \\
\addlinespace[3pt]
40 & 4 & 0 & 2573807 & 137537708 & $-13073512$ & 88748795 & 334266323 \\
40 & 4 & 1 & 2326986 & 75382889 & $-8983550$ & 54682682 & 173501756 \\
\addlinespace[3pt]
40 & 8 & 0 & 2248125 & 98434123 & $-4819810$ & 42829942 & 220279255 \\
40 & 8 & 1 & 1213864 & 48194002 & $-1238311$ & 16516849 & 108018527 \\
\addlinespace[3pt]
48 & 4 & 0 & 2895698 & 129014022 & $-12717950$ & 82839556 & 311186269 \\
48 & 4 & 1 & 2884737 & 94005235 & $-10484420$ & 63403226 & 217194822 \\
\addlinespace[3pt]
48 & 8 & 0 & 2535961 & 115281910 & $-5301470$ & 47239405 & 259329743 \\
48 & 8 & 1 & 1358700 & 56851542 & $-1147259$ & 17806775 & 128842524 \\
\addlinespace[3pt]
64 & 4 & 0 & 2858585 & 121442004 & $-13149614$ & 84415894 & 301390716 \\
64 & 4 & 1 & 3317042 & 102414667 & $-14186896$ & 80579124 & 238222004 \\
\addlinespace[3pt]
64 & 8 & 0 & 3258415 & 100863104 & $-10768278$ & 62965269 & 231679678 \\
64 & 8 & 1 & 1563422 & 58943452 & $-3211211$ & 25214647 & 135429955 \\
\addlinespace[3pt]
90 & 4 & 0 & 3221495 & 107946343 & $-4214244$ & 38352453 & 251869751 \\
90 & 4 & 1 & 3631422 & 105575740 & $-15577638$ & 87834198 & 246880948 \\
\addlinespace[3pt]
90 & 8 & 0 & 2008084 & 68532977 & $-5848225$ & 36812427 & 159049190 \\
90 & 8 & 1 & 1569980 & 58742605 & $-3511195$ & 25526307 & 136321670 \\
\addlinespace[3pt]
150 & 4 & 0 & 3263195 & 93362825 & $-3357155$ & 30231506 & 219111308 \\
150 & 4 & 1 & 3304498 & 89557512 & $-13547470$ & 75823150 & 210432167 \\
\addlinespace[3pt]
150 & 8 & 0 & 1706460 & 56780558 & $-4237655$ & 27930598 & 132892234 \\
150 & 8 & 1 & 1503455 & 53764823 & $-2871331$ & 21470692 & 125832742 \\
\addlinespace[3pt]
250 & 4 & 0 & 5050050 & 131646969 & $-10778933$ & 57024688 & 308843031 \\
250 & 4 & 1 & 3885672 & 81499307 & $-13819348$ & 68692313 & 192769419 \\
\addlinespace[3pt]
250 & 8 & 0 & 2010712 & 50110476 & $-4673076$ & 25333130 & 118428248 \\
250 & 8 & 1 & 1680265 & 44219084 & $-362603$ & 6555339 & 104386188 \\
\bottomrule\end{tabular*}\end{center}
\clearpage
\subsection{Construction of the knot witnesses}\label{sec:construction-of-the-knot-witnesses}

The following choices give the arrays used in \ref{sec:from-knots-to-whole-rectangles}.
Only the final inequalities matter. In particular, the iteration below
need not converge.

\paragraph{Vector coefficients.}
Take \(L\) as in \ref{sec:from-knots-to-whole-rectangles}, put \(b_*=L(1-\iota)\), and
index the knots by
\(\mathcal I=\{0\}\cup\{\max(1,L-b_*),\ldots,b_*\}\).
Use \(u=i/L\) at knot \(i\). Put \(B=10^8\) and
\(J(x)=\lfloor B\sqrt{x}\rfloor\). For \(0<u<1\) set
\[
 A=\min\left(1.8B,\left\lfloor
 \frac{J(.355\sigma^2/u+.645(1-u)/u)-\sigma J(.355)}{1-u}
 \right\rfloor\right).
\]
At \(u=0,1\) take \(A=1.8B\). Next form
\[
 B'=\left\lfloor
 \frac{J(1-\sigma^2-(A/B)^2u(1-\sigma^2-u))-Au\sigma}{1-\sigma^2}
 \right\rfloor .
\]
If \(\sigma>0\), replace \(B'\) by the smaller of its value and
\(\lfloor Au/\sigma+B/2\rfloor\). The knot values of \(a,b\) are
\(\lfloor.9994 A\rfloor/B,\ \lfloor.9994 B'\rfloor/B\), respectively.
Test their norms and ranges as in Section~\ref{sec:gaussian-cuts}.

\paragraph{Integer targets.}
Let \(P=10^{12}\) and \(v=i_j/N\), with \(i_4=3\), \(i_8=5\).
For any two knots \(i,t\), use \eqref{eq:vector-correlation} with their respective
coefficients and the directed lower evaluations in \ref{sec:directed-bounds-for-the-gaussian-integral}
to obtain \(X_s\) for a raw edge, \(X_0\) for a nonraw pair of common
degree zero and \(X_v\) for one of common degree \(v\).
These are lower estimates for the \emph{excess} over \(2/9\). Set
\[
\begin{aligned}
 R_{it}&=\left\lfloor P\min\left(\lambda X_s,
                \frac{\lambda X_s+G+\Lambda}{2}\right)\right\rfloor,\\
 Q_{it}&=\lceil P\max(G-\lambda X_0,G-ev-\lambda X_v)\rceil .
\end{aligned}
\]
For \(u=i/L\), let \(\widehat{\mathcal F}(u)\) be \eqref{eq:site-error-function} with
the fourth roots rounded down as in \ref{sec:the-site-interpolation}. Define
\[
 T_i=\left\lceil
 \frac{LP}{4}\left(\ell_0-.000090+ku-\widehat{\mathcal F}(u)\right)
 \right\rceil.
\]
At the integer scale we seek \(iH_i-(b_*-i)Q_i\ge T_i\),
\(H_i+H_t\le R_{it}\) and \(Q_i+Q_t\ge Q_{it}\), subject to the
pre-shift tolerances in Section~\ref{sec:gaussian-cuts}. Here \(H_i,Q_i\) are the proposed
numerators of \(h,q\); the two-index array \(Q_{it}\)
denotes a constraint, not a product.

\clearpage
\paragraph{Successive bounds.}
Start with \(l_i=0\) at every knot. For one step set \(H_0^-=-P/10\)
and compute
\[
 H_i^-=\left\lceil \frac{T_i+(b_*-i)l_i}{i}\right\rceil \quad(i>0),
 \qquad H_i^+=\min_{t\in\mathcal I}(R_{it}-H_t^-)\quad(i\in\mathcal I).
\]
First take
\[
 U_i=\begin{cases}
  \left\lfloor(iH_i^+-T_i)/(b_*-i)\right\rfloor,&i<b_*,\\
  P/10,&i=b_*.
 \end{cases}
\]
Cap \(U_i\) at \(.012P\) for \(j=8\) and at \(.0075P\) for \(j=4\).
Check \(l_i\le U_i\), and form
\[
 l_i'=\max\{l_i,\max_{t\in\mathcal I}(Q_{it}-U_t)\}.
\]
Replace \(l\) by \(l'\), stopping after 200 steps or as soon as the array
is unchanged. With \(l\) after this replacement and \(U,H^-,H^+\) from
the last step, take
\[
 Q_i=\left\lceil\frac{l_i+U_i}{2}\right\rceil,\qquad
 H_i=\left\lfloor\frac{H_i^-+H_i^+}{2}\right\rfloor.
\]
Order the knots from position zero in increasing degree. Visit positions
zero through eight in order, skipping the isolated zero if \(\iota>0\).
For each visited knot replace
\[
 H_i\ \leftarrow\
 \min\left\{\left\lfloor R_{ii}/2\right\rfloor,\
             \min_{t\in\mathcal I}(R_{it}-H_t)\right\},
\]
using the current values including changes at previous positions.

\paragraph{Verification.}
Before the shifts take \(h(i/L)=H_i/P\) and \(q(i/L)=Q_i/P\).
Check that \(Q_i\ge0\), that the site deficit is at most \(10^{-9}\)
and that the increase of \(H_i+Q_i\) across any interpolation interval
is at most \(25PL/10^6\). Test all elevated coefficient pairs as in
\ref{sec:from-knots-to-whole-rectangles}, using the same two price formulas with the
coefficient triples in place of the knot triples. For an interval's middle
coefficient round the mean of its two \(H\)-values down and the mean of
its two \(Q\)-values up. Check that the excess over either pair constraint
is at most \(399998\) at the integer scale. Apply the shifts and interpolation
bounds of \ref{sec:from-knots-to-whole-rectangles}--\ref{sec:the-site-interpolation} before using
the resulting prices in Section~\ref{sec:the-final-separation}.

Each order interval, observation and density piece has its own witnesses.
No consistency across pieces is required: every feasible point belongs
to at least one piece and the inequalities for that piece exclude it.

\clearpage
\phantomsection

\end{document}